\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\Lie}{\mathcal{L}}
\newcommand{\cG}{\mathcal{G}}

\newcommand{\cX}{\mathcal{X}}
\newcommand{\eps}{\varepsilon}
\newcommand{\II}{\mathrm{I\!I}}
\newcommand{\nn}{\mathsf n}
\newcommand{\Mb}{\overline{M}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\hull}{hull}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\dvg}{div}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\skw}{skew}
\newcommand{\Sone}{\mathbb{S}^1}
\newcommand{\T}{\mathcal{T}}
\newcommand{\PSL}{\mathrm{PSL}(2,\C)}
\newcommand{\PSU}{\mathrm{PSU}(1,1)}
\newcommand{\Ip}{\Isom^+(\HH^3)}
\newcommand{\kk}{\mathfrak k}
\hypersetup{pdftitle={Closed sets in the sphere and the metric on the boundary of their convex hulls},pdfauthor={Tejasvi Singh Tomar}}
\title[Closed sets and the boundary of their convex hulls]{Closed sets in the sphere and the metric on the boundary of their convex hulls}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 53C24; Secondary 30C62, 30F40, 30F45, 57K32}
\keywords{convex hull, uniformly perfect sets, quasiconformal maps, Cantor sets, quasicircles, rigidity}
\numberwithin{equation}{section}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\bd}{\partial_0}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\md}{mod}
\begin{document}
\begin{abstract}
We show that a quasicircle is determined up to M\"obius transformations by the gluing map of the two sides of its convex hull in hyperbolic $3$-space. This answers a question of Bonsante, Danciger, Maloni and Schlenker. It follows from a general theorem on uniformly perfect closed subsets $L\neq\Sph$ of the sphere $\Sph$. The complement of $L$ with its hyperbolic metric is the boundary of the convex hull of a closed set, by a map that is controlled by a quasiconformal map of the sphere, and this realization is unique up to isometries if and only if $L$ has zero area. For Cantor sets we obtain two results. Removable uniformly perfect Cantor sets are determined by the metric on the boundary of their convex hulls among all Cantor sets. For every uniformly perfect Cantor set of positive area there are uncountably many pairwise inequivalent Cantor sets whose convex hulls have the same boundary metric. This disproves the uniqueness conjectured by Luo, Sun and Wu.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
We identify the ideal boundary of $\HH^3$ with the Riemann sphere $\Sph$. Let $L'\subset\Sph$ be a closed set with at least three points, $L'\ne\Sph$, and let $\hull(L')\subset\HH^3$ be its convex hull. By a theorem of Thurston the boundary $\partial\hull(L')$ with its path metric is a complete hyperbolic surface. It may have infinitely many components, and they need not be simply connected. Is $L'$ determined by this surface, up to isometries of $\HH^3$?

For finite sets the answer is positive by a theorem of Rivin~\cite[Thms.~1.1 and~1.2]{Riv93}. In general it is negative. If $L'$ is a Jordan curve, $\partial\hull(L')$ consists of two hyperbolic planes, so all Jordan curves give isometric surfaces, as Thurston observed. The surface does not contain the information how its two components are attached to the curve. We therefore study the question in two forms. In the first form the way in which the surface is attached to the set at infinity is prescribed. The case of quasicircles is an open question of Bonsante, Danciger, Maloni and Schlenker, which is answered in Theorem~\ref{cor:glue}. In the second form only the metric is given. For this form there is a conjecture of Luo, Sun and Wu, which we discuss for Cantor sets in Theorem~\ref{thm:cantor}. Both theorems follow from general results on uniformly perfect sets, which are defined in Section~\ref{sec:introcantor}. These results are stated in Sections~\ref{sec:main} to~\ref{sec:introrem}.

If $L'$ is contained in a round circle, $\hull(L')$ is contained in a plane. Then $\partial\hull(L')$ denotes the abstract boundary: it is the double of $\hull(L')$ along the geodesics that bound it in the plane, and it consists of two planes if $L'$ is the whole circle. In all cases $\bd\hull(L')=\partial\hull(L')\cup L'$ is a topological sphere. The precise definitions are in Section~\ref{sec:boundary}.

Let $U'=\Sph\setminus L'$. The nearest point retraction of $\HH^3$ to the hull extends to a continuous map
\[
r_{L'}\colon U'\to\partial\hull(L') .
\]
\subsection{Quasicircles}\label{sec:introq}
Let $C\subset\Sph$ be an oriented Jordan curve, $\Omega^+$ the component of $\Sph\setminus C$ to the left of $C$, and $\Omega^-$ the other one. The surface $\partial\hull(C)$ has the two components $\partial^\pm\hull(C)=r_C(\Omega^\pm)$. Let $\Delta$ be the unit disc with its hyperbolic metric $h_\Delta$, and let $\Sone=\partial\Delta$. The surfaces $\partial^\pm\hull(C)$ are isometric to $\Delta$, and isometries $\iota^\pm\colon\Delta\to\partial^\pm\hull(C)$ extend to homeomorphisms $\theta^\pm\colon\Sone\to C$ of the boundaries (Proposition~\ref{prop:bdry}). We always choose $\iota^\pm$ such that $\theta^\pm$ preserve the orientations. They are unique up to composition from the right with elements of $\PSU$, the group of orientation-preserving isometries of $\Delta$. The \emph{gluing map} is $\Phi=(\theta^-)^{-1}\circ\theta^+\colon\Sone\to\Sone$.

\begin{theorem}\label{cor:glue}
Let $C$ be an oriented quasicircle and $C'$ an oriented Jordan curve, with isometries $\iota^\pm$, $\iota'^\pm$ and boundary maps $\theta^\pm$, $\theta'^\pm$ as above. If $(\theta^-)^{-1}\theta^+=(\theta'^-)^{-1}\theta'^+$, there is an orientation-preserving isometry $A$ of $\HH^3$ with $A(C)=C'$, $A\iota^\pm=\iota'^\pm$ and $A\theta^\pm=\theta'^\pm$. In particular $C'$ is a quasicircle. If only $\Phi'=g\Phi k$ with $g,k\in\PSU$ is known, there is still an orientation-preserving isometry $A$ with $A(C)=C'$ that preserves the orientations of the curves.
\end{theorem}

A Jordan curve is \emph{normalized} if it contains $0,1,\infty$ in this order. Let $\mathcal{QC}$ be the set of normalized quasicircles, and let $\T$ be the universal Teichm\"uller space, that is, the set of quasisymmetric homeomorphisms of $\R\cup\{\infty\}$ that fix $0,1,\infty$. For $C\in\mathcal{QC}$ we replace $\Delta$ by the upper half-plane and require that $\theta^\pm$ fix $0,1,\infty$. This determines $\iota^\pm$ and a gluing map $\Phi_C$.

Bonsante, Danciger, Maloni and Schlenker~\cite[Sec.~1.2]{BDMS} write that the question whether the gluing map determines the quasicircle remains open. The theorem answers it. No group action is assumed.

\begin{corollary}\label{cor:T}
The map $C\mapsto\Phi_C$ is a bijection from $\mathcal{QC}$ onto $\T$.
\end{corollary}
That every element of $\T$ occurs is a theorem of Bonsante, Danciger, Maloni and Schlenker~\cite[Thm.~A]{BDMS}. We obtain it again from Theorem~\ref{thm:main}(a) below. Further consequences for quasicircles are stated in Section~\ref{sec:introq2}.

\subsection{Cantor sets}\label{sec:introcantor}
A closed set $X\subset\Sph$ is of \emph{circle type} if each component of $X$ is a point or a closed round disc. Luo and Wu state the following conjecture~\cite[Conjecture~2, p.~4]{LW24}, where $C_P(X)$ denotes the convex hull of $X$ in the ball model; it goes back to Luo, Sun and Wu~\cite[Conjecture~1.6]{LSW}.
\begin{quote}
``Suppose $X$ and $Y$ are two circle type closed sets in $\Sph$ such that $\partial C_P(X)$ is isometric to $\partial C_P(Y)$. Then $X$ and $Y$ differ by a M\"obius transformation.''
\end{quote}
They add that it may be true in view of a rigidity theorem of Pogorelov, although the corresponding statement for conformal maps is false, and that they believe it for sets $X$ with countably many components. In that case it is a theorem of Zhao~\cite[Thm.~1.1]{Zha26a}. Cantor sets are of circle type. Here a \emph{Cantor set} is a non-empty compact perfect totally disconnected set. Luo, Luo and Rao~\cite[p.~6]{LLR26} write that they believe that there are two Cantor sets that are not related by M\"obius transformations and whose hulls have isometric boundaries. The following theorem contains both a positive and a negative result.

A closed set $L\subset\Sph$ with at least two points is \emph{uniformly perfect with the constant $M$} if every ring domain in $\Sph\setminus L$ that separates two points of $L$ has modulus at most $M$~\cite{BP78,Pom79}. The modulus of $\{a<|\zeta|<b\}$ is $\frac1{2\pi}\log\frac ba$.

A closed set $L\subset\Sph$ is \emph{removable} if every homeomorphism of $\Sph$ that is quasiconformal on $\Sph\setminus L$ is quasiconformal. A removable set different from $\Sph$ has zero area. This follows from a theorem of Kaufman and Wu~\cite{KW96}, see~\ref{Q3} in Section~\ref{sec:quoted}.

\begin{theorem}\label{thm:cantor}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $X\subset\Sph$ be compact, totally disconnected, uniformly perfect and removable, and let $Y\subset\Sph$ be compact and totally disconnected with at least three points. Then every isometry $I\colon\partial\hull(X)\to\partial\hull(Y)$ for the path metrics is induced by an isometry $A$ of $\HH^3$ with $A(X)=Y$. In particular, if $\partial\hull(X)$ and $\partial\hull(Y)$ are isometric, $Y$ is the image of $X$ under a M\"obius or anti-M\"obius transformation.
\item Let $X\subset\Sph$ be a uniformly perfect Cantor set of positive area. There is an uncountable family of Cantor sets of which no two are related by a M\"obius or anti-M\"obius transformation, such that for each set $Y$ of the family $\partial\hull(Y)$ is isometric to $\partial\hull(X)$.
\end{enumerate}
\end{theorem}

By~(b) the conjecture does not hold for uniformly perfect Cantor sets of positive area, and the statement of Luo, Luo and Rao is confirmed. The conclusion of~(b) contradicts also the uniqueness in~\cite[Conjecture~3]{LW24}, which concerns convex surfaces of curvature at least $-1$ whose ends are circles or points at infinity. In~(a) the set $Y$ is only required to be compact and totally disconnected with at least three points; it is not assumed to be uniformly perfect or removable. Sets of $\sigma$-finite length and boundaries of John domains are removable, see~\cite[Sec.~5]{You15}. Simple examples for both parts are products $E\times E$ of a Cantor set $E\subset[0,1]$ with itself. Let $E$ be obtained by replacing repeatedly each interval of length $l$ by its two extreme subintervals of length $al$, where $0<a\le\frac14$. Then $E\times E$ is covered by $4^k$ squares of side $a^k$, so its length is finite. Hence it is removable, and it satisfies the hypotheses of~(a). If in the $n$-th step the two extreme subintervals have the length $\frac12(1-2^{-n-1})l$ instead, then $E\times E$ satisfies the hypotheses of~(b). The uniform perfectness is proved in Lemma~\ref{lem:EE}.

\subsection{Realizations with prescribed attachment}\label{sec:main}
If $\partial\hull(L')$ is replaced by a surface that surrounds the hull at a positive distance, the normal map identifies this surface with $U'$, and one can compare it with quasiconformal maps directly. For the hull itself we use homotopies. In this paper quasiconformal maps preserve the orientation. We say that a homeomorphism of $\Sph$ is \emph{quasiconformal up to the orientation} if the homeomorphism or its composition with a reflection is quasiconformal.

\begin{definition}\label{def:real}
Let $L\subset\Sph$ be a closed set with at least three points, $L\ne\Sph$, let $U=\Sph\setminus L$, and let $h_U$ be the hyperbolic metric of the components of $U$. A \emph{quasiconformal realization} of $(U,h_U)$ is a pair $(L',\gamma)$ of a closed set $L'\subset\Sph$ and a homeomorphism $\gamma\colon\bd\hull(L')\to\Sph$ with the following properties. It maps $L'$ onto $L$, it maps $\partial\hull(L')$ with its path metric isometrically onto $(U,h_U)$, and there are a constant $C$ and a homeomorphism $w$ of $\Sph$ that is quasiconformal up to the orientation, with $w=\gamma^{-1}$ on $L$, such that the maps
\[
r_{L'}\circ w\quad\text{and}\quad\gamma^{-1}\quad\text{from }U\text{ to }\partial\hull(L')
\]
are homotopic by a homotopy whose tracks have length at most $C$.
\end{definition}

A bound for the distance of the two maps would not be sufficient, because a Dehn twist along an annulus in $U$ moves the points by a bounded amount. The homotopy condition means that the distance is bounded on the universal coverings.

\begin{theorem}\label{thm:main}
Let $L\subsetneq\Sph$ be closed and uniformly perfect, and let $U=\Sph\setminus L$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(U,h_U)$ has a quasiconformal realization.
\item Suppose that $L$ has zero area. If $(L',\gamma')$ and $(L'',\gamma'')$ are quasiconformal realizations of $(U,h_U)$, there is exactly one isometry $A$ of $\HH^3$ with $A(L')=L''$ and $\gamma''\circ A=\gamma'$ on $\bd\hull(L')$.
\end{enumerate}
\end{theorem}

An isometry $A$ of $\HH^3$ with $A(L')=L''$ induces a homeomorphism from $\bd\hull(L')$ to $\bd\hull(L'')$, which we also denote by $A$. If the hulls are contained in planes, this homeomorphism contains the information how the sides of the planes are mapped. The isometry in~(b) may reverse the orientation. The hypothesis on the area in~(b) is necessary, as the results of the next subsection show.

\subsection{Sets of positive area}\label{sec:intropos}
Let $L\subsetneq\Sph$ be closed and uniformly perfect. Two quasiconformal realizations $(L',\gamma')$ and $(L'',\gamma'')$ of $(U,h_U)$ are \emph{equivalent} if there is an isometry $A$ of $\HH^3$ with $A(L')=L''$ and $\gamma''\circ A=\gamma'$ on $\bd\hull(L')$. Let $w$ be a map as in Definition~\ref{def:real}. It is not unique, but its values on $L$ are, and they determine its differential at almost every point of $L$. Every class contains realizations for which $w$ is quasiconformal, and the restriction to $L$ of the Beltrami coefficient $\mu_w$ depends only on the class (Lemma~\ref{lem:coeff}). We call it the \emph{coefficient} of the class. It is an element of
\[
\cM(L)=\{\nu\in L^\infty(L):\norm\nu_\infty<1\} .
\]
If $L$ has zero area, $\cM(L)$ has exactly one element.

\begin{theorem}\label{thm:pos}
Let $L\subsetneq\Sph$ be closed and uniformly perfect, and let $U=\Sph\setminus L$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\nu\in\cM(L)$ there is a quasiconformal realization of $(U,h_U)$ for which the map $w$ in Definition~\ref{def:real} is quasiconformal with $\mu_w=\nu$ almost everywhere on $L$. So every $\nu\in\cM(L)$ is the coefficient of a class of realizations.
\item Let $L$ be a Cantor set of positive area. For each $\nu\in\cM(L)$ let $(L_\nu,\gamma_\nu)$ be a realization as in~\textup{(a)}. For every $\nu$ there are at most countably many $\nu'$ for which $L_{\nu'}$ is the image of $L_\nu$ under a M\"obius or anti-M\"obius transformation. Consequently there is an uncountable set of coefficients $\nu$ for which no two of the Cantor sets $L_\nu$ are related by such a transformation, while all surfaces $\partial\hull(L_\nu)$ are isometric to $(U,h_U)$.
\item The quasiconformal realization of $(U,h_U)$ is unique up to equivalence if and only if $L$ has zero area.
\end{enumerate}
\end{theorem}
Part~(c) follows from~(a) and Theorem~\ref{thm:main}(b), because $\cM(L)$ has more than one element if $L$ has positive area, and realizations with different coefficients are not equivalent. It concerns only quasiconformal realizations and is not a statement on the metric alone.

\subsection{The relative form and removable sets}\label{sec:introrem}
The uniqueness can be stated without the metric $h_U$.

\begin{theorem}\label{thm:rel}
Let $L\subsetneq\Sph$ be closed and uniformly perfect with zero area, and let $L''\subset\Sph$ be closed. Let $I\colon\partial\hull(L)\to\partial\hull(L'')$ be an isometry for the path metrics, and let $F$ be a homeomorphism of $\Sph$ that is quasiconformal up to the orientation, with $F(L)=L''$, such that $r_{L''}\circ F$ and $I\circ r_L$ are homotopic on $\Sph\setminus L$ by a homotopy with tracks of bounded length. Then there is exactly one isometry $A$ of $\HH^3$ with $A=I$ on $\partial\hull(L)$ and $A=F$ on $L$.
\end{theorem}

For removable sets the quasiconformality condition is satisfied automatically.

\begin{corollary}\label{cor:remov}
Let $L\subsetneq\Sph$ be closed, uniformly perfect and removable. Let $L''\subset\Sph$ be closed, and let $J\colon\bd\hull(L)\to\bd\hull(L'')$ be a homeomorphism that maps $L$ onto $L''$ and $\partial\hull(L)$ isometrically onto $\partial\hull(L'')$. Then $J$ is induced by exactly one isometry of $\HH^3$.
\end{corollary}

\subsection{More on quasicircles}\label{sec:introq2}
We keep the notation of Section~\ref{sec:introq}. A parametrized quasicircle is a homeomorphism $b$ from $\Sone$ onto an oriented quasicircle $C$ that is the restriction of a quasiconformal homeomorphism of $\Sph$ and preserves the orientation. The maps $v_b^\pm=(\theta^\pm)^{-1}\circ b$ are determined by $b$ up to composition from the left with elements of $\PSU$.

\begin{corollary}\label{cor:param}
Let $b$ and $b'$ be parametrized quasicircles with $v_{b'}^\pm\in\PSU\circ v_b^\pm$. Then $b'=A\circ b$ for a M\"obius transformation $A$ that preserves the orientation. So the map in~\cite[Thm.~10.2]{BDMS} is injective for $K=-1$.
\end{corollary}

Schlenker asks~\cite[Question~4.8]{Sch20} the following question for a Jordan curve and for complete metrics of the same constant curvature $K\in[-1,0)$ on the two components of its complement: is there a unique convex set for which the comparison of its full boundary with the sphere is conformal and isometric outside the curve? The next corollary concerns this question for the curvature $-1$, for quasicircles, and for convex sets that are the convex hulls of their ideal boundaries.

\begin{corollary}\label{cor:conf}
Let $C_0\subset\Sph$ be a quasicircle and $U_0=\Sph\setminus C_0$. There are a quasicircle $C$ and a homeomorphism $j\colon\Sph\to\bd\hull(C)$ that maps $C_0$ to $C$ and is an isometry from $(U_0,h_{U_0})$ to $\partial\hull(C)$. If $(C',j')$ is another pair of a Jordan curve and a homeomorphism with these properties, there is exactly one isometry $A$ of $\HH^3$ with $A(C)=C'$ and $j'=A\circ j$.
\end{corollary}

\begin{corollary}\label{cor:sym}
Let $C$ be an oriented quasicircle with isometries $\iota^\pm$ and gluing map $\Phi$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $g,k\in\PSU$ with $g\Phi=\Phi k$. Then there is exactly one $A\in\PSL$ with $A\iota^+=\iota^+k$ and $A\iota^-=\iota^-g$. It satisfies $A(C)=C$.
\item Let $\Gamma$ be the fundamental group of a closed oriented surface of genus at least two, and let $\rho^\pm\colon\Gamma\to\PSU$ be injective representations with discrete cocompact image and $\Phi\rho^+(\gamma)=\rho^-(\gamma)\Phi$ for all $\gamma\in\Gamma$. Then $C$ is the limit set of a quasi-Fuchsian group that is isomorphic to $\Gamma$.
\end{enumerate}
\end{corollary}
Here a quasi-Fuchsian group is a torsion-free discrete subgroup of $\PSL$ whose limit set is a Jordan curve such that both components of the complement are invariant and have compact quotients.

\subsection{Kleinian groups}\label{sec:introklein}
A \emph{quasiconformal deformation} of a Kleinian group $G$ is a quasiconformal homeomorphism $w$ of $\Sph$ for which $\chi_w(g)=wgw^{-1}$ is a M\"obius transformation for all $g\in G$.

\begin{corollary}\label{cor:klein}
Let $G$ be a finitely generated Kleinian group whose limit set $\Lambda$ is infinite and different from $\Sph$, and let $w$ be a quasiconformal deformation of $G$. Let $I\colon\partial\hull(\Lambda)\to\partial\hull(w(\Lambda))$ be an isometry with $I\circ g=\chi_w(g)\circ I$ for all $g\in G$ such that $I\circ r_\Lambda$ and $r_{w(\Lambda)}\circ w$ are homotopic on $\Sph\setminus\Lambda$ through maps $H_s$ with $H_s\circ g=\chi_w(g)\circ H_s$. Then there is an orientation-preserving isometry $A$ of $\HH^3$ with $A=I$ on $\partial\hull(\Lambda)$, $A=w$ on $\Lambda$ and $\chi_w(g)=AgA^{-1}$ for all $g\in G$.
\end{corollary}
The group may have torsion and parabolic elements, and it may be geometrically infinite. The proof uses two properties of $\Lambda$. The first one is that $\Lambda$ is uniformly perfect. This is known, see~\cite[Cor.~3.2]{Sta00}; Lemma~\ref{lem:kleinup} contains a proof with the finiteness theorem of Ahlfors~\cite{Ahl64,Ber67}. The second one is that $\Lambda$ has zero area. For geometrically finite groups this is a theorem of Ahlfors~\cite{Ahl66}. For finitely generated groups it was the conjecture of Ahlfors. It follows from the theorem on tameness of Agol~\cite{Ago04} and of Calegari and Gabai~\cite{CG06} by work of Canary~\cite{Can93}, see~\cite[Thm.~0.5]{CG06}. If $G$ has torsion, one passes to a torsion-free subgroup of finite index, which exists by the lemma of Selberg~\cite[Thm.~7.117]{DK18} and has the same limit set.

In the corollary the groups $G$ and $\chi_w(G)$ are quasiconformally conjugate by $w$. The data are the metric on the boundary of the hull and the attachment of this boundary to the limit set, which is described by the equivariant homotopy. The end invariants of geometrically infinite ends are not among the data; they agree for $G$ and $\chi_w(G)$, since $w$ is a quasiconformal conjugacy. The corollary contains no statement on two groups that are not quasiconformally conjugate. If $\Lambda=\Sph$, the hull is $\HH^3$ and has no boundary, so for groups with an empty domain of discontinuity there is nothing to state.

For torsion-free groups the corollary is also contained in the author's paper~\cite{TomT}, which uses a different method: for geometrically finite groups in~\cite[Thm.~1.1]{TomT}, and for geometrically infinite groups that are strong limits of geometrically finite groups with the same parabolic elements in~\cite[Thm.~1.10(a)]{TomT}, for example if all pieces of the boundary are incompressible. That paper contains also existence theorems, other data on some pieces of the boundary, and results on groups that are not quasiconformally conjugate. If some pieces are compressible, the property of being such a limit is known through the density theorem of Ohshika and of Namazi and Souto and the ending lamination theorem, see~\cite{TomT}. The proof in the present paper does not use these theorems, and it applies to groups with torsion.

\subsection{An example}\label{sec:introex}
The quasiconformality condition in Definition~\ref{def:real} cannot be replaced by the condition that $\gamma$ is a homeomorphism.

\begin{proposition}\label{prop:example}
There are uniformly perfect closed sets $L,L'\subset\Sph$ of zero area and a homeomorphism $J\colon\bd\hull(L)\to\bd\hull(L')$ that maps $L$ onto $L'$ and $\partial\hull(L)$ isometrically onto $\partial\hull(L')$, while no M\"obius transformation and no anti-M\"obius transformation maps $L$ to $L'$.
\end{proposition}

\subsection{Background}\label{sec:background}
Luo, Sun and Wu~\cite[Conjecture~1.5]{LSW} conjecture that every complete hyperbolic surface of genus zero is isometric to $\partial\hull(X)$ for a set $X$ of circle type, see also~\cite[Conjecture~1]{LW24}. Luo and Wu~\cite[Thm.~1.1]{LW24} prove that this is equivalent to the conjecture of Koebe that every domain in the sphere is conformally equivalent to a circle domain. The uniqueness is the conjecture that is quoted in Section~\ref{sec:introcantor}. For a circle domain $U$ whose boundary has at least three points, in particular for the complement of a Cantor set, there is by~\cite[Thm.~1.1(a)]{LW24} a set $X$ of circle type for which $\partial\hull(X)$ is isometric to $(U,h_U)$, and by a theorem of Alexandrov, see~\cite[p.~4]{LW24}, every complete Riemannian metric of curvature at least $-1$ on a surface of genus zero is realized on the boundary of a convex set. These results contain no statement on the position of the ideal boundary with respect to the given domain. This is what Theorem~\ref{thm:main}(a) adds for uniformly perfect sets. Zhao~\cite{Zha26b} proves the existence of a convex set with an ideal boundary of circle type for all planar surfaces of curvature at least $-1$ in the sense of Alexandrov that are conformally equivalent to a circle domain.

Luo, Luo and Rao~\cite[Thm.~1.2]{LLR26} prove that isometries between the boundaries of non-compact closed convex sets of dimension at least two are induced by isometries of $\HH^3$ if the ideal boundaries have zero length. For convex hulls this gives~\cite[Cor.~1.3]{LLR26}: if $X$ and $Y$ are compact subsets of $\Sph$ of zero length and $\partial\hull(X)$ is isometric to $\partial\hull(Y)$, then $X$ and $Y$ differ by a M\"obius transformation. They ask for a necessary and sufficient condition on a compact set $X\subset\Sph$ such that every compact set $Y$ with $\partial\hull(Y)$ isometric to $\partial\hull(X)$ differs from $X$ by a M\"obius transformation~\cite[Problem~1.7]{LLR26}, and they note that $X$ has to be totally disconnected. For uniformly perfect sets it follows from Theorem~\ref{thm:cantor}(b) that zero area is a necessary condition in Problem~1.7. By Theorem~\ref{thm:cantor}(a) removability is a sufficient condition for uniformly perfect sets $X$, if $Y$ is required to be totally disconnected. The condition on the area in Theorem~\ref{thm:main} has a conformal model: a quasiconformal homeomorphism of $\Sph$ that is conformal outside a set of zero area is a M\"obius transformation. The theorems of He and Schramm~\cite{HS94} and of Ntalampekos and Younsi~\cite[Thm.~1.6]{NY20} on the rigidity of circle domains concern all conformal maps between circle domains, without a quasiconformality condition, and have stronger hypotheses on the boundary. Theorem~\ref{thm:cantor}(a), in which $X$ is removable, is the analogue of these theorems. Two Cantor sets of positive area with conformally equivalent complements that are not related by a M\"obius transformation are obtained from the measurable Riemann mapping theorem, see~\cite[p.~6]{LLR26}.

Thurston asked whether a convex co-compact hyperbolic manifold is determined by the induced metric on the boundary of its convex core. The existence of a manifold with given metrics is due to Labourie, see~\cite[Sec.~1]{DS26}, and the uniqueness was proved by Dular and Schlenker~\cite{DS26}. Bonsante, Danciger, Maloni and Schlenker~\cite{BDMS} replaced the limit set of a quasi-Fuchsian group by an arbitrary quasicircle. They proved that all quasisymmetric homeomorphisms occur as gluing maps and asked the question that is answered in Theorem~\ref{cor:glue}. In the survey~\cite[Sec.~2.4]{Sch25} the uniqueness statements for quasicircles without a group action are still conjectural. If the hull is replaced by convex sets with a boundary of curvature at least $-1+\eps$, the realizations with a quasiconformality condition are studied in~\cite{TomB} for all closed sets $L\subsetneq\Sph$ with at least three points and all metrics on $\Sph\setminus L$ that are tame in the sense of~\cite[Def.~1.2]{TomB}. They exist, and their equivalence classes correspond bijectively to $\cM(L)$. The estimates in~\cite{TomB} are not uniform for $\eps\to0$, and the hull itself is not covered.

\subsection{Plan of the paper}\label{sec:idea}
Section~\ref{sec:conv} contains the conventions and the quoted results. In Section~\ref{sec:boundary} we describe the boundary of a convex set, including the case of sets in a plane, and prove that the path metrics on the boundaries converge if the convex sets converge. Section~\ref{sec:up} relates uniform perfectness to the injectivity radius of the boundary, and it contains the passage from isometries of boundary surfaces to quasiconformal maps and a gluing lemma. Section~\ref{sec:limits} contains a compactness statement for isometries together with their homotopy classes.

In Section~\ref{sec:groups} we approximate $L$ by limit sets $\Lambda_n$ of Schottky groups $\Gamma_n$ that are generated by reflections, and we show that $\Lambda_n$ is uniformly perfect with a constant that does not depend on $n$. By the theorems of Labourie and of Dular and Schlenker on convex co-compact manifolds, see~\ref{D}, the hyperbolic metric of $\Sph\setminus\Lambda_n$ is realized on the boundary of a convex hull, and the limit $n\to\infty$ proves Theorem~\ref{thm:main}(a) in Section~\ref{sec:exist}. Theorem~\ref{thm:pos} is proved in Section~\ref{sec:pos}. For $0<T\le\frac12$ the metric $h_U/(1-T)$ has curvature $-1+T$, and by~\cite{TomB} it has realizations with the coefficient $\nu$. We show that they have quasiconformal maps with a dilatation that is bounded independently of $T$, and we let $T$ tend to $0$. For Cantor sets the surface $(U,h_U)$ has only countably many isometries, and this gives part~(b).

For the uniqueness let $L$ have zero area, and let $(L',\gamma')$ be a realization. We approximate $L'$ by limit sets $\Lambda_n$. A uniqueness theorem for each of the groups $\Gamma_n$ is not sufficient, because it gives no relation between the limits of two sequences whose boundary metrics are only close. Let $h_n$ be the metric of $\partial\hull(\Lambda_n)$. For $t\in(0,\frac12]$ the metric $h_n/(1-t)$ has curvature $-1+t$, and by the theorem of Labourie and Schlenker it is induced on the boundary of a convex set $N_{n,t}$ that is invariant under a group isomorphic to $\Gamma_n$. In Section~\ref{sec:path} we show that, after composition with isometries, $N_{n,t}$ converges to $\hull(\Lambda_n)$ for $t\to0$, by the theorem of Dular and Schlenker, and that for fixed $t=T$ and $n\to\infty$ a subsequence of the sets $N_{n,T}$ converges to a convex set $N_T$ that is determined by $(U,h_U)$ and $T$ up to isometries, by the uniqueness theorem of~\cite{TomB}. It remains to bound the deformation from $N_{n,T}$ to $N_{n,\eps}$ by a quantity that depends neither on $n$ nor on $\eps$ and is small with $T$. Sections~\ref{sec:field} and~\ref{sec:energy} contain an energy identity for the normalized deformation field, which is closely related to the integration by parts in~\cite[Lemma~1.5]{DS26}. We use it with the weight $1/\cosh(d_y)$, where $d_y$ is the distance from a point $y$. For every convex set with smooth boundary the integral of the square of this weight over the boundary is at most $16\pi$, also after multiplication by the mean curvature, because the normal map is injective. It follows that the energy at the time $t$ in a ball of radius $R$ is at most $C(R)/t$. The sets $N_{n,t}$ have thickness at least $c\sqrt t$ at the scale $1$, which is proved in Section~\ref{sec:killing}. Here the uniform perfectness is essential, since the hull of a set that is not uniformly perfect contains long thin tubes. In Section~\ref{sec:displace} we conclude that the displacement between the times $\eps$ and $T$ is at most $CT^{1/4}$ in the mean on compact sets, and Section~\ref{sec:proof} contains the proofs of Theorems~\ref{thm:main}(b) and~\ref{thm:rel}. Theorem~\ref{thm:cantor} and the corollaries are proved in Section~\ref{sec:corproofs} and Proposition~\ref{prop:example} in Section~\ref{sec:example}.

\subsection{Limitations and quoted preprints}\label{sec:preprints}
Three questions remain open. For sets of positive area it is not proved that two realizations with the same coefficient are equivalent. For uniformly perfect Cantor sets of zero area that are not removable, it is not decided whether the metric alone determines the set as in Theorem~\ref{thm:cantor}(a). The results do not cover sets that are not uniformly perfect; then the metric $h_U$ is not comparable with the metric $t_U$ in Section~\ref{sec:quoted}, and the bound of the thickness fails. The constants are not explicit, since some of them come from compactness arguments.

The proofs depend on three preprints. The paper~\cite{TomB} contains the theorems for curvature larger than $-1$. Its uniqueness theorem is used for Theorem~\ref{thm:main}(b), and its theorems on the existence with a prescribed coefficient and on the geometry of the realizations are used for Theorem~\ref{thm:pos}. Several of its lemmas are used for all main theorems; they are quoted in Section~\ref{sec:quoted}. It uses further preprints, which are listed there. The paper~\cite{TomZ} contains the theorem on closed surfaces for curvature larger than $-1$ in the form~\ref{P} below; its existence and uniqueness parts are due to Labourie~\cite{Lab92} and Schlenker~\cite{Sch06}, and the smooth dependence on the metric is taken from~\cite{TomZ}. The paper~\cite{DS26} contains the theorem on closed surfaces for the boundary of the convex core, which is~\ref{D} below. It is used for both parts of Theorem~\ref{thm:main}, for one convex co-compact group at a time. Theorem~\ref{thm:cantor}(a) and Corollary~\ref{cor:remov} use moreover the theorem of Kaufman and Wu in~\ref{Q3}, and Corollary~\ref{cor:klein} uses the theorem on the area of limit sets that is quoted in Section~\ref{sec:introklein}.

\section{Conventions and quoted results}\label{sec:conv}

\subsection{Notation}
Let $g$ be the metric of $\HH^3$, $D$ its Levi-Civita connection, $d$ the distance and $d_o=d(o,\cdot)$. Balls $B(x,r)$ are open. We compactify $\HH^3$ by $\Sph$ to the closed ball of the projective (Klein) model; convergence to points of $\Sph$ and Hausdorff convergence of closures refer to this closed ball. The \emph{ideal boundary} $\partial_\infty N$ of a closed convex set $N$ is the set of points of $\Sph$ in its closure. If $\partial_\infty N=\Lambda$ has at least two points, then $\hull(\Lambda)\subset N$, because the closure of $N$ is a convex subset of the closed ball of the projective model. If closed sets $\Lambda_j\subset\Sph$ converge to $\Lambda$, the closures of $\hull(\Lambda_j)$, which are the Euclidean convex hulls of $\Lambda_j$ in the projective model, converge to the closure of $\hull(\Lambda)$.

We fix a point $o\in\HH^3$. For $x\in\HH^3$ let $c_x$ be the visual metric of $x$ on $\Sph$. If $D$ is a round disc of $c_x$-radius $\theta<\pi/2$, the distance of $x$ from the half-space over $D$ is $-\log\tan(\theta/2)$. We have $c_x\le e^{d(x,y)}c_y$. For $\zeta\in\Sph$ let $\Delta(x,\zeta)$ be the open $c_x$-disc of radius $\pi/2$ with centre $\zeta$. The boundary of the half-space over it is the plane through $x$ orthogonal to the ray $[x,\zeta)$. Distances, areas and neighbourhoods on $\Sph$ refer to $c_o$ if nothing else is said.

For a convex set $N$ with smooth boundary let $\nn$ be the exterior unit normal, $B\xi=D_\xi\nn$ the shape operator, $k_1\le k_2$ its eigenvalues, $H=\tr B$, $P=H\id-B$ and $\II(\xi,\eta)=\langle B\xi,\eta\rangle=-\langle D_\xi\eta,\nn\rangle$. The curvature of $\partial N$ is $K=\det B-1$. By the Codazzi equation $\dvg B=\nabla H$, so $\dvg P=0$. On surfaces $\nabla$ is the Levi-Civita connection and $da$ the area. The curvature tensor is $R(X,Y)W=\langle X,W\rangle Y-\langle Y,W\rangle X$. We write $\Delta$ also for the trace of the second covariant derivative.

Let $w_k=e^{2\pi ik/3}$, $k=0,1,2$. By $\Delta$ we denote the unit disc with the hyperbolic metric $h_\Delta$ of curvature $-1$. We consider surfaces with complete metrics of constant curvature in $[-1,-\frac12]$ and call them hyperbolic surfaces for short; they need not be connected. The injectivity radius $\inj(\Sigma)$ is the infimum over all points. Conformal metrics are compared as length elements, and $\frac{h}{1-t}$ denotes the metric whose square of the length element is multiplied by $(1-t)^{-1}$; its curvature is $-1+t$ if that of $h$ is $-1$.

By $c$ and $C$ we denote positive constants that may change from line to line. They are \emph{universal} (numbers) if nothing else is said; otherwise the quantities on which they depend are written as arguments. Quasiconformal maps preserve the orientation. A homeomorphism is quasiconformal \emph{up to the orientation} if it or its composition with a reflection of its range is quasiconformal. An orientation-preserving homeomorphism of $\Sone$ is \emph{$q$-quasisymmetric} if it has a $q$-quasiconformal extension to $\Delta$. A \emph{$q$-quasicircle} is the image of $\Sone$ under a $q$-quasiconformal homeomorphism of $\Sph$.

A Kleinian group is a discrete subgroup of $\Ip=\PSL$. A torsion-free Kleinian group $\Gamma$ with an infinite limit set $\Lambda$ is \emph{convex co-compact} if $\hull(\Lambda)/\Gamma$ is compact. Then $(\Sph\setminus\Lambda)/\Gamma$ is compact, and $\Lambda$ has zero area if $\Lambda\ne\Sph$~\cite{Ahl66}.

\subsection{Quoted results on quasiconformal maps}\label{sec:quoted}
\begin{enumerate}[label=\textup{(Q\arabic*)}]
\item\label{Q1} The measurable Riemann mapping theorem~\cite[Ch.~V]{Ahl06}. If $q_j$-quasiconformal homeomorphisms $w_j$ of $\Sph$ converge uniformly to a homeomorphism $w$ and $q_j\to q$, then $w$ is $q$-quasiconformal~\cite[Ch.~II.5]{LV73}. A $1$-quasiconformal homeomorphism of $\Sph$ is a M\"obius transformation.
\item\label{Q2} Compactness~\cite[Ch.~II.5]{LV73}. For $d>0$ the $q$-quasiconformal homeomorphisms $w$ of $\Sph$ for which there are three points with mutual distances at least $d$ whose images have mutual distances at least $d$ form a compact set for uniform convergence, and $w\mapsto w^{-1}$ is continuous on it.
\item\label{Q3} Removable sets. If a closed set $L\subsetneq\Sph$ is removable, it has zero area. After a rotation we may assume that $L$ is a compact subset of $\C$, and then this is contained in~\cite[Prop.~5.7 and its proof]{You15}. The reason is a theorem of Kaufman and Wu~\cite{KW96}: if $L$ has positive area, there is a homeomorphism of $\Sph$ that is conformal on $\Sph\setminus L$ and maps a subset of $L$ of positive area onto a set of zero area, see~\cite[Sec.~4]{You15}. By~\ref{Q8} it is not quasiconformal.
\item\label{Q4} A homeomorphism of $\R\cup\{\infty\}$ that fixes $\infty$, preserves the orientation and satisfies $M^{-1}\le\frac{\tau(u+s)-\tau(u)}{\tau(u)-\tau(u-s)}\le M$ for all $u\in\R$, $s>0$ has a $q(M)$-quasiconformal extension to the upper half-plane~\cite[Ch.~IV]{Ahl06}.
\item\label{Q5} The extension of Douady and Earle~\cite{DE86}. Every orientation-preserving homeomorphism $\tau$ of $\Sone$ has an extension $E(\tau)$ to a homeomorphism of $\overline\Delta$ with $E(g\tau k)=gE(\tau)k$ for $g,k\in\PSU$. If $\tau$ is $q$-quasisymmetric, $E(\tau)$ is $q'(q)$-quasiconformal in $\Delta$. The map $\tau\mapsto E(\tau)|_\Delta$ is continuous for uniform convergence and locally uniform convergence.
\item\label{Q6} The metric definition~\cite[Ch.~IV.4]{LV73}. An orientation-preserving homeomorphism $k$ of $\C$ is quasiconformal if
\[
\sup_{x\in\C}\ \limsup_{s\to0}\frac{\max_{|z-x|=s}|k(z)-k(x)|}{\min_{|z-x|=s}|k(z)-k(x)|}<\infty ,
\]
and for a $q$-quasiconformal homeomorphism between plane domains this upper limit is at most $C(q)$ at every point. If $k$ is quasiconformal and the absolute value of its Beltrami coefficient is almost everywhere at most $\frac{q-1}{q+1}$, it is $q$-quasiconformal. Points and round circles are removable for quasiconformal homeomorphisms~\cite[Ch.~I.8]{LV73}.
\item\label{Q7} The modulus of a ring domain $R$ is $\bigl(\inf\int_R|\nabla u|^2\bigr)^{-1}$ over all locally Lipschitz functions $u$ that tend to $0$ at one boundary component and to $1$ at the other. By the theorem of Teichm\"uller~\cite[Ch.~II.1]{LV73} a ring domain that separates $\{0,z_1\}$ from $\{z_2,\infty\}$ has modulus at most $\frac1{2\pi}\log\bigl(16(|z_2|/|z_1|+1)\bigr)$. If a ring domain is contained in another one and separates its boundary components, its modulus is not larger. A $q$-quasiconformal map changes the modulus at most by the factor $q$. In particular the image of a uniformly perfect set with the constant $M$ under a $q$-quasiconformal homeomorphism of $\Sph$ is uniformly perfect with the constant $qM$.
\item\label{Q8} The analytic properties~\cite[Ch.~IV]{LV73}. A $q$-quasiconformal homeomorphism $w$ between plane domains belongs to $W^{1,2}_{\mathrm{loc}}$. At almost every point it is differentiable with $\det Dw>0$, and $|Dw|^2\le q\det Dw$ for the operator norm. In particular $\partial w\ne0$ almost everywhere. The integral of $\det Dw$ over a measurable set is the area of its image, and $w$ and $w^{-1}$ map sets of zero area to sets of zero area.
\end{enumerate}
For a closed set $\Lambda\subset\Sph$ and $\zeta\in\Omega=\Sph\setminus\Lambda$ let $t_\Omega(\zeta)$ be the infimum of the hyperbolic metrics $h_D(\zeta)$ of all round open discs $D$ with $\zeta\in D\subset\Omega$. The following statements hold if $\Lambda\neq\Sph$ has at least two points.
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item\label{T1} \cite[Lemma~3.2]{TomB}. If $\diam_{c_x}(\Lambda)\ge\eta$, then $t_\Omega\ge\tan(\eta/4)c_x$ on $\Omega$. If $\Delta(x,\zeta)\subset\Omega$, then $t_\Omega(\zeta)\le c_x(\zeta)$. If $d(x,\hull(\Lambda))\le R$, then $\diam_{c_x}(\Lambda)\ge c(R)>0$.
\item\label{T2} \cite[(3.2)]{TomB}. In a coordinate with $\infty\in\Lambda$ we have $t_\Omega\ge|dz|/\dist(z,\Lambda\setminus\{\infty\})$.
\item\label{T3} \cite[Lemma~11.2]{TomB}. If $\Lambda$ is uniformly perfect with the constant $M$, then $h_\Omega\le t_\Omega\le C(M)h_\Omega$. Moreover $h_\Omega/(1-T)$ is tame in the sense of~\cite[Def.~1.2]{TomB} for $0<T<1$.
\item\label{T4} \cite[Lemma~3.4]{TomB}. A quasiconformal homeomorphism $w$ of $\Sph$ is \emph{$d$-normalized at $(x,y)$}, for $x,y\in\HH^3$, if there are three points with mutual $c_x$-distances at least $d$ whose images have mutual $c_y$-distances at least $d$. For $q\ge1$, $\eta>0$ there is $d(q,\eta)>0$ such that a $q$-quasiconformal $w$ is $d$-normalized at $(x,y)$ if there are a closed set $E$ and a point $z$ with $\diam_{c_x}E\ge\eta$, $\diam_{c_y}w(E)\ge\eta$, $\dist_{c_x}(z,E)\ge\eta$ and $\dist_{c_y}(w(z),w(E))\ge\eta$. If $w$ is $q$-quasiconformal and $d$-normalized at $(x,y)$ and at $(x',y')$, then $C^{-1}d(x,x')-C\le d(y,y')\le C\,d(x,x')+C$ with $C=C(q,d)$.
\end{enumerate}

\subsection{Quoted results on convex sets and closed surfaces}
The three statements~\ref{B}, \ref{Bpa} and~\ref{Bchar} concern curvature larger than $-1$. For a convex set $N$ with interior points and smooth boundary let $\cG_N\colon\partial N\to\Sph$ map a point to the end of the exterior normal ray, and let $\widehat\cG_N\colon\partial N\cup\partial_\infty N\to\Sph$ be the extension of $\cG_N$ by the identity on $\partial_\infty N$, which is a homeomorphism~\cite[Lemma~3.1]{TomB}.
\begin{enumerate}[label=\textup{(B\arabic*)}]
\item\label{B} \emph{Uniqueness}~\cite[Thm.~1.3(b)]{TomB}. Let $L\subset\Sph$ be a closed set of zero area with at least three points, let $h$ be a tame metric on $U=\Sph\setminus L$, and let $N,N'$ be closed convex sets with interior points and smooth boundary. Let $\gamma\colon\partial N\cup\partial_\infty N\to\Sph$ and $\gamma'\colon\partial N'\cup\partial_\infty N'\to\Sph$ be homeomorphisms that map $\partial N$ and $\partial N'$ isometrically onto $(U,h)$, such that $\gamma\widehat\cG_N^{-1}$ and $\gamma'\widehat\cG_{N'}^{-1}$ are quasiconformal up to the orientation. Then there is exactly one isometry $A$ of $\HH^3$ with $A(N)=N'$ and $\gamma'A=\gamma$.
\item\label{Bpa} \emph{Existence with a prescribed coefficient}~\cite[Thm.~1.17(a)]{TomB}. Let $L\subsetneq\Sph$ be a closed set with at least three points, let $h$ be a tame metric on $U=\Sph\setminus L$, and let $\nu\in L^\infty(L)$ with $\norm\nu_\infty<1$. There are a closed convex set $N$ with interior points and smooth boundary and a homeomorphism $\gamma\colon\partial N\cup\partial_\infty N\to\Sph$ that maps $\partial N$ isometrically onto $(U,h)$, such that $\widehat\cG_N\gamma^{-1}$ is quasiconformal and its Beltrami coefficient is $\nu$ almost everywhere on $L$.
\item\label{Bchar} \emph{Distance from the hull}~\cite[Thm.~1.5]{TomB}. Let $N$ be a closed convex set with interior points and smooth boundary whose ideal boundary has at least two points and is not $\Sph$. Let $p$ be a quasiconformal homeomorphism of $\Sph$ such that $p\cG_N$ is conformal on $\partial N$, and suppose that the image of the metric of $\partial N$ under $p\cG_N$ is a tame metric on $p(\cG_N(\partial N))$. Then the function $d(\cdot,\hull(\partial_\infty N))$ is bounded on $N$.
\end{enumerate}
\begin{enumerate}[label=\textup{(G)}]
\item\label{G} \emph{Bounded geometry}~\cite[Lemma~3.5]{TomB}. Let $N$ be a closed convex set with interior points and smooth boundary of constant curvature $-1+t$, $t>0$, and injectivity radius at least $i$. Then $b\le B\le b^{-1}$ and $|\nabla^kB|\le b_k$ with positive constants that depend only on $t,i$ and $k$.
\end{enumerate}
\begin{enumerate}[label=\textup{(P)}]
\item\label{P} \emph{Closed surfaces, curvature larger than $-1$}~\cite[Thm.~4.1]{TomZ}, in the form of~\cite[(P) and Sec.~5.4]{TomB}. Let $\Mb$ be a compact connected orientable $3$-manifold with boundary $S\ne\emptyset$ whose interior carries a convex co-compact hyperbolic metric. A \emph{marked domain} is a triple $(E,\phi,X)$ of an oriented convex co-compact manifold $E=\HH^3/G$, an orientation-preserving homeomorphism $\phi\colon\Mb\to\overline E=(\HH^3\cup\Omega(G))/G$ and an embedding $X\colon S\to E$ onto the boundary of a compact convex domain, such that $\phi|_S$ is isotopic to the composition of $X$ with the identification of the boundary of the domain with $\partial\overline E$ by the exterior normal rays. For every smooth metric of curvature larger than $-1$ on $S$ there is a marked domain with smooth strictly convex boundary for which $X$ induces this metric, and it is unique up to orientation-preserving isometries. For a path of metrics $h_t$ that is smooth in all variables the marked domains can be chosen smooth in all variables. This means the following. Near each $t_0$ the group $G_t$ is the image of a representation $\chi_t$ of $\pi_1(\Mb)$ that corresponds to $\phi_t$, all $\chi_t(\gamma)$ are smooth in $t$, and the lifts of $X_t$ to the covering of $S$ are smooth in $(t,p)$ as maps to $\HH^3$. The boundary $S$ may be compressible.
\end{enumerate}
\begin{enumerate}[label=\textup{(D)}]
\item\label{D} \emph{Closed surfaces, boundary of the convex core}~\cite{DS26}. Let $\Mb$ be a compact $3$-manifold with boundary whose interior admits a complete convex co-compact hyperbolic metric. Let $\mathcal{CC}$ be the space of these metrics up to isotopy, and let $\mathcal T_{\partial M}$ be the Teichm\"uller space of $\partial\Mb$. Let $c(g)\in\mathcal T_{\partial M}$ be the conformal structure at infinity of $g\in\mathcal{CC}$, let $I(g)$ be the metric on the boundary of the convex core, with the marking by the retraction from infinity and with the abstract boundary if the convex core is contained in a surface~\cite[Sec.~2.7]{DS26}, and for $k\in(-1,0)$ let $I_k(g)$ be the metric, multiplied by $|k|$, of the closed surface of constant curvature $k$ that bounds a compact convex domain. Then $c$ and $I$ are homeomorphisms from $\mathcal{CC}$ to $\mathcal T_{\partial M}$~\cite[Thms.~2.2 and~1.1]{DS26}. The maps $I_k$ are homeomorphisms by the theorems of Labourie~\cite{Lab92} and Schlenker~\cite{Sch06}, see~\cite[Sec.~1.3.3]{DS26}, and $I_k\to I$ uniformly on compact sets for $k\to-1$ by a result of Mazzoli~\cite[Lemma~5.3]{DS26}.
\end{enumerate}

\subsection{Other quoted results}
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item\label{S1} A quasi-isometry of the hyperbolic plane extends to a homeomorphism of $\Sone$, and quasi-geodesics are at bounded distance from geodesics with the same ends; the bound depends only on the constants. Two $(A,A)$-quasi-isometries with the same boundary map have distance at most $C(A)$. A quasi-isometry of $\HH^3$ extends to a homeomorphism of $\Sph$~\cite[Thm.~11.108]{DK18} that is quasisymmetric~\cite[Thm.~22.36]{DK18}, hence quasiconformal up to the orientation. For the first statements see also~\cite[Ch.~11]{DK18}.
\item\label{S2} Homeomorphisms between closed oriented surfaces of genus at least two are homotopic to diffeomorphisms, homotopy equivalences are homotopic to homeomorphisms~\cite[Thms.~1.13 and~8.9]{FM12}, and homotopic homeomorphisms are isotopic~\cite{Eps66},~\cite[Thm.~1.12]{FM12}.
\item\label{S3} The theorem of Vietoris and Begle~\cite[Ch.~6.9, Thm.~15]{Spa66}: a closed continuous map onto a paracompact Hausdorff space whose fibres are contractible and compact induces an isomorphism of the \v Cech cohomology groups.
\item\label{S4} Payne and Weinberger~\cite{PW60,Beb03}: $\norm{u-\bar u}_{L^2(A)}\le\frac{\diam A}\pi\norm{\nabla u}_{L^2(A)}$ for bounded convex open sets $A\subset\R^3$ and $u\in H^1(A)$ with mean value $\bar u$.
\item\label{S5} Regularity up to the boundary~\cite[Thm.~4.18]{McL00}. Let $u\in H^1$ be a weak solution of $-\partial_j(a^{ij}\partial_iu)=F$ in a half ball $\{|x|<r,x_3>0\}$ with a smooth positive definite symmetric matrix $a$ (smooth up to $x_3=0$) and $F\in H^k$, $k\ge0$. Suppose that $u=0$ on $\{x_3=0\}$, or that the conormal derivative $a^{3i}\partial_iu$ on $\{x_3=0\}$ (in the weak sense) belongs to $H^{k+1/2}$. Then $u\in H^{k+2}$ in smaller half balls.
\item\label{S6} Let $g,k$ be orientation-preserving isometries of the hyperbolic plane that generate a discrete group without elliptic elements that is not elementary (for a discrete torsion-free group this means that it is not cyclic). Then $\sinh\frac{d(x,gx)}2\sinh\frac{d(x,kx)}2\ge1$ for all points $x$~\cite[Thm.~8.3.1]{Bea83}.
\item\label{S7} If $V\subset\Sph$ is open and connected and $K\subset\Sph$ is closed and totally disconnected, then $V\setminus K$ is connected. In fact $K$ has dimension $0$, and a connected surface is not separated by a closed set of dimension $0$~\cite[Ch.~II and~IV]{HW41}.
\end{enumerate}

\section{The boundary of a convex set}\label{sec:boundary}

\subsection{Definitions}
In this section $\Lambda\subsetneq\Sph$ is a closed set with at least three points, $\Omega=\Sph\setminus\Lambda$, and $N\subset\HH^3$ is a closed convex set with
\[
\partial_\infty N=\Lambda,\qquad N\subset\{d(\cdot,\hull(\Lambda))\le1\} ,
\]
which either has interior points or is equal to $\hull(\Lambda)$. No three points of $\Sph$ are on a line of the projective model. So if $N$ has no interior points, $\overline N$ is a two-dimensional compact convex subset of the closed disc $\overline Q$, where $Q$ is a plane. We say that $N$ is \emph{flat}. Then $\Lambda$ is contained in the circle $\partial_\infty Q$, and the relative boundary of $\overline N$ in the plane consists of $\Lambda$ and of disjoint complete geodesics, the \emph{edges}, one for each component of $\partial_\infty Q\setminus\Lambda$. The edges are locally finite in $Q$.

\begin{definition}\label{def:boundary}
If $N$ has interior points, $\partial N$ is the boundary of $N$ in $\HH^3$ and $\bd N=\partial N\cup\Lambda$ is the boundary of $\overline N$ in $\R^3$. If $N$ is flat, $\bd N$ is the double of $\overline N$ along its relative boundary, and $\partial N=\bd N\setminus\Lambda$. The surface $\partial N$ carries its path metric.
\end{definition}
In both cases $\bd N$ is homeomorphic to $\Sph$, as the boundary of a compact convex set with interior points or as the double of a closed disc, and $\partial N$ is an open subset of $\bd N$. There is a canonical map $\partial N\to N$, which is an inclusion if $N$ has interior points. For $p,p'\in\partial N$ we denote by $d(p,p')$ the distance of the images in $\HH^3$, and by $d_{\partial N}(p,p')\in[0,\infty]$ the distance for the path metric, which is $\infty$ if the points belong to different components.

Let $N^1=\{d(\cdot,N)\le1\}$ and $S_1=\partial N^1$. For $q\in\HH^3\setminus N$ let $\pi_N(q)\in\partial N$ be the nearest point of $N$; if $N$ is flat and this point is not on an edge, we take the copy of the point in the sheet on whose side $q$ lies. The map $\pi_N\colon\HH^3\setminus N\to\partial N$ is continuous, and it does not increase the lengths of curves, for the path metric of $\partial N$: in the flat case a curve in $\overline N$ that changes the sheet only at edges is a curve of the same length in the double. A supporting plane exists at every boundary point, so $\pi_N(S_1)=\partial N$.

\begin{lemma}\label{lem:normal}
Let $\cG\colon S_1\to\Sph$ map $x$ to the end of the exterior normal ray of $N^1$ at $x$. This is a homeomorphism from $S_1$ onto $\Omega$, and $\Delta(x,\cG(x))\subset\Omega$ for $x\in S_1$. If $x_j\in S_1$ and $x_j\to\xi\in\Lambda$ or $\cG(x_j)\to\xi\in\Lambda$, then both sequences converge to $\xi$.
\end{lemma}
\begin{proof}
The set $N^1$ is convex, its boundary is of class $C^1$, and $\partial_\infty N^1=\Lambda$. The open half-space beyond the tangent plane at $x$ does not meet $N^1$, so its ideal boundary $\Delta(x,\cG(x))$ does not meet $\Lambda$. For $\zeta\in\Omega$ there is a largest open horoball with centre $\zeta$ that does not meet $N^1$. Its boundary meets $N^1$ in exactly one point $x$, because horoballs are strictly convex, and $\cG(x)=\zeta$. Conversely, if $\cG(x)=\zeta$, the open horoball with centre $\zeta$ and $x$ on its boundary lies in the exterior half-space at $x$, so $x$ is this point. Hence $\cG$ is a continuous bijection onto $\Omega$. Let $x_j\to\xi\in\Lambda$ and fix $y\in N$. The angle at $x_j$ between the normal ray and $[x_j,y]$ is at least $\pi/2$, so the normal ray lies in the closed half-space beyond the plane through $x_j$ orthogonal to $[y,x_j]$. The Euclidean diameter of this half-space tends to $0$, so $\cG(x_j)\to\xi$. Thus $\cG$, extended by the identity on $\Lambda$, is a continuous bijection of the compact set $S_1\cup\Lambda$ onto $\Sph$, and hence a homeomorphism.
\end{proof}
For $z\in\Omega$ let
\[
x_N(z)=\cG^{-1}(z)\in S_1,\qquad r_N(z)=\pi_N(x_N(z))\in\partial N .
\]
The map $r_N\colon\Omega\to\partial N$ is called the \emph{retraction}; for $N=\hull(\Lambda)$ it is the map $r_\Lambda$ in Definition~\ref{def:real}. We have $r_N(z)=\pi_N(q)$ for all points $q$ of the ray from $r_N(z)$ through $x_N(z)$. If $\partial N$ is smooth, $r_N$ is the inverse of the normal map $\cG_N$, because the normal rays of $N$ and $N^1$ have the same ends. Let $\widehat r_N\colon\Sph\to\bd N$ be $r_N$ on $\Omega$ and the identity on $\Lambda$.

\begin{lemma}\label{lem:monotone}
The map $\widehat r_N$ is continuous and onto. Its fibres are compact and contractible, and preimages of connected sets are connected. For $r_N\colon\Omega\to\partial N$ the preimages of compact sets are compact.
\end{lemma}
\begin{proof}
Let $z_j\in\Omega$ and $z_j\to\xi\in\Lambda$. Then $x_N(z_j)\to\xi$ by Lemma~\ref{lem:normal}, and $r_N(z_j)$ has distance $1$ from $x_N(z_j)$, so $r_N(z_j)\to\xi$. This gives the continuity and the last statement. The fibre over $p\in\partial N$ is homeomorphic to the set of the exterior unit normal vectors of $N$ at $p$. If $N$ has interior points, this is the intersection of the unit sphere with a closed convex cone that contains no line. It contains with two vectors the shortest great arc between them, so it is contractible. If $N$ is flat, it is a point or, on an edge, a closed half-circle. A continuous map of a compact space onto a Hausdorff space is closed, and for closed maps with connected fibres the preimages of connected sets are connected.
\end{proof}
We orient $\partial N$ such that $\widehat r_N$ has degree $1$.

\begin{lemma}\label{lem:S}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $S_1$ is of class $C^{1,1}$, and its shape operator $B_1$, which is defined almost everywhere, satisfies $\tanh1\le B_1\le\coth1$. The map $\cG$ is locally bi-Lipschitz, and its differential at $x$ for the metric $c_x$ on $\Sph$ has almost everywhere singular values in $[1+\tanh1,1+\coth1]$.
\item For $0<a\le1$ a disc of radius $a$ in $S_1$ has area at least $ca^2$. For $y\in\HH^3$ and $s>0$ we have $\area(S_1\cap B(y,s))\le4\pi\sinh^2s$, and the area of the set of points of $\partial N$ whose images are in $B(y,s)$ is at most $4\pi\sinh^2s$.
\item If $\Lambda$ is uniformly perfect with the constant $M$, then $\cG\colon S_1\to(\Omega,h_\Omega)$ is bi-Lipschitz for the path metrics with a constant $C(M)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $x\in S_1$, and let $z$ be the nearest point of $N$. Then $B(z,1)\subset N^1$. Moreover $N$ lies in the closed half-space $E$ that is bounded by the plane through $z$ orthogonal to $[z,x]$ and does not contain $x$, so $N^1\subset\{d(\cdot,E)\le1\}$. Thus $S_1$ lies between a sphere of radius $1$ and an equidistant surface at distance $1$ from a plane, and both touch it at $x$. This holds at every point and gives the regularity and the bounds of $B_1$. The Jacobi field along the normal ray with the initial value $\xi$ and the derivative $B_1\xi$ is $\cosh(s)\xi+\sinh(s)B_1\xi$ up to parallel translation, and that which defines $c_x$ is $\sinh(s)\eta$. So the differential of $\cG$ is $\id+B_1$ at almost every point. The map $\cG$ is locally Lipschitz, since the normal is Lipschitz. Thus it is a homeomorphism that is quasiconformal up to the orientation, by the analytic definition~\cite[Ch.~IV.2]{LV73}. Its inverse is quasiconformal as well; it is absolutely continuous on almost all lines, both maps preserve null sets, and the differential of the inverse is bounded almost everywhere. By Fubini's theorem $\cG^{-1}$ is locally Lipschitz.

(b) Let $x,z$ be as in (a). In a direction at $z$ with the angle $\theta<\pi/2$ to $[z,x)$ the distance $s$ of $S_1$ from $z$ satisfies $s\ge1$ and $\sinh s\cos\theta\le\sinh1$. So $s\le2$ for $\theta\le\theta_0$ with a universal $\theta_0$. A supporting plane of $N^1$ at the point $p$ in this direction has distance at least $1$ from $z$; if $\beta$ is the angle between its normal at $p$ and the prolonged ray from $z$, then $\sinh1\le\sinh s\cos\beta$, and the length element of the radial graph $S_1$ is at most $\sinh s/\cos\beta\le\sinh^22/\sinh1$ times the angle. Therefore the disc of radius $a$ in $S_1$ around $x$ contains the graph over a cap of radius $ca$. The nearest point projection to $\overline{B(z,1)}$ does not increase the area, and the area of the cap in $\partial B(z,1)$ is a lower bound. For the other claims let $Q$ be $N^1$ or $N$. The nearest point projection maps $\partial B(y,s)$ onto the boundary of the convex set $Q\cap\overline{B(y,s)}$, or onto its double if $Q$ is flat, without increasing lengths for the path metrics. The part of $\partial Q$ over $B(y,s)$ is an open subset of this boundary with the same path metric locally.

(c) Let $x\in S_1$ and $\zeta=\cG(x)$. Since $d(x,\hull(\Lambda))\le2$ and $\Delta(x,\zeta)\subset\Omega$, we have $c\,c_x(\zeta)\le t_\Omega(\zeta)\le c_x(\zeta)$ by~\ref{T1}, and $h_\Omega\le t_\Omega\le C(M)h_\Omega$ by~\ref{T3}. So by~(a) the differentials of the locally Lipschitz maps $\cG$ and $\cG^{-1}$ are bounded by $C(M)$ almost everywhere, for the metrics of $S_1$ and $h_\Omega$. By Fubini's theorem almost all curves of a smooth family of parallel curves meet the exceptional null set in a set of length zero, and it follows that both maps are Lipschitz for the path metrics.
\end{proof}

\subsection{Convergence of the path metrics}
We now consider sequences. Let $N_j$ and $N$ be as in the previous subsection, with ideal boundaries $\Lambda_j\to\Lambda$, and suppose that $\overline N_j\to\overline N$. We write $r_j,x_j(\cdot),\pi_j$ and $r,x(\cdot),\pi$ for the maps that belong to $N_j$ and $N$.

\begin{lemma}\label{lem:dist}
Let $z_j,z_j'\in\Omega_j$ converge to $z,z'\in\Omega$. Then $x_j(z_j)\to x(z)$, the images of $r_j(z_j)$ in $\HH^3$ converge to that of $r(z)$, and
\[
d_{\partial N_j}(r_j(z_j),r_j(z'_j))\to d_{\partial N}(r(z),r(z'))\in[0,\infty] .
\]
If $x_j\in\partial N_j^1$ is a bounded sequence in $\HH^3$, the points $\cG_j(x_j)$ have a subsequence that converges to a point of $\Omega$.
\end{lemma}
\begin{proof}
\emph{Step 1: the surfaces at distance $1$.} The sets $N_j^1$ converge to $N^1$, since $d(\cdot,N_j)\to d(\cdot,N)$ locally uniformly. Let $x_j\in\partial N_j^1$ be bounded. For a subsequence $x_j\to x\in S_1$ and the exterior half-spaces converge. The limit is a half-space that does not meet the interior of $N^1$ and has $x$ on its boundary, so it is the exterior half-space at $x$, and $\cG_j(x_j)\to\cG(x)\in\Omega$. This proves the last claim. Now let $z_j\to z$ and $x_j=x_j(z_j)$. If $x_j$ is unbounded, then for a subsequence $x_j\to\xi\in\Sph$, and $\xi\in\Lambda$, since $x_j$ has distance at most $2$ from $\hull(\Lambda_j)$. There are points $y_j\in N_j$ in a fixed compact set, and as in the proof of Lemma~\ref{lem:normal} $z_j\to\xi$, a contradiction. So $x_j$ is bounded, and every limit point $x$ satisfies $\cG(x)=z$. Hence $x_j(z_j)\to x(z)$, and the nearest points of $N_j$ converge to that of $N$.

\emph{Step 2: outer points.} For $0<e<1$ let $q_j$ be the point of the segment from $r_j(z_j)$ to $x_j(z_j)$ at distance $e$ from $N_j$, and $q$ the corresponding point for $r(z)$ and $x(z)$. Then $q_j\to q$ and $\pi_j(q_j)=r_j(z_j)$. For large $j$ the segment $[q_j,q]$ does not meet $N_j$, because $B(q,e/2)$ does not. Since $\pi_j$ does not increase lengths,
\begin{equation}\label{eq:outer}
d_{\partial N_j}(r_j(z_j),\pi_j(q))\le d(q_j,q)\to0 .
\end{equation}
Let $q'$ be the corresponding point for $z'$.

\emph{Step 3: the upper bound.} Suppose that $l=d_{\partial N}(r(z),r(z'))<\infty$. We claim that for every $\nu>0$ and all sufficiently small $e$ there is a curve in $\HH^3\setminus N$ from $q$ to $q'$ of length at most $l+\nu$. Since the curve is compact, it does not meet $N_j$ for large $j$. We apply $\pi_j$ and~\eqref{eq:outer} and obtain $\limsup d_{\partial N_j}(r_j(z_j),r_j(z_j'))\le l+\nu$.

Let $N$ have interior points, $B(y,a)\subset N$, and let $\beta\subset\partial N$ be a curve from $p=r(z)$ to $p'=r(z')$ of length at most $l+\nu/4$, contained in $B(y,R')$. For $0<s<1$ let $E_s$ be the map that moves a point at the distance $u$ from $y$ to the distance $(1+s)u$ on the same ray. On $B(y,R'+1)$ it is $(1+Cs)$-Lipschitz with $C=C(R')$. For $q''\notin N$ or $q''\in\partial N$ the points $E_s(q'')$, $s>0$, are not in $N$, because $y$ is an interior point. We join $q$ to $E_s(q)$ on the ray, then to $E_s(p)$ by $E_s([q,p])$, then to $E_s(p')$ by $E_s(\beta)$, and in the same way to $q'$. The length is at most $C(R')s+(1+Cs)(2e+l+\nu/4)$.

Let $N$ be flat, contained in the plane $Q$. Then $\partial N$ is a complete hyperbolic surface, and there is a shortest geodesic $\beta$ from $p$ to $p'$. It either lies on an edge or meets the edges in finitely many points, because it is compact and the edges are locally finite. We replace each segment of $\beta$ in a sheet by the curve at distance $e$ over it on the corresponding side of $Q$, whose length is multiplied by $\cosh e$, and we join these curves near each crossing of an edge by a half-circle of radius $e$ around the crossing point in the plane orthogonal to the edge. If $\beta$ lies on an edge, we use one side. The points $q$ and $q'$ lie on this curve, if $p$ and $p'$ are not on edges; otherwise we add at the end an arc of such a half-circle. The curve is in $\HH^3\setminus N$, and its length is at most $l\cosh e+C(\beta)e$.

\emph{Step 4: the lower bound.} Suppose that $l_*=\liminf d_{\partial N_j}(r_j(z_j),r_j(z'_j))<\infty$. We pass to a subsequence and choose curves $\beta_j$ in $\partial N_j$ between these points whose lengths converge to $l_*$, parametrized proportionally to the arc length. Their images in $\HH^3$ converge uniformly for a subsequence to a curve $\beta$ in $N$ of length at most $l_*$ from $r(z)$ to $r(z')$. If $N$ has interior points, points of $\partial N_j$ converge to points of $\partial N$, because a ball around an interior point of $N$ is contained in $N_j$ for large $j$ by convexity. So $\beta\subset\partial N$, and $d_{\partial N}(r(z),r(z'))\le l_*$.

Let $N$ be flat, $N\subset Q$. If one of the points $r(z),r(z')$ lies on an edge, or if both lie in the same sheet, $\beta$ is a curve in one sheet that joins them. If they lie in different sheets and $\beta$ meets an edge, we change the sheet there and obtain a curve in $\partial N$ of the same length. It remains to exclude that $r(z)$ and $r(z')$ lie in different sheets while $\beta$ does not meet the edges. We use Euclidean coordinates $(y,x_3)$ of the projective model with a centre in $Q$ and $Q=\{x_3=0\}$. Then $\beta$ has a neighbourhood $W$ in $Q$ whose closure is contained in the relative interior of $N$. Points of $N_j$ converge to the vertices of polygons in $N$ whose interiors cover $\overline W$. So for large $j$ every line $\{y\}\times\R$ with $y\in W$ meets $N_j$, in a segment $\{y\}\times[h_-^j(y),h_+^j(y)]$, and $h^j_\pm\to0$ uniformly on $W$. The function $h_+^j-h_-^j\ge0$ is concave, so on a connected $W$ it is positive, or it is identically zero and $N_j$ is flat. In both cases the part of $\partial N_j$ over $W$ is the disjoint union of an upper and a lower sheet, which are open in it. The point $r_j(z_j)$ is on the upper sheet if $z$ is on the upper side of $Q$, because the segment from $r_j(z_j)$ to $x_j(z_j)$ does not meet $N_j$ in other points and converges to a vertical segment on the upper side; for the lower side the same argument applies after the reflection in $Q$. For large $j$ the curve $\beta_j$ stays over $W$, so it cannot join the two sheets, a contradiction.
\end{proof}

\begin{lemma}[Thurston]\label{lem:hullface}
$\partial\hull(\Lambda)$ is a complete hyperbolic surface of curvature $-1$.
\end{lemma}
\begin{proof}
Let $K=\hull(\Lambda)$. If $K$ is flat, $\partial K$ is the double of a closed subset of a plane that is bounded by complete geodesics, and the claim is clear. Let $K$ have interior points. Then $\partial K$ is closed in $\HH^3$ and locally the graph of a Lipschitz function, so its path metric induces the topology and is complete. It remains to show that every $p\in\partial K$ has a neighbourhood that is isometric to a disc of the hyperbolic plane.

Let $P_j\subset\Lambda$ be finite sets with $P_j\to\Lambda$, and let $K_j=\hull(P_j)$. Then $\overline K_j\to\overline K$, and there is a ball $B(y,a)$ contained in $K$ and in $K_j$ for large $j$. The surface $\partial K_j$ consists of ideal polygons that are glued along complete geodesics, so it is a complete hyperbolic surface. Let $z\in\Omega$ with $r(z)=p$, $z_j\to z$ and $p_j=r_j(z_j)$. A supporting plane of $K_j$ has distance at least $a$ from $y$, and as in the proof of Lemma~\ref{lem:S}(b) $\partial K_j$ is near $p_j$ a radial graph with centre $y$ over a disc of directions of a radius that depends only on $a$ and $d(y,p)$. Suppose that the injectivity radius of $\partial K_j$ at $p_j$ is $l/2<\infty$. Then there is a simple geodesic loop of length $l$ at $p_j$. If $l$ is smaller than a constant $s_1(a,d(y,p))>0$, the loop is contained in this graph, and it bounds a disc $E$ in it. By the theorem of Gauss and Bonnet $-\area(E)+\theta=2\pi$ with an exterior angle $\theta\le\pi$, which is impossible. Hence there are isometries $f_j$ from the disc $E_1=\{v\in\Delta:d_\Delta(0,v)<s_1/2\}$ onto the discs around $p_j$, with $f_j(0)=p_j$. Let $E_2$ be the concentric disc of radius $s_1/8$. For $v\in E_2$ let $f_j(v)=r_j(z_{j,v})$. The points $x_j(z_{j,v})$ are bounded in $\HH^3$. So by Lemma~\ref{lem:dist} there is a subsequence for which $z_{j,v}$ converges to a point $z_v\in\Omega$ for all $v$ in a countable dense subset of $E_2$ that contains $0$, with $z_{j,0}=z_j$. Let $f(v)=r(z_v)$. By Lemma~\ref{lem:dist} $d_{\partial K}(f(v),f(v'))=\lim d_{\partial K_j}(f_j(v),f_j(v'))=d_\Delta(v,v')$. Hence $f$ extends to a distance-preserving map $f\colon E_2\to\partial K$ with $f(0)=p$. If $p'\in\partial K$ is close to $p$, $p'=r(z')$, $z_j'\to z'$, then $d_{\partial K_j}(p_j,r_j(z'_j))\to d_{\partial K}(p,p')$ is small, so $r_j(z_j')=f_j(v_j)$ with $v_j\in E_2$. For a limit point $v$ of $v_j$ and $v'$ in the dense set $d_{\partial K}(p',f(v'))=\lim d_\Delta(v_j,v')=d_\Delta(v,v')$, and $p'=f(v)$. Thus $f$ maps a small disc isometrically onto a disc around $p$.
\end{proof}

\section{Uniformly perfect sets}\label{sec:up}

\subsection{Boundary surfaces}
Let $0\le t\le\frac12$. For a closed set $\Lambda\subsetneq\Sph$ with at least three points let $\cN_t(\Lambda)$ be the set of closed convex sets $N$ with $\partial_\infty N=\Lambda$ and
\[
N\subset\{d(\cdot,\hull(\Lambda))\le\artanh\sqrt t\}
\]
such that, if $t>0$, $N$ has interior points and $\partial N$ is smooth of constant curvature $-1+t$. Since $\artanh\sqrt{1/2}<0.89$, the results of Section~\ref{sec:boundary} apply, and $\cN_0(\Lambda)=\{\hull(\Lambda)\}$. The following criterion shows that $N$ belongs to $\cN_t(\Lambda)$ if its distance from the hull is known to be bounded.

\begin{proposition}\label{prop:dist}
Let $\Lambda\subsetneq\Sph$ be a closed set with at least three points and $t\in(0,\frac12]$. Let $N$ be a closed convex set with interior points, $\partial_\infty N=\Lambda$ and smooth boundary of constant curvature $-1+t$. Suppose that $\inj(\partial N)>0$ and that $d(\cdot,\hull(\Lambda))$ is bounded on $N$. Then $N\in\cN_t(\Lambda)$.
\end{proposition}
\begin{proof}
Let $u=d(\cdot,\hull(\Lambda))$ and $s=\sup_Nu$. We have to show $\tanh^2s\le t$, and we may assume $s>0$. Let $p\in N$ with $u(p)>0$, and let $y$ be the nearest point of $\hull(\Lambda)$. This is the nearest point for all points of the ray from $y$ through $p$, so $u$ is the distance from $y$ on this ray. Since $u\le s$ on $N$, the ray leaves $N$, and it does so at a point $p'\in\partial N$ with $u(p')\ge u(p)$. Hence there are points $p_j\in\partial N$ with $u(p_j)\to s$. The surface $\partial N$ need not be compact modulo isometries, so we pass to a limit.

Let $a_j\in\Ip$ with $a_j(p_j)=o$, $N_j=a_j(N)$ and $\Lambda_j=a_j(\Lambda)$. By~\ref{G} the shape operator of $\partial N_j$ is bounded, bounded from below by a positive constant, and has bounded derivatives, with constants that do not depend on $j$. So $\partial N_j$ contains a graph $S_j$ over a disc of a fixed radius in the tangent plane at $o$, with uniformly bounded derivatives. For a subsequence $S_j$ converges smoothly to a surface $S_*$ through $o$, whose shape operator has the determinant $t$, and the closures of $N_j$ converge to the closure of a closed convex set $N_*$. Since $N_j$ lies on one side of every tangent plane of $S_j$, $N_*$ lies on the corresponding side of every tangent plane of $S_*$, and $S_*\subset\partial N_*$. By~\ref{T1} the diameter of $\Lambda_j$ is at least a positive number $c(s)$, because $d(o,\hull(\Lambda_j))\le s$. For a further subsequence $\Lambda_j$ converges to a closed set $\Lambda_*$ with at least two points, and the closures of $\hull(\Lambda_j)$ converge to that of $\hull(\Lambda_*)$. Therefore $d(\cdot,\hull(\Lambda_j))\to d(\cdot,\hull(\Lambda_*))$ locally uniformly on $\HH^3$, and
\[
d(\cdot,\hull(\Lambda_*))\le s\ \text{ on }N_*,\qquad d(o,\hull(\Lambda_*))=s .
\]

Let $y$ be the point of $\hull(\Lambda_*)$ nearest to $o$, and let $E$ be the closed half-space that contains $\hull(\Lambda_*)$ and whose boundary plane passes through $y$ and is orthogonal to $[y,o]$. Then $N_*\subset E_s=\{d(\cdot,E)\le s\}$ and $o\in\partial N_*\cap\partial E_s$. The shape operator of $\partial E_s$ is $\tanh(s)\id$. Since $N_*\subset E_s$, the shape operator $B$ of $S_*$ at $o$ is at least $\tanh(s)\id$, and $t=\det B\ge\tanh^2s$.
\end{proof}

A \emph{boundary surface} over $\Lambda$ is a pair $(\Sigma,\rho)$ of a hyperbolic surface and a map $\rho\colon\Omega\to\Sigma$ that is either $(\partial N,r_N)$ with $N\in\cN_t(\Lambda)$ or $((\Omega,h_\Omega),\id)$. In the first case the surface is complete, because $\partial N$ is closed in $\HH^3$.

\begin{lemma}\label{lem:inj}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\Lambda$ is uniformly perfect with the constant $M$ and $\Sigma$ is a boundary surface over $\Lambda$, then $\inj(\Sigma)\ge i_0(M)>0$.
\item If $N\in\cN_t(\Lambda)$ and $\inj(\partial N)\ge i>0$, then $\Lambda$ is uniformly perfect with a constant $M_0(i)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\Sigma$ have the curvature $-k^2$, $\frac12\le k^2\le1$, and let $p\in\Sigma$ be a point with $2k\inj_p(\Sigma)<1$. Let $\Delta\to\Sigma_1$ be the universal covering of the component of $p$, where $h_\Delta$ corresponds to $k^2$ times the metric of $\Sigma$. There are a lift $x_0$ of $p$ and a deck transformation $g\neq1$ with $d_\Delta(x_0,gx_0)<1$. We may assume that $g$ is not a proper power, since the displacement of a root of $g$ is not larger. Let $G=\{x:d_\Delta(x,gx)<1\}$. If $x$ and $\gamma x$ are in $G$ for a deck transformation $\gamma$, then $g$ and $\gamma^{-1}g\gamma$ move $x$ by less than $1$. By~\ref{S6} they generate a cyclic group, because $\sinh^2\frac12<1$. So $\gamma$ maps the set of the fixed points of $g$ on $\Sone$ to itself. The stabilizer of this set in the group of deck transformations is cyclic, since the group is discrete, torsion-free and orientation-preserving, and since $g$ is not a proper power, $\gamma$ is a power of $g$. Hence $A'=G/\langle g\rangle$ is embedded in $\Sigma_1$. If $g$ is hyperbolic with the translation length $l$, $G$ is the strip of half-width $s_l$ around the axis, where $\sinh\frac12=\cosh s_l\sinh\frac l2$, and $s_l\ge\log\frac1l-C$. If $g$ is parabolic, $G$ is a horodisc. The annulus $A'$ contains therefore, for every $s\le2\log\frac1l-C$, and for every $s>0$ in the parabolic case, an open annulus $A$ with compact closure that is bounded by two curves at constant distance $s$ from each other, and through every point of $A$ there is a closed curve parallel to the boundary whose $h_\Delta$-length is at most $2\sinh\frac12<1.05$. In fact, for a hyperbolic $g$ the curve at distance $r\le s_l$ from the axis has the length $l\cosh r\le2\sinh\frac l2\cosh s_l=2\sinh\frac12$, and for a parabolic $g$ the length $\varkappa$ of a horocycle satisfies $\varkappa=2\sinh\frac{d_\Delta(x,gx)}2$ at its points $x$. The core curve of $A$ is not contractible in $\Sigma_1$.

Let $\Sigma=\partial N$. We regard $A$ as a subset of the sphere $\bd N$. Its complement consists of two disjoint compact connected sets $E_1$ and $E_2$. Both meet $\Lambda$, because otherwise the core curve would be contractible in $\partial N$. By Lemma~\ref{lem:monotone} $\widehat r_N^{-1}(A)$ is a domain whose complement consists of the disjoint compact connected sets $\widehat r_N^{-1}(E_i)$. So it is a ring domain $R\subset\Omega$, and it separates $\Lambda$. Let $u\colon A\to(0,1)$ be the distance from $E_1$ for the metric $h_\Delta$, divided by $s$. The function $u\circ\pi_N$ on $\pi_N^{-1}(A)\cap S_1$ is locally Lipschitz with $|\nabla(u\circ\pi_N)|\le1/s$. By Lemma~\ref{lem:S}(a) $\cG$ changes the Dirichlet integral at most by a universal factor. We divide $A$ into at most $s+1$ pieces between parallel curves at distance at most $1$. Each piece has diameter at most $3$, so its preimage in $S_1$ lies in a ball of radius $5$ and has bounded area by Lemma~\ref{lem:S}(b). Therefore the Dirichlet integral of $u\circ r_N$ on $R$ is at most $C(s+1)/s^2$, and by~\ref{Q7} $M\ge\md R\ge s^2/(C(s+1))$. This bounds $s$, excludes the parabolic case and gives $l\ge c(M)$. Since $\inj_p(\Sigma)\ge l/2$, the claim follows.

If $\Sigma=(\Omega,h_\Omega)$, the same argument applies with $R=A$; the area of a piece is bounded, since $A$ is an annulus with parallel curves of length at most $2\sinh\frac12$.

(b) Let a ring domain in $\Omega$ of modulus $m_0$ separate two points of $\Lambda$. We choose the coordinate such that $0$ and $\infty$ are points of $\Lambda$ in different components $E_1$, $E_2$ of its complement. Let $\varrho_1=\max_{E_1}|\zeta|$ and $\varrho_2=\min_{E_2}|\zeta|$. If $E_1=\{0\}$ or $E_2=\{\infty\}$, we replace $\varrho_1$ by an arbitrarily small or $\varrho_2$ by an arbitrarily large positive number. We apply the theorem of Teichm\"uller in~\ref{Q7} to $0$, a point $z_1\in E_1$ with $|z_1|=\varrho_1$, a point $z_2\in E_2$ with $|z_2|=\varrho_2$, and $\infty$. So we may assume $\varrho_2/\varrho_1\ge\frac1{16}e^{2\pi m_0}-1$. For $m_0\ge m_1$, a universal number, the round ring $\{\varrho_1<|\zeta|<\varrho_2\}$ is contained in $\Omega$, separates $0$ from $\infty$, and its modulus $m$ is at least $m_0-1$. We scale such that it is $\{1<|\zeta|<e^{2\pi m}\}$. Let $(\zeta,\tau)$ be the coordinates of the upper half-space, let $g_0$ be the geodesic from $0$ to $\infty$, and let $s=\frac12\log(|\zeta|^2+\tau^2)$, the coordinate of the projection to $g_0$.

\emph{Claim.} Points of $\hull(\Lambda)$ with $3\le s\le2\pi m-3$ have distance at most $\frac14$ from $g_0$. Let $p=(\zeta,\tau)$ be such a point, $v$ its distance from $g_0$, and $\zeta\ne0$. Then $|\zeta|=e^s\tanh v$. The disc with the centre $a\zeta/|\zeta|$ and the radius $a-1$, $a=4e^s$, is contained in the ring. So $p$ is not in the open half-space over it, that is, $a^2-2ae^s\tanh v+e^{2s}\ge(a-1)^2$. This gives $\tanh v\le\frac{e^s}{2a}+\frac1{e^s}\le\frac18+e^{-3}$, and $v\le\frac14$.

The projection to $g_0$ is $1$-Lipschitz, and $N$ is in the $1$-neighbourhood of $\hull(\Lambda)$. So points of $N$ with $4\le s\le2\pi m-4$ have distance at most $\frac54$ from $g_0$. The function $s$ extends to a continuous function on $\bd N$ with values in $[-\infty,\infty]$. The sets $\{s=\mathrm{const}\}$ are planes orthogonal to $g_0$; in the projective model for which $g_0$ is a diameter they are parallel Euclidean planes. Since $\overline N$ contains $0$ and $\infty$, these planes meet the convex set $\overline N$ in relatively interior points, and for $4\le b\le2\pi m-4$ the sets $\{s\le b\}$ and $\{s\ge b\}$ in $\bd N$ are closed discs. This is true for the boundary of a convex set with interior points and for the double of a two-dimensional convex set. Let $A=\{4<s<2\pi m-4\}\subset\partial N$ with $m>2$. This is an open annulus, and both discs in its complement meet $\Lambda$, so its core curve is not contractible in $\partial N$. The function $s$ is $1$-Lipschitz on $\partial N$. The area of $A$ is at most $Cm$ by Lemma~\ref{lem:S}(b), since each piece of length $1$ is in a ball of radius $3$. By~\ref{Q7} $\md A\ge(2\pi m-8)^2/(Cm)$. Let $\Delta/\langle g\rangle$ be the annular covering of the component of $\partial N$ that belongs to the core curve of $A$. The annulus $A$ lifts to it and separates its ends. If $g$ is hyperbolic with translation length $l$, the modulus of $\Delta/\langle g\rangle$ is $\pi/l$; so $\md A\le\pi/l$, while $l\ge ci$. If $g$ were parabolic, $\inj(\partial N)$ would be $0$. This bounds $m$ and $m_0$ in terms of $i$.
\end{proof}

\subsection{Close maps}
Let $X$ be a surface and $\Sigma$ a hyperbolic surface. Two continuous maps $a,b\colon X\to\Sigma$ are \emph{$C$-close} if they are homotopic by a homotopy whose tracks have length at most $C$, and \emph{close} if this holds for some $C$. We use the following remarks.
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item\label{E1} Let $X$ be connected with the universal covering $\widetilde X$. If $a$ and $b$ are $C$-close, the lifts $\widetilde a,\widetilde b$ to the universal coverings that are joined by the lift of the homotopy satisfy $d(\widetilde a,\widetilde b)\le C$, and there is one homomorphism $\theta$ of the groups of deck transformations with $\widetilde ag=\theta(g)\widetilde a$ and $\widetilde bg=\theta(g)\widetilde b$. Conversely, lifts with these properties are joined by the homotopy along the shortest geodesics, which commutes with $g$ and $\theta(g)$. So $a$ and $b$ are $C$-close.
\item\label{E2} A continuous map $u\colon\Sigma\to\Sigma'$ of hyperbolic surfaces is a \emph{coarse equivalence with the constant $A$} if it induces a bijection of the components and isomorphisms of the fundamental groups and if its lifts to the universal coverings are $(A,A)$-quasi-isometries. If $a$ and $b$ are $C$-close, $ua$ and $ub$ are $(AC+A)$-close. If conversely $ua$ and $ub$ are $C$-close, then $a$ and $b$ are $C'$-close with $C'=C'(A,C)$. In fact, let $X$ be connected. Then $a$ and $b$ have values in the same component. Let $\widetilde a$ be a lift of $a$ and $\widetilde u$ a lift of $u$. The homotopy that begins at $\widetilde u\widetilde a$ ends at a lift of $ub$, and since $u$ induces an isomorphism of the groups of deck transformations, this lift is $\widetilde u\widetilde b$ for a lift $\widetilde b$ of $b$. The distance of $\widetilde a$ and $\widetilde b$ is bounded, the homomorphisms that belong to them agree after composition with the isomorphism, and~\ref{E1} applies.
\item\label{E3} A $q$-quasiconformal homeomorphism between hyperbolic surfaces is a coarse equivalence with a constant $A(q)$. Its lift is a $q$-quasiconformal homeomorphism of $\Delta$, up to the orientation; by~\ref{Q2} and reflection such homeomorphisms $f$ with $f(0)=0$ form a compact set, so $d_\Delta(x,y)\le1$ implies $d_\Delta(f(x),f(y))\le A(q)$, and the same is true for the inverse maps.
\end{enumerate}

\begin{lemma}\label{lem:retract}
Let $(\Sigma,\rho)$ be a boundary surface over $\Lambda$, and let $\Lambda$ be uniformly perfect with the constant $M$. Then $\rho\colon(\Omega,h_\Omega)\to\Sigma$ is onto and is a coarse equivalence with a constant $A(M)$.
\end{lemma}
\begin{proof}
We may assume $\Sigma=\partial N$ and $\rho=r_N$. By Lemma~\ref{lem:S}(c) we can replace $(\Omega,h_\Omega)$ by $S_1$ and $r_N$ by $\pi=\pi_N|_{S_1}$. Let $\Sigma_1$ be a component of $\Sigma$. By Lemma~\ref{lem:monotone} $V=\pi^{-1}(\Sigma_1)$ is connected, open and closed. So $\pi$ induces a bijection of the components. Let $\widetilde\Sigma_1\to\Sigma_1$ be the universal covering, and let $\widetilde V\to V$ be the pull-back of this covering by $\pi$, with the map $\widetilde\pi\colon\widetilde V\to\widetilde\Sigma_1$. This map is proper, and it has the same fibres as $\pi$. Hence preimages of connected sets are connected, and $\widetilde V$ is a connected surface that is not compact. By~\ref{S3} $H^1(\widetilde V;\mathbb Z)\cong H^1(\widetilde\Sigma_1;\mathbb Z)=0$. The fundamental group of a surface that is not compact is free, and a free group with trivial $\mathrm{Hom}(\cdot,\mathbb Z)$ is trivial. Hence $\widetilde V$ is the universal covering of $V$, $\widetilde\pi$ is a lift of $\pi$, and $\pi$ induces an isomorphism of the groups of deck transformations.

The map $\widetilde\pi$ is $1$-Lipschitz and onto. Let $i=\min(i_0(M),1)$ with the constant of Lemma~\ref{lem:inj}, and let $\beta$ be a curve in $\widetilde\Sigma_1$ of length at most $i$. The set $E=\widetilde\pi^{-1}(\beta)$ is compact and connected. Let $x_1,\dots,x_m\in E$ have mutual distances at least $\frac12$, and let $a=i/4$. Suppose that the images in $V$ of the discs of radius $a$ around $x_k$ and $x_l$, $k\neq l$, intersect. Then there is a curve of length smaller than $2a$ in $V$ from the image of $x_k$ to that of $x_l$, and its lift that begins at $x_k$ ends at $gx_l$ with a deck transformation $g$. So $d(\widetilde\pi(x_k),g\widetilde\pi(x_l))<2a$, while $d(\widetilde\pi(x_k),\widetilde\pi(x_l))\le i$. Hence $g$ moves $\widetilde\pi(x_l)$ by less than $2a+i<2i_0(M)$, so $g=1$, and $d(x_k,x_l)<2a\le\frac12$, a contradiction. The images of the discs are therefore disjoint. They are contained in a ball of radius $4$ of $\HH^3$, because $E$ is mapped into the $1$-neighbourhood of the image of $\beta$. By Lemma~\ref{lem:S}(b) $m\le C(M)$. For a maximal set the open discs of radius $\frac12$ around $x_1,\dots,x_m$ cover $E$, and since $E$ is connected, $\diam E\le m+1$. For arbitrary $x,y\in\widetilde V$ we divide the geodesic from $\widetilde\pi(x)$ to $\widetilde\pi(y)$ into segments of length at most $i$ and obtain $d(x,y)\le C(M)(d(\widetilde\pi(x),\widetilde\pi(y))+1)$.
\end{proof}

\begin{lemma}\label{lem:qi}
Let $\Psi\colon\Delta\to\Delta$ be an $(A,A)$-quasi-isometry, and let $\tau\colon\Sone\to\Sone$ be its boundary map. There is $d(A)>0$ such that $\tau(w_0),\tau(w_1),\tau(w_2)$ have mutual distances at least $d(A)$ if $\Psi(0)=0$. If $\tau$ preserves the orientation, it is $q_0(A)$-quasisymmetric.
\end{lemma}
\begin{proof}
Let $x$ be the centre of an ideal triangle with the vertices $a_1,a_2,a_3$. By~\ref{S1} $\Psi$ maps the geodesic $a_ia_k$ into the $C(A)$-neighbourhood of the geodesic $\tau(a_i)\tau(a_k)$. The distance of $x$ from the three sides is universal. So the distance of $\Psi(x)$ from $\tau(a_i)\tau(a_k)$ is at most a constant $l(A)$, and the visual distance $\theta$ of $\tau(a_i),\tau(a_k)$ from $\Psi(x)$ satisfies $\sin(\theta/2)\ge1/\cosh l(A)$. This is the first claim, for the visual metric of $\Psi(x)$ in general and with $x=\Psi(x)=0$ in particular.

For the second claim we pass to the upper half-plane and compose with isometries such that $\tau(\infty)=\infty$. Let $u\in\R$ and $s>0$, and let $y,y'$ be the centres of the ideal triangles $(u-s,u,\infty)$ and $(u,u+s,\infty)$. The distance $d(y,y')$ is universal, so $d(\Psi(y),\Psi(y'))\le C(A)$, and the images of the two triples have mutual visual distances at least $d'(A)$ as seen from $\Psi(y)$. The number
\[
\frac{\tau(u+s)-\tau(u)}{\tau(u)-\tau(u-s)}
\]
is the cross ratio of $\tau(u-s),\tau(u),\tau(u+s),\infty$. It is a quotient of two products of chordal distances, for the visual metric of $\Psi(y)$, of the pairs $\{\tau(u+s),\tau(u)\},\{\infty,\tau(u-s)\}$ and $\{\tau(u),\tau(u-s)\},\{\infty,\tau(u+s)\}$. Each pair is contained in the image of one of the two triples. So the quotient is in $[M_1^{-1},M_1]$ with $M_1=M_1(A)$, and~\ref{Q4} applies.
\end{proof}

\begin{lemma}\label{lem:qcmap}
Let $(\Sigma^0,\rho^0)$ and $(\Sigma,\rho)$ be boundary surfaces over $\Lambda^0$ and $\Lambda$, both uniformly perfect with the constant $M$, and let $X\colon\Sigma^0\to\Sigma$ be a homeomorphism that multiplies the path metric by a constant $\lambda\in[1/\sqrt2,\sqrt2]$. There are constants $q(M)$, $C(M)$ and a homeomorphism $\varphi\colon\Omega^0\to\Omega$ such that $\rho\varphi$ and $X\rho^0$ are $C(M)$-close and such that $\varphi$ is $q(M)$-quasiconformal up to the orientation on each component of $\Omega^0$. It preserves the orientation of a component if and only if $X$ preserves the orientation of the corresponding component. If $g$ and $\chi(g)$ are M\"obius transformations that preserve $\Lambda^0$ and $\Lambda$ and the convex sets to which $\Sigma^0$ and $\Sigma$ belong, and if $Xg=\chi(g)X$ on $\Sigma^0$, then $\varphi g=\chi(g)\varphi$.
\end{lemma}
\begin{proof}
Let $V^0$ be a component of $\Omega^0$ and $V$ the component of $\Omega$ with $\rho(V)=X\rho^0(V^0)$. Let $p^0\colon\Delta\to V^0$ and $p\colon\Delta\to V$ be conformal universal coverings. We identify the universal coverings of $\rho^0(V^0)$ and $\rho(V)$ with $\Delta$ and lift $\rho^0,X,\rho$ to maps $\widetilde\rho^0,\widetilde X,\widetilde\rho$ of $\Delta$. By Lemma~\ref{lem:retract} they are quasi-isometries with constants that depend on $M$; let $\tau$ be the composition of the boundary maps of $\widetilde\rho^0$, of $\widetilde X$ and of the inverse of the boundary map of $\widetilde\rho$. It is the boundary map of a quasi-isometry. If $\tau$ preserves the orientation, let $\widetilde\varphi=E(\tau)$; otherwise let $\widetilde\varphi(x)=E(\tau\kappa)(\bar x)$ with $\kappa(x)=\bar x$. By Lemma~\ref{lem:qi} and~\ref{Q5} $\widetilde\varphi$ is $q(M)$-quasiconformal up to the orientation. For a deck transformation $g$ of $p^0$ there is a deck transformation $\theta(g)$ of $p$ with $\tau g=\theta(g)\tau$, and $\theta$ is an isomorphism. So $\widetilde\varphi g=\theta(g)\widetilde\varphi$ by~\ref{Q5}, and $\widetilde\varphi$ induces a homeomorphism $\varphi\colon V^0\to V$. By~\ref{E3} and~\ref{S1} the quasi-isometries $\widetilde\rho\widetilde\varphi$ and $\widetilde X\widetilde\rho^0$, which have the same boundary map, have distance at most $C(M)$. They have the same behaviour under deck transformations, so by~\ref{E1} $\rho\varphi$ and $X\rho^0$ are $C(M)$-close. Other choices of the coverings and lifts change $\tau$ to $g_1\tau g_2$ with $g_1,g_2\in\PSU$ that are lifts of the identity, or of conformal maps between the components, and by~\ref{Q5} the map $\varphi$ does not depend on the choices. This gives the last claim. The statement on the orientation holds because $\rho^0$ and $\rho$ preserve the orientation, and the map $\tau$ preserves the orientation if and only if $\widetilde X$ does.
\end{proof}

\subsection{Gluing}
\begin{lemma}\label{lem:gluing}
Let $L\subsetneq\Sph$ be closed and uniformly perfect, $U=\Sph\setminus L$, and let $F$ be a homeomorphism of $\Sph$ that is quasiconformal up to the orientation. Let $\varphi\colon U\to F(U)$ be a homeomorphism that is $q$-quasiconformal up to the orientation on each component and close to $F|_U$ for the metric $h_{F(U)}$. Then the map $w$ that is $\varphi$ on $U$ and $F$ on $L$ is a homeomorphism of $\Sph$ that is quasiconformal up to the orientation. If $L$ has zero area, its dilatation is at most $q$.
\end{lemma}
\begin{proof}
Let $k=F^{-1}\varphi$ on $U$ and $k=\id$ on $L$. By~\ref{E3} and~\ref{E2} $k|_U$ is close to the identity of $U$. In particular it preserves the components, and its lifts to $\Delta$ that are close to the identity have the identity as boundary map. So $k$ preserves the orientation, and it is quasiconformal on $U$ with a uniform bound of the dilatation. There is a constant $C_1$ such that every $z\in U$ is joined to $k(z)$ by a curve in $U$ of $h_U$-length at most $C_1$.

Choose a coordinate with $\infty\in L$, and let $\delta(z)=\dist(z,L\setminus\{\infty\})$. By~\ref{T2} and~\ref{T3} $h_U\ge c|dz|/\delta$. Since $\delta$ is $1$-Lipschitz, $\log\delta$ varies on the curve by at most $C_1/c$, and there is $C_2$ with
\[
|k(z)-z|\le C_2\,\delta(z),\qquad|k^{-1}(z)-z|\le C_2\,\delta(z)\qquad(z\in U) .
\]
So $k(z)\to x$ if $z\in U$ tends to a finite point $x\in L$, and with another coordinate the same holds for $x=\infty$. Thus $k$ is a continuous bijection of $\Sph$ and a homeomorphism. Let $x\in L$ be finite and $|z-x|=s$. Then $\delta(z)\le s$ for $z\in U$, and $|k(z)-x|\le(1+C_2)s$; for $z\in L$ this is trivial. For $y=k(z)$ the same bound for $k^{-1}$ gives $s\le(1+C_2)|y-x|$. Thus the quotient in~\ref{Q6} is at most $(1+C_2)^2$ at the points of $L\setminus\{\infty\}$, and at the points of $U$ it is bounded because $k$ is quasiconformal there. Hence $k$ is quasiconformal on $\C$, and on $\Sph$, since points are removable. Therefore $w=Fk$ is quasiconformal up to the orientation. If $L$ has zero area, the dilatation of $w$ is almost everywhere that of $\varphi$.
\end{proof}

\begin{lemma}\label{lem:extend}
Let $L,L'\subsetneq\Sph$ be closed sets with at least three points, let $w$ be a homeomorphism of $\Sph$ with $w(L)=L'$, and let $X\colon\Sph\setminus L\to\partial\hull(L')$ be a homeomorphism such that the distance in $\HH^3$ of $X(z)$ and $r_{L'}(w(z))$ is bounded for $z\in\Sph\setminus L$. Then the map that is $X$ on $\Sph\setminus L$ and $w$ on $L$ is a homeomorphism from $\Sph$ onto $\bd\hull(L')$.
\end{lemma}
\begin{proof}
The map is a bijection, and it is continuous on the open set $\Sph\setminus L$ and on $L$. Let $z_j\in\Sph\setminus L$ and $z_j\to\xi\in L$. Then $w(z_j)\to w(\xi)$, and $r_{L'}(w(z_j))\to w(\xi)$ by Lemma~\ref{lem:monotone}. Points of $\HH^3$ with bounded distance from these points have the same limit in the closed ball. So $X(z_j)\to w(\xi)$. A continuous bijection of $\Sph$ onto the Hausdorff space $\bd\hull(L')$ is a homeomorphism.
\end{proof}

\begin{lemma}\label{lem:canonical}
Let $L\subsetneq\Sph$ be closed and uniformly perfect. There are a quasiconformal homeomorphism $p$ of $\Sph$ and a homeomorphism $\gamma\colon\bd\hull(L)\to\Sph$ such that $\gamma=p$ on $L$, $\gamma r_L$ and $p$ are close on $\Sph\setminus L$ for the hyperbolic metric of $\Sph\setminus p(L)$, and $(L,\gamma)$ is a quasiconformal realization of $(\Sph\setminus p(L),h_{\Sph\setminus p(L)})$ with the quasiconformal map $p^{-1}$ in Definition~\ref{def:real}.
\end{lemma}
\begin{proof}
Let $\Omega=\Sph\setminus L$. The construction in the proof of Lemma~\ref{lem:qcmap}, applied to the lift of $r_L\colon\Omega\to\partial\hull(L)$ and its boundary map, gives a homeomorphism $e\colon\Omega\to\partial\hull(L)$ that is close to $r_L$ and quasiconformal with a uniform bound of the dilatation. By~\ref{Q1} there is a quasiconformal homeomorphism $p$ of $\Sph$ with the Beltrami coefficient of $e$ on $\Omega$ and coefficient $0$ on $L$. Then $\gamma=pe^{-1}\colon\partial\hull(L)\to p(\Omega)$ is conformal, and it is an isometry onto $(p(\Omega),h_{p(\Omega)})$, because $\partial\hull(L)$ is a complete hyperbolic surface. The map $\gamma^{-1}=ep^{-1}$ on $p(\Omega)$ is close to $r_Lp^{-1}$. By Lemma~\ref{lem:extend}, applied to $p(L)$, $L$ and $w=p^{-1}$, $\gamma^{-1}$ together with $p^{-1}$ on $p(L)$ is a homeomorphism from $\Sph$ onto $\bd\hull(L)$. So $\gamma$, extended by $\gamma=p$ on $L$, is a homeomorphism. The closeness of $\gamma r_L$ and $p=\gamma e$ follows from that of $r_L$ and $e$, since $\gamma$ is an isometry.
\end{proof}

\subsection{Normalization}
\begin{lemma}\label{lem:norm}
Let $\Lambda^0,\Lambda\subsetneq\Sph$ be closed sets with at least three points, let $w$ be a $q$-quasiconformal homeomorphism of $\Sph$ with $w(\Lambda^0)=\Lambda$, let $N\in\cN_t(\Lambda)$ with $t\in[0,\frac12]$, $z\in\Sph\setminus\Lambda^0$ and $y\in\partial N$, and suppose $d(y,r_N(w(z)))\le C$. Let $x(z)$ be the point that belongs to $z$ in the surface at distance $1$ from $\hull(\Lambda^0)$. Then $w$ is $d$-normalized at $(x(z),y)$ with a constant $d=d(q,C)>0$.
\end{lemma}
\begin{proof}
We apply~\ref{T4} with $E=\Lambda^0$, the point $z$ and $x=x(z)$. By~\ref{T1} the $c_x$-diameter of $\Lambda^0$ and the $c_y$-diameter of $\Lambda$ are bounded from below by universal constants, since $d(x,\hull(\Lambda^0))=1$ and $d(y,\hull(\Lambda))\le1$. By Lemma~\ref{lem:normal} the $c_x$-distance of $z$ and $\Lambda^0$ is at least $\pi/2$. Let $y'=x_N(w(z))$. The $c_{y'}$-distance of $w(z)$ and $\Lambda$ is at least $\pi/2$, and $d(y',y)\le1+d(r_N(w(z)),y)\le1+C$. So the $c_y$-distance of $w(z)$ and $\Lambda$ is at least $\frac\pi2e^{-1-C}$.
\end{proof}

\section{Limits of isometries}\label{sec:limits}

Let $\Lambda_j\to\Lambda$ be closed sets that are uniformly perfect with a fixed constant $M$ and have diameter at least a fixed positive number, and suppose $\Lambda\neq\Sph$. As before $\Omega_j=\Sph\setminus\Lambda_j$ and $\Omega=\Sph\setminus\Lambda$. The limit $\Lambda$ is uniformly perfect with the constant $M$ as well. In fact, a ring domain in $\Sph\setminus\Lambda$ of modulus larger than $M$ that separates two points of $\Lambda$ contains a ring domain with the same properties whose closure is disjoint from $\Lambda$, and this ring domain is contained in $\Sph\setminus\Lambda_j$ and separates two points of $\Lambda_j$ for large $j$. A uniformly perfect set is infinite, since it has no isolated points.

We say that boundary surfaces $(\Sigma_j,\rho_j)$ over $\Lambda_j\to\Lambda$ \emph{converge} to the boundary surface $(\Sigma,\rho)$ over $\Lambda$ in one of the following two cases: either all of them are $\partial N_j$, $\partial N$ with $N_j\in\cN_{t_j}(\Lambda_j)$, $N\in\cN_t(\Lambda)$, $t_j\to t$ and $\overline N_j\to\overline N$; or all of them are the domains with their hyperbolic metrics.

\begin{lemma}\label{lem:distall}
Let $(\Sigma_j,\rho_j)$ converge to $(\Sigma,\rho)$, and let $z_j\to z\in\Omega$, $z_j'\to z'\in\Omega$. Then $d_{\Sigma_j}(\rho_j(z_j),\rho_j(z_j'))\to d_\Sigma(\rho(z),\rho(z'))\in[0,\infty]$.
\end{lemma}
\begin{proof}
For the first case this is Lemma~\ref{lem:dist}. Let $\Sigma_j=(\Omega_j,h_{\Omega_j})$. We show first that $h_{\Omega_j}\to h_\Omega$ locally uniformly on $\Omega$. Let $z\in\Omega$, let $f_j\colon\Delta\to\Omega_j$ be a universal covering of the component of $z$ with $f_j(0)=z$, and let $V$ be the component of $z$ in $\Omega$. The maps $f_j$ omit three points of $\Lambda_j$ with mutual distances bounded from below, so they form a normal family. Let $f$ be the limit of a subsequence. The set $\Omega_j$ contains a fixed disc around $z$, so $|f_j'(0)|$ is bounded from below, and $f$ is not constant. By the theorem of Hurwitz $f$ omits every point of $\Lambda$, because it is a limit of points that are omitted by $f_j$. So $f(\Delta)\subset V$, and by the lemma of Schwarz the density of $h_V$ at $z$ is at most $2/|f'(0)|$, which is the limit of the densities of $h_{\Omega_j}$. Conversely let $f_0\colon\Delta\to V$ be a universal covering with $f_0(0)=z$. For $\varrho<1$ the compact set $f_0(\{|v|\le\varrho\})$ is contained in $\Omega_j$ for large $j$, so the upper limit of the densities of $h_{\Omega_j}$ at $z$ is at most $\varrho^{-1}$ times that of $h_V$. Hence the densities converge at every point. In a fixed disc in $\Omega$ the logarithms of the densities are bounded with their derivatives, so the convergence is locally uniform.

If $z$ and $z'$ are joined by a curve in $\Omega$, its length for $h_{\Omega_j}$ converges to that for $h_\Omega$, and this gives the upper bound. Let $l$ be larger than the lower limit of the distances of $z_j$ and $z_j'$. For a subsequence they are joined in $\Omega_j$ by curves $\beta_j$ of $h_{\Omega_j}$-length at most $l$. After rotations of $\Sph$ that converge to the identity we may assume that a point $\infty$ belongs to all $\Lambda_j$. By~\ref{T2} and~\ref{T3} the Euclidean distance from $\Lambda_j\setminus\{\infty\}$ varies on $\beta_j$ by a bounded factor, and the Euclidean length of $\beta_j$ is bounded. So $\beta_j$ stays in a compact subset of $\C$ at a distance from $\Lambda_j$ that is bounded from below. There $h_{\Omega_j}\to h_\Omega$ uniformly, and a limit of the curves joins $z$ to $z'$ in $\Omega$ and has length at most $l$. Since $l$ is arbitrary, this is the lower bound.
\end{proof}

Let $(\Sigma_j,\rho_j)$ converge to $(\Sigma,\rho)$. We say that points $p_j=\rho_j(\zeta_j)\in\Sigma_j$ \emph{converge} to $p\in\Sigma$ if $\zeta_j$ stays in a compact subset of $\Omega$ for large $j$ and $\rho$ maps all limit points of $(\zeta_j)$ to $p$. For boundaries of convex sets the first condition holds if and only if the images of $p_j$ in $\HH^3$ are bounded, by Lemma~\ref{lem:dist}. So it does not depend on the choice of $\zeta_j$, and by Lemma~\ref{lem:distall} neither does $p$: if $\zeta$ and $\zeta'$ are limit points for two choices and the same subsequence, the distance of $\rho(\zeta)$ and $\rho(\zeta')$ is $0$. For domains $\zeta_j=p_j$ is unique. Distances of convergent sequences converge to the distance of the limits, and every $p\in\Sigma$ is a limit. If the distances of $p_j$ from a convergent sequence are bounded, a subsequence of $p_j$ converges; for domains this was shown in the proof of Lemma~\ref{lem:distall}.

\begin{lemma}\label{lem:cover}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $N_j\in\cN_{t_j}(\Lambda_j)$, $t_j\to t\in[0,\frac12]$, and let $\overline N_j$ converge to the closure of a closed convex set $N$. Then $N\in\cN_t(\Lambda)$.
\item Let $(\Sigma_j,\rho_j)\to(\Sigma,\rho)$, let $p_j\in\Sigma_j$ converge to $p\in\Sigma$, and let $f_j$ be universal coverings of the components of $p_j$ by $\Delta$ with $f_j(0)=p_j$, which are local isometries for a constant multiple of $h_\Delta$. For a subsequence there is a universal covering $f$ of the component of $p$ with $f(0)=p$ such that $f_j(v_j)\to f(v)$ for all sequences $v_j\to v$ in $\Delta$. We write $f_j\to f$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We have $\partial_\infty N=\Lambda$ and $N\subset\{d(\cdot,\hull(\Lambda))\le\artanh\sqrt t\}$, because $\hull(\Lambda_j)\subset N_j$ and points of $N_j$ have distance at most $\artanh\sqrt{t_j}$ from $\hull(\Lambda_j)$. If $t=0$, this gives $N=\hull(\Lambda)$ and $N\in\cN_0(\Lambda)$. Let $t>0$. We may assume $t_j\ge t/2$. By Lemma~\ref{lem:inj}(a) and~\ref{G} the shape operators of $\partial N_j$ and their derivatives are bounded, and the shape operators are bounded from below by a positive constant. So $\partial N_j$ contains near each of its points a graph over a disc of a fixed radius in the tangent plane with bounded derivatives and with second fundamental form bounded from below. The convex hulls of these graphs contain balls of a fixed radius. For $z\in\Omega$ the points $x_{N_j}(z)$, and hence also points of $\partial N_j$, are in a fixed compact set, by the first step in the proof of Lemma~\ref{lem:dist}. Hence $N$ has interior points. Points of $\partial N$ are limits of points of $\partial N_j$, and the graphs converge smoothly for subsequences to surfaces in $\partial N$. Hence $\partial N$ is smooth with curvature $-1+t$, and $N\in\cN_t(\Lambda)$.

(b) Let $d_j$ be the distance on $\Delta$ for the metric that makes $f_j$ a local isometry; the curvatures converge, and $d_j$ converges to a distance $d_*$. For $v\in\Delta$ the points $f_j(v)$ have bounded distance from $p_j$. So there is a subsequence for which $f_j(v)$ converges for all $v$ in a countable dense set $Z$ with $0\in Z$; let $f(v)$ be the limit. By Lemma~\ref{lem:distall} $d_\Sigma(f(v),f(v'))\le d_*(v,v')$ for $v,v'\in Z$, and $f$ extends continuously to $\Delta$ with this inequality. Let $v_j\to v$, and let $y$ be the limit of a convergent subsequence of $f_j(v_j)$. For $v'\in Z$ we have $d_\Sigma(y,f(v'))\le\lim d_j(v_j,v')=d_*(v,v')$, and this is small if $v'$ is close to $v$. Thus $y=f(v)$, and $f_j(v_j)\to f(v)$.

By Lemma~\ref{lem:inj}(a) $\inj(\Sigma_j)\ge i_0(M)$. So $f_j$ preserves the distances of points in discs of radius $i_0/2$, and by Lemma~\ref{lem:distall} so does $f$, for the limit metric. Let $p'\in\Sigma$ with $d_\Sigma(p',f(v))<i_0/4$, and let $p_j'\to p'$. Then $d_{\Sigma_j}(p_j',f_j(v))<i_0/4$ for large $j$, so $p'_j=f_j(v'_j)$ with $v_j'$ in the disc of radius $i_0/4$ around $v$, and $p'=f(v')$ for a limit point $v'$. Therefore $f$ maps every disc of radius $i_0/4$ isometrically onto a disc, and it is a covering of the component of $f(0)$.
\end{proof}

\begin{proposition}\label{prop:limit}
Let $(\Sigma_j^0,\rho_j^0)\to(\Sigma^0,\rho^0)$ be a convergent sequence of boundary surfaces over $\Lambda_j^0\to\Lambda^0$. Let $w_j$ be $q$-quasiconformal homeomorphisms of $\Sph$ that converge uniformly to a homeomorphism $w$, and let $\Lambda_j=w_j(\Lambda_j^0)$, where $\Lambda_j^0$ and $\Lambda_j$ are uniformly perfect with the constant $M$. Let $N_j\in\cN_{t_j}(\Lambda_j)$, $t_j\to t$, and let $X_j\colon\Sigma_j^0\to\partial N_j$ be homeomorphisms that multiply the path metrics by $\lambda_j\in[1,\sqrt2]$ such that $r_{N_j}w_j$ and $X_j\rho^0_j$ are $C$-close. Then for a subsequence $\lambda_j\to\lambda$ and the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\overline N_j$ converges to the closure of a set $N\in\cN_t(\Lambda)$, $\Lambda=w(\Lambda^0)$.
\item There is a homeomorphism $X\colon\Sigma^0\to\partial N$ that multiplies the path metric by $\lambda$, such that $X_j(p_j)\to X(p)$ if $p_j\to p\in\Sigma^0$. If $X_jf_j^0=f_j$ for universal coverings $f_j^0\to f^0$, then $f_j\to Xf^0$.
\item $r_Nw$ and $X\rho^0$ are $C$-close on $\Omega^0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Since $w_j\to w$ uniformly, $\Lambda_j\to\Lambda$. For a subsequence $\overline N_j$ converges, and Lemma~\ref{lem:cover} applies.

(b) Let $\Omega^0_j,\Omega^0$ be the complements of $\Lambda_j^0,\Lambda^0$. Let $z\in\Omega^0$ and $z_j\to z$. Then $w_j(z_j)\to w(z)\in\Omega$, and $r_{N_j}w_j(z_j)\to r_Nw(z)$. The point $X_j\rho^0_j(z_j)$ has distance at most $C$ from it, so it is bounded in $\HH^3$ and has a convergent subsequence. We choose a subsequence and a countable set $Z\subset\Sigma^0$ that is dense in every component, such that for every $p\in Z$ there is a sequence $p_j\to p$ for which $X_j(p_j)$ converges; let $X(p)$ be the limit. For $p,p'\in\Sigma^0$ and convergent sequences $p_j\to p$, $p_j'\to p'$, for which $X_j(p_j)$ and $X_j(p'_j)$ converge to $y$ and $y'$, we have
\begin{equation}\label{eq:scale}
d_{\partial N}(y,y')=\lim\lambda_jd_{\Sigma_j^0}(p_j,p_j')=\lambda\,d_{\Sigma^0}(p,p')\in[0,\infty] .
\end{equation}
So $X$ extends to a map on $\Sigma^0$ that multiplies distances by $\lambda$, including the value $\infty$, and as in the proof of Lemma~\ref{lem:cover} $X_j(p_j)\to X(p)$ if $p_j\to p$. The map $X$ is onto: let $y\in\partial N$, $y_j\to y$, $y_j=X_j\rho_j^0(z_j)$. Then $r_{N_j}w_j(z_j)$ has distance at most $C$ from $y_j$ and is bounded in $\HH^3$, so by Lemma~\ref{lem:dist} $w_j(z_j)$ has a limit point in $\Omega$. Since $w_j^{-1}\to w^{-1}$ uniformly, $z_j$ has a limit point in $\Omega^0$. For this subsequence $p_j=\rho^0_j(z_j)$ converges to a point $p$, and $y=X(p)$. Hence $X$ is a homeomorphism. The last statement in~(b) is clear.

(c) For $z\in\Omega^0$ and large $j$ let $c_{j,z}\colon[0,1]\to\partial N_j$ be the track of the homotopy from $r_{N_j}w_j(z)$ to $X_j\rho_j^0(z)$, parametrized proportionally to the arc length. Its length is at most $C$. The points $r_{N_j}w_j(z)$ converge to $r_Nw(z)$. As in the proof of Lemma~\ref{lem:cover}(b) we obtain for a subsequence, which depends on $z$, a limit curve $c_z$ from $r_Nw(z)$ to $X\rho^0(z)$ of length at most $C$, with $c_{j,z}(s_j)\to c_z(s)$ if $s_j\to s$. Let $V$ be a component of $\Omega^0$ and $z_0\in V$. We fix $c_{z_0}$ and a subsequence that belongs to it. Let $\sigma\colon[0,1]\to V$ be a rectifiable curve from $z_0$ to $z$, and let $c_z$ be a limit curve for a further subsequence. We claim that the closed curve
\[
\ell=c_{z_0}\cdot(X\rho^0\sigma)\cdot c_z^{-1}\cdot(r_Nw\sigma)^{-1}
\]
is null-homotopic in $\partial N$. Let $\ell_j$ be the closed curve that is defined in the same way with $c_{j,z_0},X_j\rho_j^0,c_{j,z},r_{N_j}w_j$ and the same $\sigma$. It is null-homotopic in $\partial N_j$ by the homotopy between $r_{N_j}w_j$ and $X_j\rho_j^0$. The curves $\ell_j\colon\Sone\to\partial N_j$ are equicontinuous for the path metrics: this is clear for the first three parts, since $\rho_j^0$ is a coarse equivalence that is Lipschitz with the constant of Lemma~\ref{lem:S}(c); and $w_j\sigma$ is equicontinuous with values in a compact subset of $\Omega$, on which $r_{N_j}$ is Lipschitz for the spherical metric, uniformly for large $j$. Moreover $\ell_j(s_j)\to\ell(s)$ if $s_j\to s$. Let $f_j\to f$ be coverings of $\partial N_j$ and $\partial N$ as in Lemma~\ref{lem:cover} with $f_j(0)=\ell_j(1)$. The lift $\widetilde\ell_j$ of $\ell_j$ with $\widetilde\ell_j(1)=0$ is a closed curve. Since the injectivity radii are at least $i_0(M)$, the lifts are equicontinuous, and for a subsequence they converge uniformly to a closed curve $\widetilde\ell$ in $\Delta$. By Lemma~\ref{lem:cover} $f\widetilde\ell=\ell$. So $\ell$ is null-homotopic.

Let $\widetilde V\to V$ be the universal covering and $\widetilde z_0$ a point over $z_0$. We lift $X\rho^0$ to a map $a$ on $\widetilde V$, and we choose the lift $b$ of $r_Nw$ for which $b(\widetilde z_0)$ and $a(\widetilde z_0)$ are joined by a lift of $c_{z_0}$. The claim shows that for every $\widetilde z\in\widetilde V$ over $z$ the points $b(\widetilde z)$ and $a(\widetilde z)$ are joined by a lift of a curve $c_z$. So their distance is at most $C$. For $z=z_0$ and a closed curve $\sigma$ we can take $c_z=c_{z_0}$, because the subsequence for $z_0$ is fixed. Thus for every deck transformation $g$ the points $b(g\widetilde z_0)$ and $a(g\widetilde z_0)$ are joined by a lift of the same curve $c_{z_0}$. If $a g=\theta(g)a$ and $bg=\theta'(g)b$, then the lift of $c_{z_0}$ that begins at $\theta'(g)b(\widetilde z_0)$ ends at $\theta(g)a(\widetilde z_0)$, and it also ends at $\theta'(g)a(\widetilde z_0)$. Therefore $\theta=\theta'$, and~\ref{E1} proves the claim.
\end{proof}

\section{Schottky groups generated by reflections}\label{sec:groups}

\subsection{The groups}\label{sec:discs}
Let $L\subsetneq\Sph$ be closed and uniformly perfect with the constant $M$. For a small $\rho>0$ let $\{\xi_1,\dots,\xi_m\}$ be a maximal subset of $L$ with mutual distances at least $4\rho$. Let $\kappa=1/72$ and
\begin{equation}\label{eq:Di}
D_i=\{\zeta\in\Sph:\dist(\zeta,\xi_i)\le r\},\qquad\tan(r/2)=\kappa\tan(\rho/2) .
\end{equation}
So $\frac12\kappa\rho\le r\le\kappa\rho$. The discs $D(\xi_i,\rho)$ of radius $\rho$ are disjoint and the discs $D(\xi_i,4\rho)$ cover $L$. Let $z_i$ be the stereographic coordinate with $z_i(\xi_i)=0$ and $D_i=\{|z_i|\le1\}$, so $|z_i|=\tan(\theta/2)/\tan(r/2)$ at the distance $\theta$ from $\xi_i$, and $\operatorname{int}D(\xi_i,\rho)=\{|z_i|<1/\kappa\}$. Let $P_i$ be the plane over $\partial D_i$, $x_i$ the point of $P_i$ on the geodesic from $\xi_i$ to its antipode, and $j_i$ the reflection in $P_i$. The visual metric of $x_i$ is $c_{x_i}=2|dz_i|/(1+|z_i|^2)$. Let $\Gamma^*$ be the group generated by $j_1,\dots,j_m$, and let $\Gamma$ be its subgroup of index two that preserves the orientation. By the theorem of Poincar\'e $\Gamma^*$ is discrete and the free product of the groups $\{1,j_i\}$, and the complement $E$ of the open half-spaces over the discs $D_i$ is a fundamental domain. The group $\Gamma$ is free of rank $m-1$ and convex co-compact, and $(\HH^3\cup\Omega)/\Gamma$ is a handlebody of genus $m-1$, see~\cite[Sec.~4.1 and~4.4]{TomB}. Let $\Lambda$ be the limit set and $\Omega=\Sph\setminus\Lambda$; the set $\Lambda$ is totally disconnected, so $\Omega$ is connected. We have $\Lambda\subset\bigcup_iD_i$, and $\Lambda$ meets every $D_i$~\cite[Lemma~4.2(b)]{TomB}. Hence $\Lambda$ converges to $L$ for $\rho\to0$. We always take $\rho$ so small that $m\ge3$ and $\Lambda\neq\Sph$.

For $y\in E$ let $\ell(y)=\min_i\ell_i(y)\ge0$, where $e^{\ell_i(y)}$ is the Euclidean radius of the half-sphere with centre $\xi_i$ through $y$ in the half-space model with the coordinate $z_i$. We quote~\cite[Lemma~4.2(c),(d)]{TomB}; by~\cite[Sec.~4.4]{TomB} the discs~\eqref{eq:Di} are a disc system in the sense used there, with the constants $A_0=8/\kappa=576$ and $\Theta=1$ and a fineness $1/(10r)$ that tends to infinity for $\rho\to0$.
\begin{enumerate}[label=\textup{(W\arabic*)}]
\item\label{W1} There is a universal $C$ such that for $y\in E$ with $\ell(y)\ge l$ the $c_y$-Hausdorff distance of $L$ and $\Lambda$ is at most $Ce^{-l}$.
\item\label{W2} For $l\ge0$ there are $C(l)$ and $\rho(l)>0$ such that for $\rho\le\rho(l)$ and $y\in E$ with $\ell(y)\le l$ and $d(y,\hull(\Lambda))\le1$ we have $d(y,x_j)\le C(l)$ for some $j$.
\end{enumerate}

\begin{proposition}\label{prop:up}
There is a constant $M'=M'(M)$ such that $\Lambda$ is uniformly perfect with the constant $M'$ if $\rho$ is smaller than a number that depends on $M$ and $\diam L$.
\end{proposition}
\begin{proof}
Let a ring domain in $\Omega$ of large modulus $m_0$ separate two points of $\Lambda$. As in the proof of Lemma~\ref{lem:inj}(b) there is a coordinate for which $\Omega$ contains the ring $\{1<|\zeta|<e^{2\pi m}\}$ with $m\ge m_0-1$, and $\Lambda$ meets both components of its complement. Let $g_0$ be the geodesic from $0$ to $\infty$ and $y\in g_0$ the point at the height $e^{\pi m}$. With respect to $c_y$ the two components of the complement of the ring are the closed discs of radius $\theta=2\arctan e^{-\pi m}$ around two antipodal points $a$ and $b$. The set $\hull(\Lambda)$ meets the plane through $y$ orthogonal to $g_0$, and by the claim in the proof of Lemma~\ref{lem:inj}(b) $d(y,\hull(\Lambda))\le\frac14$. The set $\Lambda$ is invariant under $\Gamma^*$. We apply an element of $\Gamma^*$ and assume $y\in E$.

Let $\theta_1=\theta_1(M)\in(0,1)$ be such that $\frac1\pi\log\cot(\theta_1/2)>M$, and let $l=l(M)$ be such that $Ce^{-l}\le\theta_1/2$ in~\ref{W1}.

\emph{The case $\ell(y)\ge l$.} If $\theta\le\theta_1/2$, then by~\ref{W1} $L$ is contained in the closed $c_y$-discs of radius $\theta_1$ around $a$ and $b$ and meets both. The ring domain between these discs has the modulus $\frac1\pi\log\cot(\theta_1/2)>M$, a contradiction. So $\theta>\theta_1/2$.

\emph{The case $\ell(y)\le l$.} For small $\rho$ there is $j$ with $d(y,x_j)\le C(l)$, by~\ref{W2}. Let $R=e^{2\pi(M+1)}$ and $\zeta=\tan(\dist(\cdot,\xi_j)/2)$. If $\rho$ is small, depending on $M$ and $\diam L$, then $L$ contains points with $\zeta>40R^2\rho$. Since $\xi_j\in L$, the rings $\{10\rho<\zeta<10R\rho\}$ and $\{40R\rho<\zeta<40R^2\rho\}$, whose moduli are $M+1$, contain points $\zeta_2$ and $\zeta_3$ of $L$. There are discs $D_k$ with $\xi_k$ at distance at most $4\rho$ from $\zeta_2$ or $\zeta_3$, and each contains a point of $\Lambda$. So there are points $\lambda_1\in\Lambda\cap D_j$, $\lambda_2,\lambda_3\in\Lambda$ with $\dist(\lambda_i,\zeta_i)\le5\rho$ for $i=2,3$. For small $\rho$ the distances from $\xi_j$ are at most $\rho$ for $\lambda_1$, between $14\rho$ and $(20R+5)\rho$ for $\lambda_2$, since $2\arctan(10\rho)\ge19\rho$, and between $(79R-5)\rho$ and $(80R^2+5)\rho$ for $\lambda_3$. Thus the mutual distances are at least $\rho$, and all three points are in $\{|z_j|\le C(M)\}$ with mutual distances at least $1$ in the coordinate $z_j$. Consequently their mutual $c_{x_j}$-distances are at least $c(M)$, and their $c_y$-distances are at least $e^{-C(l)}c(M)$. Two of the points lie in the same $c_y$-disc of radius $\theta$, so $\theta\ge\frac12e^{-C(l)}c(M)$.

In both cases $\theta$ is bounded from below by a constant that depends on $M$, and this bounds $m$ and $m_0$.
\end{proof}

\subsection{Uniform constants for invariant sets}
In this subsection $\Gamma$ is a torsion-free convex co-compact Kleinian group with the limit set $\Lambda\ne\Sph$, for which $\Omega=\Sph\setminus\Lambda$ is connected and $\Lambda$ is uniformly perfect with the constant $M$. Let $(\Sigma^0,\rho^0)$ be $(\partial\hull(\Lambda),r_\Lambda)$ or $((\Omega,h_\Omega),\id)$. The group $\Gamma$ acts on $\Sigma^0$, and $\rho^0$ is equivariant. For $z\in\Omega$ let $x(z)\in\HH^3$ be the point that belongs to $z$ in the surface at distance $1$ from $\hull(\Lambda)$.

\begin{proposition}\label{prop:unif}
Let $\chi\colon\Gamma\to\Ip$ be a faithful representation with a discrete image, let $N\in\cN_t(\partial_\infty N)$, $t\in[0,\frac12]$, be a set with $\chi(\gamma)N=N$ for $\gamma\in\Gamma$ and compact quotient $N/\chi(\Gamma)$, and let $X\colon\Sigma^0\to\partial N$ be an orientation-preserving homeomorphism that multiplies the path metric by $(1-t)^{-1/2}$ and satisfies $X\gamma=\chi(\gamma)X$ for $\gamma\in\Gamma$. There are constants $q_*\ge1$, $M_*\ge M$, $C$ and $d>0$ that depend only on $M$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\partial_\infty N$ is uniformly perfect with the constant $M_*$;
\item there is a $q_*$-quasiconformal homeomorphism $w$ of $\Sph$ with $w(\Lambda)=\partial_\infty N$ and $w\gamma=\chi(\gamma)w$ for $\gamma\in\Gamma$ such that $r_Nw$ and $X\rho^0$ are $C$-close on $\Omega$;
\item $w$ is $d$-normalized at $(x(z),X\rho^0(z))$ for all $z\in\Omega$. If $\Sigma^0=\partial\hull(\Lambda)$, then for all $p,p'\in\partial\hull(\Lambda)$
\[
C^{-1}d(p,p')-C\le d(X(p),X(p'))\le Cd(p,p')+C .
\]
\end{enumerate}
\end{proposition}
Here $d$ is the distance of $\HH^3$ and not that of the surfaces.
\begin{proof}
(a) By Lemma~\ref{lem:inj}(a) $\inj(\Sigma^0)\ge i_0(M)$, so $\inj(\partial N)\ge i_0(M)$, and Lemma~\ref{lem:inj}(b) gives $M_*=\max(M,M_0(i_0(M)))$.

(b) Let $\Omega'=\Sph\setminus\partial_\infty N$. By Lemma~\ref{lem:qcmap} there is a $q_*(M)$-quasiconformal homeomorphism $\varphi\colon\Omega\to\Omega'$ with $\varphi\gamma=\chi(\gamma)\varphi$ such that $r_N\varphi$ and $X\rho^0$ are $C(M)$-close. The dilatation bound does not depend on $\Gamma$. We show that $\varphi$ extends. In the following constants may depend on $\Gamma,\chi,N$. The surfaces $\Omega/\Gamma$ and $\Omega'/\chi(\Gamma)$ are closed; for the second one this follows from Lemma~\ref{lem:normal}, since $N/\chi(\Gamma)$ is compact. By~\ref{S2} the homeomorphism that is induced by $\varphi$ is homotopic to a diffeomorphism. We lift the homotopy and obtain an equivariant diffeomorphism $\varphi'\colon\Omega\to\Omega'$ that is close to $\varphi$: on the compact surface $\Omega/\Gamma$ we replace each track of the homotopy by the geodesic arc of $h_{\Omega'}$ in its homotopy class relative to the end points; this is a homotopy with tracks of bounded length, and its lift commutes with $\Gamma$ and $\chi(\Gamma)$. Let $K^1$ and $N^1$ be the closed $1$-neighbourhoods of $K=\hull(\Lambda)$ and $N$. By Lemma~\ref{lem:S}(a) the maps $x(\cdot)$ and $x_N(\cdot)$ are locally bi-Lipschitz. So $Y=x_N\circ\varphi'\circ x(\cdot)^{-1}\colon\partial K^1\to\partial N^1$ is an equivariant homeomorphism, and it is bi-Lipschitz for the path metrics by compactness. Let $\Phi(\exp_p(s\nn))=\exp_{Y(p)}(s\nn)$ for $p\in\partial K^1$ and $s\ge0$, with the exterior normals. This is an equivariant homeomorphism between the complements of the interiors of $K^1$ and $N^1$. At almost every point the metric at the distance $s$ is $|(\cosh s+\sinh s\,B_1)\xi|$, with $\tanh1\le B_1\le\coth1$ for both sets, so $\Phi$ is bi-Lipschitz for the path metrics. Since $\HH^3$ is contractible and $\Gamma$ acts freely, properly discontinuously and with compact quotient on $K^1$, $\Phi$ extends to a continuous equivariant map $\Phi\colon\HH^3\to\HH^3$. Points at distance at most $1$ have images at bounded distance: if the segment between them meets $K^1$, both are in the $1$-neighbourhood of $K^1$, on which $\Gamma$ acts with compact quotient, and otherwise the Lipschitz bound outside $K^1$ applies. In the same way we extend $\Phi^{-1}$ to an equivariant map $\Phi'$ with this property. The maps $\Phi'\Phi$ and $\Phi\Phi'$ are the identity outside $K^1$ and $N^1$ and equivariant, so they have bounded distance from the identity. Hence $\Phi$ is a quasi-isometry of $\HH^3$, and by~\ref{S1} it extends to a homeomorphism $F$ of $\Sph$ that is quasiconformal up to the orientation. Since $\Phi$ maps the normal ray at $p$ to the normal ray at $Y(p)$, $F=\varphi'$ on $\Omega$. Thus $F$ preserves the orientation, $F(\Lambda)=\partial_\infty N$, and $F$ is equivariant. By Lemma~\ref{lem:gluing}, applied to $\varphi$ and $F$, the map $w$ that is $\varphi$ on $\Omega$ and $F$ on $\Lambda$ is $q_*$-quasiconformal, because $\Lambda$ has zero area.

(c) By (b) the distance of $r_N(w(z))$ and $X\rho^0(z)$ is at most $C$, and the first claim is Lemma~\ref{lem:norm}. If $\Sigma^0=\partial\hull(\Lambda)$ and $p=r_\Lambda(z)$, then $d(p,x(z))=1$, and the second claim follows from the last statement in~\ref{T4}.
\end{proof}

\section{Existence}\label{sec:exist}
\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
Let $L$ be uniformly perfect with the constant $M$. We fix a sequence $\rho_n\to0$ and denote the groups, limit sets and domains of Section~\ref{sec:discs} by $\Gamma_n,\Lambda_n,\Omega_n$. By Proposition~\ref{prop:up} $\Lambda_n$ is uniformly perfect with a constant $M'=M'(M)$ for large $n$.

Let $\Mb_n=(\HH^3\cup\Omega_n)/\Gamma_n$ and $S_n=\partial\Mb_n=\Omega_n/\Gamma_n$, with the hyperbolic metric that is induced by $h_{\Omega_n}$. By~\ref{D} the map $I$ is onto. So there are a convex co-compact group $\chi_n(\Gamma_n)$ with limit set $\Lambda_n'$ and an orientation-preserving homeomorphism $\phi_n$ from $\Mb_n$ to $(\HH^3\cup\Omega_n')/\chi_n(\Gamma_n)$ that induces the isomorphism $\chi_n$, such that there is an isometry from $S_n$ to $\partial\hull(\Lambda_n')/\chi_n(\Gamma_n)$ that is homotopic to the composition of $\phi_n|_{S_n}$ with the retraction. Let $f_n$ be this isometry. We lift the homotopy to $\Omega_n$, beginning with $r_{\Lambda_n'}$ after a lift of $\phi_n|_{S_n}$ that commutes with $\Gamma_n$ and $\chi_n(\Gamma_n)$, and obtain a lift $X_n$ of $f_n$ with
\[
X_n\colon(\Omega_n,h_{\Omega_n})\to\partial\hull(\Lambda_n'),\qquad X_n\gamma=\chi_n(\gamma)X_n\quad(\gamma\in\Gamma_n) .
\]
The map $X_n$ is a local isometry that preserves the orientation. We show that it is bijective. If $X_n(a)=X_n(b)$, then $b=\gamma a$ with $\gamma\in\Gamma_n$, since $f_n$ is injective, and $\chi_n(\gamma)$ fixes $X_n(a)$. The group $\chi_n(\Gamma_n)$ acts freely on $\partial\hull(\Lambda_n')$, since it is torsion-free and discrete, so $\gamma=1$ and $a=b$. For $y\in\partial\hull(\Lambda_n')$ there is $a\in\Omega_n$ such that $f_n$ maps the class of $a$ to that of $y$. Then $X_n(a)=\chi_n(\gamma)y$ with $\gamma\in\Gamma_n$, and $y=X_n(\gamma^{-1}a)$. So $X_n$ is an isometry onto $\partial\hull(\Lambda_n')$.
By Proposition~\ref{prop:unif}, with $\Sigma^0=(\Omega_n,h_{\Omega_n})$ and $t=0$, the sets $\Lambda_n'$ are uniformly perfect with the constant $M_*(M')$, and there are $q_*(M')$-quasiconformal homeomorphisms $w_n$ of $\Sph$ with $w_n(\Lambda_n)=\Lambda_n'$ such that $r_{\Lambda_n'}w_n$ and $X_n$ are $C(M')$-close. Let $z_0\in U$. After composition of $\chi_n,X_n,w_n$ with isometries of $\HH^3$ we may assume that $X_n(z_0)=o$. The points $x_n(z_0)$ in the surface at distance $1$ from $\hull(\Lambda_n)$ converge by Lemma~\ref{lem:dist}. So by Proposition~\ref{prop:unif}(c) and~\ref{Q2} a subsequence of $w_n$ converges uniformly to a $q_*$-quasiconformal homeomorphism $w$. By Proposition~\ref{prop:limit}, for the convergent sequence $(\Omega_n,h_{\Omega_n})\to(U,h_U)$ and $N_n=\hull(\Lambda_n')$, there is an isometry $X\colon(U,h_U)\to\partial\hull(L')$ with $L'=w(L)$ such that $r_{L'}w$ and $X$ are close.

By Lemma~\ref{lem:extend} the map $\beta\colon\Sph\to\bd\hull(L')$ that is $X$ on $U$ and $w$ on $L$ is a homeomorphism. With $\gamma=\beta^{-1}$ the pair $(L',\gamma)$ is a quasiconformal realization of $(U,h_U)$.
\end{proof}
The proof gives the bound $q_*$ for the dilatation of $w$ and a bound for the lengths of the tracks that depend only on $M$. The set $L$ may have positive area or interior points.

\section{Sets of positive area}\label{sec:pos}

In this section we define the coefficient of a realization and prove Theorem~\ref{thm:pos}. Let $L\subsetneq\Sph$ be uniformly perfect with the constant $M$, and let $U=\Sph\setminus L$.

\subsection{The coefficient}
\begin{lemma}\label{lem:density}
Let $f_1,f_2$ be homeomorphisms of $\Sph$ that are quasiconformal up to the orientation, and let $E\subset\Sph$ be a measurable set with $f_1=f_2$ on $E$. At almost every point of $E$ both maps are differentiable with the same invertible differential. In particular, if $E$ has positive area, $f_1$ and $f_2$ both preserve or both reverse the orientation, and if they preserve it, $\mu_{f_1}=\mu_{f_2}$ almost everywhere on $E$.
\end{lemma}
\begin{proof}
We may compose maps that reverse the orientation with a reflection when we apply~\ref{Q8}. By~\ref{Q8} almost every point $x$ of $E$ is a density point of $E$ at which both maps are differentiable with invertible differentials. We use coordinates in which $x$ and $f_1(x)=f_2(x)$ are finite. Let $v$ be a unit vector and $0<\eps<1$. For small $s>0$ the disc of radius $\eps s$ around $x+sv$ contains a point $y$ of $E$, because otherwise the density of $E$ in the disc of radius $2s$ around $x$ would be at most $1-\eps^2/4$. From $f_1(y)=f_2(y)$ and $f_1(x)=f_2(x)$ we get $|(Df_1-Df_2)(x)(y-x)|=o(s)$ for $s\to0$. Since $|y-x-sv|\le\eps s$, it follows that $|(Df_1-Df_2)(x)v|\le(|Df_1(x)|+|Df_2(x)|)\eps$. This holds for all $\eps$ and $v$. The other claims follow, since the sign of the Jacobian is given by the orientation.
\end{proof}

\begin{lemma}\label{lem:coeff}
Let $(L',\gamma)$ be a quasiconformal realization of $(U,h_U)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $w_1$ and $w_2$ be two maps as in Definition~\ref{def:real}. Then $w_1=w_2$ on $L$. Both maps preserve the orientation, or both reverse it. If they preserve it, $\mu_{w_1}=\mu_{w_2}$ almost everywhere on $L$.
\item If $w$ is a map as in Definition~\ref{def:real} for $(L',\gamma)$ and $A$ is an isometry of $\HH^3$, then $(A(L'),\gamma\circ A^{-1})$ is a quasiconformal realization with the map $A\circ w$.
\item Every equivalence class of quasiconformal realizations contains realizations for which $w$ preserves the orientation, and the restriction of $\mu_w$ to $L$ is the same for all of them.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) On $L$ both maps are equal to $\gamma^{-1}$. By~\ref{Q7} $L'=w_1(L)$ is uniformly perfect. On $U$ the maps $r_{L'}w_1$ and $r_{L'}w_2$ are close, since both are close to $\gamma^{-1}$. By Lemma~\ref{lem:retract} and~\ref{E2} $w_1$ and $w_2$ are close on $U$. So on each component there are lifts of $w_1$ and $w_2$ to $\Delta$ that have bounded distance. By~\ref{E3} and~\ref{S1} they have boundary maps, and these are equal. Hence both lifts preserve the orientation or both reverse it. The rest is Lemma~\ref{lem:density}.

(b) We have $A\circ r_{L'}=r_{A(L')}\circ A$, and $A$ preserves the lengths of the tracks.

(c) If $w$ reverses the orientation, we apply (b) with a reflection $A$. Let $(L',\gamma')$ and $(L'',\gamma'')$ be equivalent by the isometry $A$, with maps $w'$ and $w''$ that preserve the orientation. By (b) $Aw'$ is a map as in Definition~\ref{def:real} for $(L'',\gamma'')$. By (a) it preserves the orientation, and so does $A$. So $A$ is conformal, and $\mu_{w'}=\mu_{Aw'}=\mu_{w''}$ almost everywhere on $L$ by~(a).
\end{proof}

\subsection{Realizations for curvature larger than \texorpdfstring{$-1$}{-1}}
\begin{proposition}\label{prop:NT}
Let $\nu\in\cM(L)$ and $k=\norm\nu_\infty$. There are constants $K=K(M,k)$, $M_1=M_1(M)$ and $C=C(M)$ such that for every $T\in(0,\frac12]$ there are a closed set $L_T\subsetneq\Sph$ that is uniformly perfect with the constant $M_1$, a convex set $N_T\in\cN_T(L_T)$, a $K$-quasiconformal homeomorphism $w_T$ of $\Sph$ and a homeomorphism $X_T\colon U\to\partial N_T$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $w_T(L)=L_T$, and $\mu_{w_T}=\nu$ almost everywhere on $L$.
\item $X_T$ multiplies the path metric of $h_U$ by $(1-T)^{-1/2}$.
\item $r_{N_T}\circ w_T$ and $X_T$ are $C$-close on $U$.
\end{enumerate}
\end{proposition}
\begin{proof}
A uniformly perfect set is infinite, and the metric $h_U/(1-T)$ is tame by~\ref{T3}. By~\ref{Bpa} there are a closed convex set $N_T$ with interior points and smooth boundary, with $L_T=\partial_\infty N_T$, and a homeomorphism $\gamma_T\colon\partial N_T\cup L_T\to\Sph$ that maps $\partial N_T$ isometrically onto $U$ with the metric $h_U/(1-T)$, such that $\widehat w_T=\widehat\cG_{N_T}\gamma_T^{-1}$ is quasiconformal with the coefficient $\nu$ almost everywhere on $L$. The dilatation of $\widehat w_T$ may depend on $T$. Let $X_T=\gamma_T^{-1}|_U$. This gives~(ii), and
\begin{equation}\label{eq:what}
\widehat w_T(L)=L_T,\qquad r_{N_T}\circ\widehat w_T=X_T\quad\text{on }U ,
\end{equation}
since $r_{N_T}$ is the inverse of $\cG_{N_T}$.

\emph{Step 1: $N_T\in\cN_T(L_T)$.} The surface $\partial N_T$ has curvature $-1+T$. By Lemma~\ref{lem:inj}(a) for the boundary surface $((U,h_U),\id)$ its injectivity radius is at least $(1-T)^{-1/2}i_0(M)\ge i_0(M)$. The map $\widehat w_T^{-1}\cG_{N_T}=\gamma_T|_{\partial N_T}$ is an isometry onto $U$ with the metric $h_U/(1-T)$. It preserves the orientation, since $\widehat w_T$ and $\cG_{N_T}$ do, and so it is conformal. By~\ref{Bchar} with $p=\widehat w_T^{-1}$ the distance from $\hull(L_T)$ is bounded on $N_T$. So Proposition~\ref{prop:dist} applies, and $N_T\in\cN_T(L_T)$. By Lemma~\ref{lem:inj}(b) $L_T$ is uniformly perfect with the constant $M_1=\max(M,M_0(i_0(M)))$.

\emph{Step 2: the map $w_T$.} Let $U_T=\Sph\setminus L_T$. We apply Lemma~\ref{lem:qcmap} to the boundary surfaces $((U,h_U),\id)$ and $(\partial N_T,r_{N_T})$ and to $X_T$. By~\eqref{eq:what} $X_T$ preserves the orientation. So there is a homeomorphism $\varphi_T\colon U\to U_T$ that is $q(M_1)$-quasiconformal on each component such that $r_{N_T}\varphi_T$ and $X_T$ are $C(M_1)$-close. By~\eqref{eq:what}, Lemma~\ref{lem:retract} and~\ref{E2} $\varphi_T$ and $\widehat w_T$ are close on $U$ for the metric $h_{U_T}$. Let $w_T$ be $\varphi_T$ on $U$ and $\widehat w_T$ on $L$. By Lemma~\ref{lem:gluing}, applied to $F=\widehat w_T$ and $\varphi=\varphi_T$, this is a homeomorphism of $\Sph$ that is quasiconformal; it preserves the orientation, since $\varphi_T$ does. By Lemma~\ref{lem:density} its coefficient is almost everywhere on $L$ equal to that of $\widehat w_T$, which is $\nu$. On $U$ its coefficient is that of $\varphi_T$. So
\[
|\mu_{w_T}|\le\max\Bigl(\frac{q(M_1)-1}{q(M_1)+1},k\Bigr)
\]
almost everywhere, and by~\ref{Q6} $w_T$ is $K$-quasiconformal with $K=\max\bigl(q(M_1),\frac{1+k}{1-k}\bigr)$.
\end{proof}

\subsection{The limit}
\begin{lemma}\label{lem:weak}
Let $w_j$ be $K$-quasiconformal homeomorphisms of $\Sph$ that converge uniformly to a homeomorphism $w$. Let $E\subset\Sph$ be measurable and $\nu\in L^\infty(E)$, $\norm\nu_\infty<1$, with $\mu_{w_j}=\nu$ almost everywhere on $E$ for all $j$. Then $w$ is $K$-quasiconformal, and $\mu_w=\nu$ almost everywhere on $E$.
\end{lemma}
\begin{proof}
The first claim is contained in~\ref{Q1}. Let $x\in\Sph$. We choose coordinates in which $x$ and $w(x)$ are finite and a disc $D\subset\C$ around $x$ such that $w(\overline D)$ is a compact subset of $\C$. For large $j$ the sets $w_j(D)$ are contained in a fixed bounded set. By~\ref{Q8} $w_j\in W^{1,2}(D)$ and
\[
\int_D|Dw_j|^2\le K\int_D\det Dw_j=K\area(w_j(D))\le C .
\]
So a subsequence of $Dw_j$ converges weakly in $L^2(D)$. Its limit is $Dw$, since $w_j\to w$ uniformly on $D$. Let $\psi\in L^2(D)$ vanish outside $E$. Then $\nu\psi\in L^2(D)$, and
\[
\int_D(\bar\partial w-\nu\,\partial w)\psi=\lim_{j\to\infty}\int_D(\bar\partial w_j-\nu\,\partial w_j)\psi=0 .
\]
So $\bar\partial w=\nu\,\partial w$ almost everywhere on $D\cap E$. Since $\partial w\ne0$ almost everywhere by~\ref{Q8}, the claim follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pos}(a)]
Let $T_j\to0$, and let $L_j,N_j,w_j,X_j$ be the objects of Proposition~\ref{prop:NT} for $T=T_j$. We fix $z_0\in U$. After composition of $w_j$ and $X_j$ with an element of $\Ip$, which does not change the coefficient of $w_j$, we may assume $X_j(z_0)=o$. Let $x(z_0)$ be the point that belongs to $z_0$ in the surface at distance $1$ from $\hull(L)$. By Proposition~\ref{prop:NT}(iii) and Lemma~\ref{lem:norm} $w_j$ is $d$-normalized at $(x(z_0),o)$ with $d=d(M,k)>0$. By~\ref{Q2} a subsequence of $w_j$ converges uniformly to a $K$-quasiconformal homeomorphism $w$. By Lemma~\ref{lem:weak} $\mu_w=\nu$ almost everywhere on $L$.

We apply Proposition~\ref{prop:limit} to the constant sequence $(\Sigma_j^0,\rho_j^0)=((U,h_U),\id)$ and to $w_j$, $N_j\in\cN_{T_j}(L_j)$ and $X_j$. The factors are $\lambda_j=(1-T_j)^{-1/2}\to1$. Since $T_j\to0$, we get $N=\hull(L')$ with $L'=w(L)$, and an isometry $X\colon(U,h_U)\to\partial\hull(L')$ such that $r_{L'}w$ and $X$ are $C(M)$-close. By Lemma~\ref{lem:extend} the map $\beta\colon\Sph\to\bd\hull(L')$ that is $X$ on $U$ and $w$ on $L$ is a homeomorphism. So $(L',\beta^{-1})$ is a quasiconformal realization of $(U,h_U)$ with the map $w$.
\end{proof}
The proof gives a bound $K(M,k)$ for the dilatation of $w$ and a bound $C(M)$ for the lengths of the tracks. The hull of $L'$ may be flat; this is possible only if $L$ has zero area. Theorem~\ref{thm:main}(a) follows also from Theorem~\ref{thm:pos}(a), with the results of~\cite{TomB} in the place of the theorem of Dular and Schlenker.

\subsection{Cantor sets}
\begin{lemma}\label{lem:isom}
Let $L$ be a uniformly perfect Cantor set. The group of all isometries of $(U,h_U)$, including those that reverse the orientation, is countable.
\end{lemma}
\begin{proof}
By~\ref{S7} $U$ is connected, so $U=\Delta/\Gamma$ with a torsion-free Fuchsian group $\Gamma$. Every isometry of $U$ lifts to an element of the normalizer $\mathsf N(\Gamma)$ of $\Gamma$ in the group $\Isom(\Delta)$. It is sufficient to show that $\mathsf N(\Gamma)$ is countable. By Lemma~\ref{lem:inj}(a) all elements of $\Gamma\setminus\{1\}$ are hyperbolic. If $\Gamma$ were cyclic, $U$ would be a disc or an annulus, and $L$ would have at most two components. So $\Gamma$ is not cyclic. Two hyperbolic elements of a discrete group that have a common fixed point have the same axis~\cite[Thm.~5.1.2]{Bea83}, and the stabilizer of an axis in $\Gamma$ is cyclic, since $\Gamma$ is torsion-free. Let $\gamma_1\in\Gamma\setminus\{1\}$. Since $\Gamma$ is not cyclic, there is $\gamma_2\in\Gamma$ that does not preserve the axis of $\gamma_1$, and $\gamma_1$ and $\gamma_2$ have no common fixed point. Let $g_j\in\mathsf N(\Gamma)$ and $g_j\to\id$. The elements $g_j\gamma_ig_j^{-1}\in\Gamma$ converge to $\gamma_i$, so they are equal to $\gamma_i$ for large $j$ and $i=1,2$. Therefore $g_j$ fixes the attracting and the repelling fixed points of $\gamma_1$ and $\gamma_2$. For large $j$ it preserves the orientation, and it fixes four points of $\Sone$, so $g_j=\id$. Hence the identity is an isolated point of $\mathsf N(\Gamma)$, and $\mathsf N(\Gamma)$ is a discrete subset of the second countable space $\Isom(\Delta)$. Hence it is countable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pos}(b)]
For $\nu\in\cM(L)$ let $w_\nu$ be the quasiconformal map of the realization $(L_\nu,\gamma_\nu)$ in~(a). We fix $\nu$. Let $\nu'\in\cM(L)$, and let $A$ be a M\"obius or anti-M\"obius transformation with $A(L_{\nu'})=L_\nu$. We denote its extension to $\HH^3$ also by $A$. It maps $\bd\hull(L_{\nu'})$ onto $\bd\hull(L_\nu)$, and $\partial\hull(L_{\nu'})$ isometrically onto $\partial\hull(L_\nu)$. So
\[
m=\gamma_\nu\circ A\circ\gamma_{\nu'}^{-1}\colon\Sph\to\Sph
\]
is a homeomorphism with $m(L)=L$ and $m(U)=U$, and $m|_U$ is an isometry of $(U,h_U)$.

We show that $\nu'$ is determined by $\nu$ and $m|_U$. Let $(\nu_1',A_1)$ and $(\nu_2',A_2)$ be two pairs as above that give the same isometry $m|_U$. The Cantor set $L$ has no interior points, so $U$ is dense, and the two homeomorphisms $m$ are equal on $\Sph$. On $L$ we have $\gamma_{\nu_i'}^{-1}=w_{\nu_i'}$ and $\gamma_\nu^{-1}=w_\nu$, so
\[
A_i\circ w_{\nu_i'}=\gamma_\nu^{-1}\circ m=w_\nu\circ m\quad\text{on }L\qquad(i=1,2).
\]
Thus $A_1w_{\nu_1'}=A_2w_{\nu_2'}$ on the set $L$, which has positive area. By Lemma~\ref{lem:density} $A_1$ and $A_2$ both preserve or both reverse the orientation. Moreover the maps $w_{\nu_1'}$ and $A_1^{-1}A_2w_{\nu_2'}$ are quasiconformal and agree on $L$, and $A_1^{-1}A_2$ is a M\"obius transformation. So $\nu'_1=\nu_2'$ almost everywhere, again by Lemma~\ref{lem:density}. By Lemma~\ref{lem:isom} there are at most countably many isometries $m|_U$, and the first claim follows.

Since $L$ has positive area, the constant functions with values in $(0,1)$ are different elements of $\cM(L)$, so $\cM(L)$ is uncountable. Consider the equivalence relation on $\cM(L)$ for which $\nu$ and $\nu'$ are related if $L_{\nu'}$ is the image of $L_\nu$ under a M\"obius or anti-M\"obius transformation. Its classes are countable, so there are uncountably many of them. We choose one element of each class. The sets $L_\nu$ are homeomorphic to $L$, and $\partial\hull(L_\nu)$ is isometric to $(U,h_U)$.
\end{proof}

\section{The path of invariant convex sets}\label{sec:path}

\subsection{The path for a fixed group}\label{sec:fixed}
In this subsection $\Gamma$ is one of the groups of Section~\ref{sec:discs}, for a set that is uniformly perfect with the constant $M$ and for small $\rho$, so that the limit set $\Lambda$ is uniformly perfect with the constant $M'=M'(M)$ of Proposition~\ref{prop:up}. Let $\Mb=(\HH^3\cup\Omega)/\Gamma$ and
\[
\widetilde S=\partial\hull(\Lambda),\qquad S=\widetilde S/\Gamma ,
\]
with the hyperbolic metric $h$ on both surfaces. The retraction $r_\Lambda$ induces a homotopy equivalence $\Omega/\Gamma\to S$. In fact, by the proof of Lemma~\ref{lem:retract} the lift of $r_\Lambda$ to the universal coverings induces an isomorphism from the group of all lifts of elements of $\Gamma$ to $\widetilde\Omega$ onto the corresponding group for $\widetilde S$. By~\ref{S2} there is a diffeomorphism $\bar f\colon S\to\Omega/\Gamma$ that is a homotopy inverse of it. Lifting the homotopies we get an equivariant diffeomorphism $f\colon\widetilde S\to\Omega$ such that $fr_\Lambda$ is equivariantly homotopic to the identity of $\Omega$. The diffeomorphism $f$ preserves the orientation, because $r_\Lambda$ has degree $1$ by the choice of the orientation in Section~\ref{sec:boundary}, and $\bar f$ is a homotopy inverse of the map induced by $r_\Lambda$. For $t\in(0,1)$ let
\[
\lambda=\lambda(t)=\frac1{1-t},\qquad h_t=\lambda(t)\,h ,
\]
where now $h$ and $h_t$ are Riemannian metrics. The curvature of $h_t$ is $-1+t$. We apply~\ref{P} to $\Mb$ and the path $\bar f_*h_t$ on $\partial\Mb$. We obtain faithful representations $\chi_t\colon\Gamma\to\Ip$ with convex co-compact image, equivariant homeomorphisms $\widehat\phi_t$ from $\HH^3\cup\Omega$ to $\HH^3\cup\Omega_t$, where $\Omega_t$ is the complement of the limit set $\Lambda_t$ of $\chi_t(\Gamma)$, closed convex sets $N_t$ with smooth strictly convex boundary that are invariant under $\chi_t(\Gamma)$ with compact quotient, and, after composition with $f$, embeddings $X_t\colon\widetilde S\to\HH^3$ onto $\partial N_t$ with
\begin{equation}\label{eq:Xt}
X_t^*g=h_t,\qquad X_t\circ\gamma=\chi_t(\gamma)\circ X_t\quad(\gamma\in\Gamma).
\end{equation}
The definition of a marked domain says that $\cG_{N_t}X_tf^{-1}$ and $\widehat\phi_t|_\Omega$ are equivariantly isotopic. Since $r_{N_t}=\cG_{N_t}^{-1}$ and $fr_\Lambda$ is equivariantly homotopic to the identity,
\begin{equation}\label{eq:marking}
X_tr_\Lambda\ \text{ is equivariantly homotopic to }\ r_{N_t}\widehat\phi_t|_\Omega .
\end{equation}
The pair $(\chi_t,X_t)$ is unique up to composition with an element of $\Ip$, since a lift of an isometry between marked domains intertwines the representations. Near every $t_0\in(0,1)$ the pairs can be chosen smooth in $(t,p)$. On the overlap of two intervals two choices differ by elements $b_t\in\Ip$, which are smooth in $t$, because they are determined by the images of three points that are not on a line. We extend the path $b_t$ smoothly beyond a slightly smaller overlap and compose. So there is one choice
\begin{equation}\label{eq:smoothpath}
(\widehat\chi_t,\widehat X_t),\ \widehat N_t,\qquad t\in(0,1),
\end{equation}
that is smooth in $(t,p)$.

\begin{lemma}\label{lem:Nt}
For $t\in(0,\frac12]$ we have $N_t\in\cN_t(\Lambda_t)$, and Proposition~\ref{prop:unif} applies to $\chi_t,N_t,X_t$ with $\Sigma^0=\partial\hull(\Lambda)$ and with $M'$ in the place of $M$. The constants $q_*,M_*,C,d$ depend only on $M'$.
\end{lemma}
\begin{proof}
Since $N_t/\chi_t(\Gamma)$ is compact, $\partial_\infty N_t=\Lambda_t$. The group $\chi_t(\Gamma)$ is torsion-free and acts freely on $\partial N_t$ with compact quotient, so $\inj(\partial N_t)>0$. The function $d(\cdot,\hull(\Lambda_t))$ is continuous and invariant, so it is bounded on $N_t$. By Proposition~\ref{prop:dist} $N_t\in\cN_t(\Lambda_t)$. By~\eqref{eq:marking} $X_t$ preserves the orientation.
\end{proof}

\begin{proposition}\label{prop:tzero}
For every sequence $t_j\to0$ there are a subsequence and $a_j\in\Ip$ such that $a_jX_{t_j}(p)\to p$ in $\HH^3$ for this subsequence, uniformly for $p$ in compact subsets of $\partial\hull(\Lambda)$.
\end{proposition}
\begin{proof}
For $k=-1+t$ the domain $N_t/\chi_t(\Gamma)$ with the homeomorphism induced by $\widehat\phi_t$ is an element $g_t\in\mathcal{CC}$, for the manifold $\Mb$. By~\eqref{eq:marking} $I_k(g_t)$ is the class $\mathsf m$ of $\bar f_*h$, and $\mathsf m=I(g_0)$ for the metric $g_0$ of $\HH^3/\Gamma$, by the choice of $\bar f$.

\emph{Step 1: $g_t\to g_0$ in $\mathcal{CC}$.} Let $\mathcal B$ be a compact neighbourhood of $g_0$ in $\mathcal{CC}$. By~\ref{D} $I$ is injective, so $\mathsf m\notin I(\partial\mathcal B)$. Let $\mathcal V$ be a connected open neighbourhood of $\mathsf m$ whose closure is disjoint from the compact set $I(\partial\mathcal B)$. Since $I_k\to I$ uniformly on $\mathcal B$, we have $I_k(\partial\mathcal B)\cap\mathcal V=\emptyset$ and $I_k(g_0)\in\mathcal V$ for $k$ close to $-1$. The set $I_k^{-1}(\mathcal V)$ is connected, contains $g_0$ and does not meet $\partial\mathcal B$. So it is contained in $\mathcal B$, and $g_t=I_k^{-1}(\mathsf m)\in\mathcal B$.

\emph{Step 2: conformal markings.} By~\ref{D} $c(g_t)\to c(g_0)$ in the Teichm\"uller space of $\partial\Mb$. So there are $K_t$-quasiconformal homeomorphisms $v_t\colon\Omega\to\Omega_t$ with $K_t\to1$ that are equivariantly isotopic to $\widehat\phi_t|_\Omega$. Let $w_t$ be the map of Proposition~\ref{prop:unif}(b) for $X_t$. The maps $r_{N_t}w_t$ and $X_tr_\Lambda$ are close, and by the construction in Lemma~\ref{lem:qcmap} and~\ref{E1} they are joined by a homotopy that commutes with $\Gamma$, because the lifts have the same behaviour under all lifts of elements of $\Gamma$. By~\eqref{eq:marking} and since $r_{N_t}$ is an equivariant homeomorphism, $w_t|_\Omega$ is equivariantly homotopic to $\widehat\phi_t|_\Omega$ and to $v_t$. Hence $v_t$ and $w_t$ are close, because $\Omega/\Gamma$ is compact. By Lemma~\ref{lem:gluing} $v_t$, extended by $w_t|_\Lambda$, is a $K_t$-quasiconformal homeomorphism of $\Sph$, which we denote again by $v_t$. After composition with isometries $a_t$ we may assume that $v_t$ fixes three given points of $\Lambda$. By~\ref{Q1} and~\ref{Q2} $v_t\to\id$ uniformly.

\emph{Step 3: uniform closeness.} The lifts of $v_t$ and $w_t$ to $\Delta$ that are joined by the lifted homotopy are quasiconformal with a dilatation that is bounded in terms of $M'$, and they have the same boundary map, since they have a finite distance. By~\ref{S1} and~\ref{E3} this distance is at most $C(M')$. So $v_t$ and $w_t$ are $C(M')$-close, and by Lemma~\ref{lem:retract}, \ref{E2} and Proposition~\ref{prop:unif}(b) $r_{N_t}v_t$ and $X_tr_\Lambda$ are $C(M')$-close.

\emph{Step 4: the limit.} We apply Proposition~\ref{prop:limit} with $\Sigma_j^0=\partial\hull(\Lambda)$, $v_{t_j}\to\id$ and $X_{t_j}$. For a subsequence we get $N=\hull(\Lambda)$ and an isometry $X$ of $\partial\hull(\Lambda)$ such that $r_\Lambda$ and $Xr_\Lambda$ are close. By Lemma~\ref{lem:retract} the lifts of $r_\Lambda$ to $\Delta$ are onto. So a lift of $X$ is an isometry of the hyperbolic plane that has bounded distance from the identity, and it is the identity. Thus $X=\id$, and $X_{t_j}(p)\to p$ for every $p$. The maps $X_t$ are $\sqrt2$-Lipschitz for the path metric, so the convergence is locally uniform.
\end{proof}
This is the only place in the proof of the uniqueness where a uniqueness statement at the curvature $-1$ is used, and it is used for a fixed convex co-compact group. The convergence need not be uniform with respect to the group.

\subsection{Approximation of a realization}\label{sec:approx}
Let $L\subsetneq\Sph$ be closed and uniformly perfect, $U=\Sph\setminus L$, and let $(L',\gamma')$ be a quasiconformal realization of $(U,h_U)$ with the homeomorphism $w'$ of Definition~\ref{def:real}. In this subsection $L$ may have positive area. The set $L'=w'(L)$ is uniformly perfect, by~\ref{Q7}. We choose a sequence $\rho_n\to0$ and denote by $\Gamma_n$ and $\Lambda_n$ the groups and limit sets of Section~\ref{sec:discs} for the set $L'$. By Proposition~\ref{prop:up} there is $M'$, which depends only on the constant of the uniform perfectness of $L'$, such that for all large $n$
\begin{equation}\label{eq:unifn}
\Lambda_n\text{ is uniformly perfect with the constant }M' ,
\end{equation}
and $\Lambda_n\to L'$. Let $X_{n,t}$, $\chi_{n,t}$, $N_{n,t}$ be the objects of Section~\ref{sec:fixed} for $\Gamma=\Gamma_n$. Let $U'=\Sph\setminus L'$. We fix $z_0\in U'$ and put
\[
x_0=r_{L'}(z_0)\in\partial\hull(L'),\qquad x_n=r_{\Lambda_n}(z_0)\in\partial\hull(\Lambda_n) .
\]
Then $x_n\to x_0$ by Lemma~\ref{lem:dist}.

\begin{proposition}\label{prop:ninfty}
Let $T\in(0,\frac12]$, and let $X_{n,T}$ be normalized by $X_{n,T}(x_n)=x_n$. For a subsequence of $n\to\infty$ the closures of $N_{n,T}$ converge to the closure of a set $N_T\in\cN_T(\partial_\infty N_T)$, and $X_{n,T}$ converges, in the sense of Proposition~\ref{prop:limit}(b), to a homeomorphism $X_T\colon\partial\hull(L')\to\partial N_T$ that multiplies the path metric by $(1-T)^{-1/2}$. There is a homeomorphism $\gamma'_T\colon\partial N_T\cup\partial_\infty N_T\to\Sph$ with $\gamma'_T=\gamma'\circ X_T^{-1}$ on $\partial N_T$ such that $\gamma'_T\circ\widehat\cG_{N_T}^{-1}$ is quasiconformal up to the orientation.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:Nt} there are $q_*$-quasiconformal maps $w_{n,T}$ with $w_{n,T}(\Lambda_n)=\partial_\infty N_{n,T}$ such that $r_{N_{n,T}}w_{n,T}$ and $X_{n,T}r_{\Lambda_n}$ are $C(M')$-close, and $w_{n,T}$ is $d(M')$-normalized at $(x_n^1,x_n)$, where $x_n^1$ is the point at distance $1$ from $\hull(\Lambda_n)$ that belongs to $z_0$, so that $d(x_n^1,x_n)=1$. By~\ref{Q2} a subsequence converges uniformly to a quasiconformal homeomorphism $w_T$. Since $\Lambda_n\to L'$, the closures of $\hull(\Lambda_n)$ converge to that of $\hull(L')$, and Proposition~\ref{prop:limit} gives $N_T$ and $X_T$, where $r_{N_T}w_T$ and $X_Tr_{L'}$ are close.

Let $F=w_Tw'$, a homeomorphism of $\Sph$ that is quasiconformal up to the orientation, and let $\beta\colon\Sph\to\Sph$ be $\cG_{N_T}X_T\gamma'^{-1}$ on $U$ and $F$ on $L$. On $U$ the maps $r_{N_T}F=r_{N_T}w_Tw'$ and $X_Tr_{L'}w'$ are close, and so are $X_Tr_{L'}w'$ and $X_T\gamma'^{-1}$, by Definition~\ref{def:real} and~\ref{E2}. So $r_{N_T}F$ and $X_T\gamma'^{-1}=r_{N_T}\beta$ are close, and $F$ and $\beta$ are close on $U$ by Lemma~\ref{lem:retract} and~\ref{E2}. The map $\gamma'^{-1}$ is an isometry of $(U,h_U)$ onto $\partial\hull(L')$ and $X_T$ multiplies the metric by a constant. Hence $X_T\gamma'^{-1}$ is on each component a conformal or anticonformal diffeomorphism onto a component of $\partial N_T$. The differential of $\cG_{N_T}$ is $\id+B$ for the visual metric, and $B$ is bounded by~\ref{G}. Thus $\beta$ is on each component of $U$ quasiconformal up to the orientation with a uniform bound of the dilatation. By Lemma~\ref{lem:gluing}, applied to $\beta|_U$ and $F$, $\beta$ is a homeomorphism that is quasiconformal up to the orientation. Let $\gamma_T'=\beta^{-1}\widehat\cG_{N_T}$. Then $\gamma_T'=\gamma'X_T^{-1}$ on $\partial N_T$, and $\gamma'_T\widehat\cG_{N_T}^{-1}=\beta^{-1}$.
\end{proof}

\section{The deformation field}\label{sec:field}

In Sections~\ref{sec:field} to~\ref{sec:displace} we use the notation of Section~\ref{sec:fixed} for a fixed group $\Gamma=\Gamma_n$ from Section~\ref{sec:approx}, with $n$ so large that~\eqref{eq:unifn} holds, and the smooth path~\eqref{eq:smoothpath}. In this section we omit the hats and the index $n$. For $t\in(0,\frac12]$ let
\[
Z_t=\partial_tX_t\circ X_t^{-1},
\]
a vector field along $\partial N_t$. A vector field $V$ on $N_t$ or along $\partial N_t$ is \emph{automorphic} if $V-\chi_t(\gamma)_*V$ is the Killing field $\partial_t\chi_t(\gamma)\,\chi_t(\gamma)^{-1}$ for all $\gamma\in\Gamma$. By~\eqref{eq:Xt} $Z_t$ is automorphic. The difference of two automorphic fields is $\chi_t(\Gamma)$-invariant. If $V$ is automorphic, the tensor $\Lie_Vg$, the function $\dvg V$ and the field $\Delta V-2V$ are invariant, because Killing fields $\kappa$ satisfy $\dvg\kappa=0$ and $\Delta\kappa=2\kappa$.

\subsection{Transport to a fixed manifold}
\begin{lemma}\label{lem:Theta}
Let $t'\in(0,\frac12]$. For $t$ in a neighbourhood of $t'$ there are diffeomorphisms $\Theta_t\colon N_{t'}\to N_t$, smooth in $(t,p)$ up to the boundary, with $\Theta_{t'}=\id$ and
\[
\Theta_t\circ\chi_{t'}(\gamma)=\chi_t(\gamma)\circ\Theta_t,\qquad\Theta_t\circ X_{t'}=X_t,
\]
and $d\Theta_t$ maps the exterior normal vectors of $N_{t'}$ to those of $N_t$.
\end{lemma}
\begin{proof}
Let $N=N_{t'}$ and $G'=\chi_{t'}(\Gamma)$. Since $N/G'$ is compact, there is a smooth function $\omega\ge0$ with compact support in $\HH^3$ whose translates by $G'$ add up to $1$ on a neighbourhood of $N$. In the hyperboloid model let $\mathcal D_t(p)$ be the point on the ray generated by the vector $\sum_{\gamma}\omega(\chi_{t'}(\gamma)^{-1}p)\chi_t(\gamma)\chi_{t'}(\gamma)^{-1}p$, which is timelike as a sum of future timelike vectors. Then $\mathcal D_{t'}=\id$ and $\mathcal D_t\chi_{t'}(\gamma)=\chi_t(\gamma)\mathcal D_t$, and $\mathcal D_t(p)$ is smooth in $(t,p)$. Since $\partial N/G'$ is compact, there is $r_0>0$ such that $(x,s)\mapsto\exp_x(-s\nn)$ is a diffeomorphism from $\partial N\times[0,r_0)$ onto a neighbourhood of $\partial N$ in $N$. For $p=\exp_x(-s\nn)$ let $\mathcal E_t(p)=\exp_y(-s\nn_t)$ with $y=X_tX_{t'}^{-1}(x)$ and the exterior normal $\nn_t$ of $N_t$ at $y$. This is equivariant and smooth in $(t,p)$ as well. Let $b\colon N\to[0,1]$ be a smooth $G'$-invariant function that is $1$ for $s\le r_0/3$ and $0$ for $s\ge2r_0/3$ and outside the collar, and let $\Theta_t(p)$ be the point on the ray generated by $b(p)\mathcal E_t(p)+(1-b(p))\mathcal D_t(p)$. Then $\Theta_t$ is smooth and equivariant, $\Theta_{t'}=\id$, and $\Theta_t=\mathcal E_t$ near $\partial N$.

It remains to show that $\Theta_t$ is a diffeomorphism onto $N_t$ for $t$ near $t'$. The tensors $\Theta_t^*g$ are $G'$-invariant and converge to $g$ uniformly on $N$, so $\Theta_t$ is a local diffeomorphism up to the boundary. The invariant function $d(\Theta_t(p),N_t)$ has a maximum on $N$. If it is positive, it is attained at an interior point, because $\Theta_t(\partial N)=\partial N_t$. But $\Theta_t$ is open there, and the distance from $N_t$ has no local maximum outside $N_t$. So $\Theta_t(N)\subset N_t$, and interior points are mapped to interior points. The induced map $N/G'\to N_t/\chi_t(\Gamma)$ is a local homeomorphism between compact connected manifolds with boundary that maps the boundary to the boundary and the interior to the interior; so it is a covering. It is injective on the boundary, because it is $X_tX_{t'}^{-1}$ there. Therefore it is a diffeomorphism, and since $\chi_t\chi_{t'}^{-1}$ is an isomorphism, $\Theta_t$ is a diffeomorphism.
\end{proof}

\subsection{An elliptic boundary value problem}
Let $\mathsf{Y}$ be a compact oriented $3$-manifold with boundary and a smooth Riemannian metric, with exterior normal $\nn$ and with mean curvature $H>0$ of the boundary. For a vector field $U$ on $\mathsf{Y}$ let $U^\top$ be its tangential part on $\partial \mathsf{Y}$. Let $\mathcal H=\{U\in H^1(T\mathsf{Y}):U^\top=0\text{ on }\partial \mathsf{Y}\}$.

\begin{lemma}\label{lem:elliptic}
Let $k\ge0$ and let $\cX_k=\{U\in H^{k+2}(T\mathsf{Y}):U^\top=0\text{ on }\partial \mathsf{Y}\}$. The map
\[
\mathcal P\colon\cX_k\to H^k(T\mathsf{Y})\times H^{k+1/2}(\partial \mathsf{Y}),\qquad\mathcal P(U)=\bigl(-\Delta U+2U,\ \dvg U|_{\partial \mathsf{Y}}\bigr)
\]
is an isomorphism of Banach spaces.
\end{lemma}
\begin{proof}
For $U\in\mathcal H$ we write $U=u\nn$ on $\partial \mathsf{Y}$. For $U\in\cX_k$ we have $\dvg U=\langle D_\nn U,\nn\rangle+Hu$ on $\partial \mathsf{Y}$. Hence for $W\in\mathcal H$, $W=w\nn$ on $\partial \mathsf{Y}$,
\begin{equation}\label{eq:aform}
\begin{aligned}
a(U,W)&:=\int_{\mathsf{Y}}(\langle DU,DW\rangle+2\langle U,W\rangle)dv+\int_{\partial \mathsf{Y}}Huw\,da\\
&\phantom{:}=\int_{\mathsf{Y}}\langle-\Delta U+2U,W\rangle dv+\int_{\partial \mathsf{Y}}\dvg U\,w\,da .
\end{aligned}
\end{equation}
The form $a$ is bounded on $\mathcal H$, and $a(U,U)\ge\norm U_{H^1}^2$. So $\mathcal P$ is injective. Let $F\in H^k$ and $b\in H^{k+1/2}$. By the theorem of Lax and Milgram there is $U\in\mathcal H$ with
\begin{equation}\label{eq:weak}
a(U,W)=\int_{\mathsf{Y}}\langle F,W\rangle dv+\int_{\partial \mathsf{Y}}b\,w\,da\qquad(W\in\mathcal H).
\end{equation}
We show $U\in H^{k+2}$. Then~\eqref{eq:aform} and~\eqref{eq:weak} give $\mathcal P(U)=(F,b)$, so $\mathcal P$ is bijective, and it is an isomorphism by the open mapping theorem.

By induction we may assume that $U\in H^{m+1}$ with $0\le m\le k$, and we show $U\in H^{m+2}$. Near a boundary point we use coordinates with $\mathsf{Y}=\{x_3\ge0\}$ and a smooth orthonormal frame $e_1,e_2,e_3$ with $e_3=-\nn$ on $\{x_3=0\}$. We write $U=\sum u_ae_a$; then $u_1=u_2=0$ on $\{x_3=0\}$. Let $\mathsf w$ be a scalar $H^1$ function with support in the coordinate domain, away from its curved boundary, and insert $W=\mathsf we_a$ in~\eqref{eq:weak}; for $a=1,2$ we require $\mathsf w=0$ on $\{x_3=0\}$, and for $a=3$ there is no condition. The principal part of $a(U,\mathsf we_a)$ is $\int g^{ij}\partial_iu_a\partial_j\mathsf w\sqrt g\,dx$, because the frame is orthonormal. The other terms are integrals of $u_b\partial_j\mathsf w$, $\partial_ju_b\mathsf w$ and $u_b\mathsf w$ with smooth coefficients, and for $a=3$ a boundary integral of $u_3\mathsf w$. We integrate the terms with $u_b\partial_j\mathsf w$ by parts. On $\{x_3=0\}$ this produces only terms $c\,u_3\mathsf w$ for $a=3$, since $u_1=u_2=0$ there. So $u_a$ is a weak solution of the scalar equation
\[
-\partial_j(\sqrt g\,g^{ij}\partial_iu_a)=F'_a,\qquad F_a'\in H^m ,
\]
where $F_a'$ consists of a component of $F$ and of first derivatives of $U$. For $a=1,2$ the boundary condition is $u_a=0$, and for $a=3$ the conormal derivative is a combination of $b$ and $u_3$ with smooth coefficients, which is in $H^{m+1/2}(\{x_3=0\})$. By~\ref{S5} $U$ is in $H^{m+2}$ near the boundary point. In the interior the same argument applies without boundary conditions.
\end{proof}

\begin{remark}\label{rem:compl}
The lemma says in particular that the boundary value problem $(-\Delta U+2U,\,U^\top,\,\dvg U)$ is elliptic in the sense of~\cite{ADN64}. The complementing condition can be seen directly. In a boundary point with orthonormal coordinates and for a real covector $\xi'=(\xi_1,\xi_2)\ne0$ the bounded solutions on $\{x_3\ge0\}$ of the principal part $(-\partial_3^2+|\xi'|^2)u=0$ are $u=e^{-|\xi'|x_3}(c_1,c_2,c_3)$. The principal parts of the boundary operators give $c_1=0$, $c_2=0$ and $i\xi_1c_1+i\xi_2c_2-|\xi'|c_3=0$. So $c=0$.
\end{remark}

\subsection{Existence, uniqueness and continuity}
\begin{proposition}\label{prop:gauge}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $t\in(0,\frac12]$ there is exactly one automorphic vector field $V_t$ on $N_t$, smooth up to the boundary, whose tangential part on $\partial N_t$ is that of $Z_t$ and for which $\Delta V_t=2V_t$ and $g'=\Lie_{V_t}g$ is traceless and divergence-free.
\item For $t\to t'$ the fields $(d\Theta_t)^{-1}(V_t\circ\Theta_t)$ on $N_{t'}$ converge to $V_{t'}$, uniformly with all derivatives on every compact subset of $N_{t'}$. Such a set may contain points of $\partial N_{t'}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $t'\in(0,\frac12]$, and let $t$ be near $t'$ (or $t=t'$). The field $Y_t=\partial_t\Theta_t\circ\Theta_t^{-1}$ on $N_t$ is smooth up to the boundary. Differentiation of the equivariance of $\Theta_t$ shows that it is automorphic, and $Y_t=Z_t$ on $\partial N_t$ since $\Theta_tX_{t'}=X_t$. We look for $V_t=Y_t+U_t$ with an invariant field $U_t$ on $N_t$ such that
\begin{equation}\label{eq:strongU}
-\Delta U_t+2U_t=\Delta Y_t-2Y_t\ \text{ in }N_t,\qquad U_t^\top=0,\quad\dvg U_t=-\dvg Y_t\ \text{ on }\partial N_t .
\end{equation}
The right sides are invariant. Let $\mathsf{Y}=N_{t'}/\chi_{t'}(\Gamma)$, with the metrics $g_t$ induced by $\Theta_t^*g$, and let $U_t^*=(d\Theta_t)^{-1}(U_t\circ\Theta_t)$, $Y_t^*=(d\Theta_t)^{-1}(Y_t\circ\Theta_t)$. Then~\eqref{eq:strongU} is the equation $\mathcal P_t(U_t^*)=E_t$, where $\mathcal P_t$ is the map of Lemma~\ref{lem:elliptic} for the metric $g_t$, and $E_t=(\Delta_tY^*_t-2Y^*_t,\,-\dvg_tY^*_t)$. The mean curvature of the boundary is positive, because $k_1k_2=t>0$ and $k_i\ge0$. The space $\cX_k$ is the same for all $t$: since $d\Theta_t$ maps normal vectors to normal vectors, the normal line of $\partial \mathsf{Y}$ is the same for all metrics $g_t$. By Lemma~\ref{lem:elliptic} there is exactly one solution $U_t^*\in\cX_k$ for every $k$, so $U_t$ is smooth up to the boundary. Then $V_t=Y_t+U_t$ satisfies $\Delta V_t=2V_t$, and $\dvg V_t=0$ on $\partial N_t$. Since the Ricci tensor is $-2g$,
\begin{equation}\label{eq:Bianchi}
\dvg(\Lie_Vg)-\tfrac12\nabla\tr(\Lie_Vg)=\Delta V-2V,\qquad\tr(\Lie_Vg)=2\dvg V,\qquad\dvg(\Delta V)=\Delta(\dvg V)-2\dvg V .
\end{equation}
So the invariant function $u=\dvg V_t$ satisfies $\Delta u=4u$ and $u=0$ on $\partial N_t$, and $u=0$ by integration over the compact quotient. Hence $\tr g'=0$ and $\dvg g'=0$. If $V$ and $V'$ are two fields as in (a), $U=V-V'$ is invariant and normal on the boundary, $\dvg U=0$ and $\Delta U=2U$, so $\mathcal P_t(U^*)=0$ and $U=0$. This proves~(a).

(b) The coefficients of $\mathcal P_t$ and the fields $Y_t^*$ are smooth in $(t,p)$, and $\mathsf{Y}$ is compact. So $\mathcal P_t\to\mathcal P_{t'}$ in the operator norm and $E_t\to E_{t'}$ in $H^k\times H^{k+1/2}$. Inversion is continuous on the open set of invertible operators. Hence $U_t^*=\mathcal P_t^{-1}E_t\to U_{t'}^*$ in $H^{k+2}(T\mathsf{Y})$ for every $k$, and by the Sobolev embedding with all derivatives uniformly on $\mathsf{Y}$. Since $Y_t^*\to Y_{t'}$ smoothly on compact subsets of $N_{t'}$, (b) follows.
\end{proof}
If $(\chi_t,X_t)$ is replaced by $(A_t\chi_tA_t^{-1},A_tX_t)$ with a $C^1$ path $A_t$ in $\Ip$, then $Z_t$ is replaced by $\dot A_tA_t^{-1}+(A_t)_*Z_t$, where $\dot A_tA_t^{-1}$ is regarded as a Killing field. The field that belongs to the new path is
\begin{equation}\label{eq:changeframe}
\dot A_tA_t^{-1}+(A_t)_*V_t .
\end{equation}

\section{The energy estimate}\label{sec:energy}

\subsection{The mass of the weight}
In Sections~\ref{sec:energy} to~\ref{sec:displace} \emph{uniform constants} are constants that depend only on the number $M'$ in~\eqref{eq:unifn}. They do not depend on $n$ and $t$. For $y\in\HH^3$ let $d_y=d(y,\cdot)$ and
\[
\varphi_y=\frac1{\cosh d_y},\qquad\text{so that}\quad|d\varphi_y|=\tanh(d_y)\,\varphi_y<\varphi_y .
\]
This function is smooth on $\HH^3$, since $\cosh d_y$ is smooth.

\begin{lemma}\label{lem:mass}
Let $y\in\HH^3$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $N\subset\HH^3$ be a closed convex set with interior points and smooth boundary. Then
\[
\int_{\partial N}\varphi_y^2\,(1+H)\,da\le16\pi .
\]
\item For $t\in(0,\frac12]$ the integral of $\varphi_y^2$ over $N_t$ is finite.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\cG_N\colon\partial N\to\Sph$ map a point to the end of the exterior normal ray. This map is injective. In fact, let $x\in\partial N$, and let $\mathcal B_x$ be the closed horoball with centre $\cG_N(x)$ and $x$ on its boundary. It lies in the closed half-space beyond the tangent plane at $x$ and meets this plane only in $x$, so $N\cap\mathcal B_x=\{x\}$. If $\cG_N(x)=\cG_N(x')$, one of the horoballs $\mathcal B_x$ and $\mathcal B_{x'}$ contains the other one, and $x=x'$.

As in the proof of Lemma~\ref{lem:S}(a) the differential of $\cG_N$ at $x$ is $\id+B$ for the visual metric $c_x$. Its determinant is $1+H+\det B\ge1+H$, since $B\ge0$. By $c_x\le e^{d_y(x)}c_y$ the Jacobian of $\cG_N$ at $x$ for the metric $c_y$ is at least $e^{-2d_y(x)}(1+H(x))$. Since $\cG_N$ is injective,
\[
\int_{\partial N}e^{-2d_y}(1+H)\,da\le\area_{c_y}(\cG_N(\partial N))\le4\pi ,
\]
and $\varphi_y^2\le4e^{-2d_y}$.

(b) Let $G'=\chi_t(\Gamma)$. This group is torsion-free and discrete, and it acts freely and properly discontinuously on $\Omega_t=\Sph\setminus\Lambda_t\ne\emptyset$. So there is a round disc $D\subset\Omega_t$ whose images $\gamma D$, $\gamma\in G'$, are disjoint. We have $\gamma^*c_y=c_{\gamma^{-1}y}\ge e^{-d(y,\gamma y)}c_y$. Hence
\[
\area_{c_y}(D)\sum_{\gamma\in G'}e^{-2d(y,\gamma y)}\le\sum_{\gamma\in G'}\area_{c_y}(\gamma D)\le4\pi .
\]
Since $N_t/G'$ is compact, there are $r>0$ and a compact set $Q\subset B(y,r)$ such that $N_t$ is the union of the sets $\gamma Q$. On $\gamma Q$ we have $d_y\ge d(y,\gamma y)-r$ and $\varphi_y^2\le4e^{2r}e^{-2d(y,\gamma y)}$. We sum the integrals over the sets $\gamma Q$, whose volumes are equal.
\end{proof}
The integral in~(b) is finite for each $n$ and $t$, and no uniform bound for it is needed.

\subsection{The energy identity}
We fix $t\in(0,\frac12]$ and write $N,V,Z,\lambda$ for $N_t,V_t,Z_t,\lambda(t)$, with the field $V_t$ of Proposition~\ref{prop:gauge}. For $1$-forms $\eta$ with values in $T\HH^3$, in particular for symmetric tensors, let $(d^D\eta)(X,Y)=(D_X\eta)Y-(D_Y\eta)X$. We use the norm $|\Xi|^2=\sum_{i<k}|\Xi(e_i,e_k)|^2$ for $2$-forms with values in $T\HH^3$. Let
\[
g'=\Lie_Vg,\quad\Xi=d^Dg',\quad V-Z=f\nn\ \text{ on }\partial N,\quad T=(g'(\nn))^\top,\quad w=T-2\nabla f .
\]
The tensors $g',\Xi,f,T,w$ are $\chi_t(\Gamma)$-invariant and smooth up to the boundary, hence bounded, and so are their derivatives.

\begin{proposition}\label{prop:identity}
Let $\varphi$ be a positive smooth function on $\HH^3$ with $|d\varphi|\le\varphi$ and $\int_N\varphi^2dv+\int_{\partial N}\varphi^2da<\infty$. Then
\begin{multline}\label{eq:W}
\int_N\varphi^2(|\Xi|^2+|g'|^2)dv+\int_{\partial N}\varphi^2(4Hf^2+\langle Pw,w\rangle)da\\
=-2\int_N\varphi\langle\Xi,d\varphi\wedge g'\rangle dv+4\int_{\partial N}\varphi f\langle\nabla\varphi,Pw\rangle da-4\lambda\int_{\partial N}\varphi^2f\,da ,
\end{multline}
where $(d\varphi\wedge g')(X,Y)=d\varphi(X)g'(Y)-d\varphi(Y)g'(X)$.
\end{proposition}
This is the identity of~\cite[Prop.~7.2]{TomB} for the strain $s=\lambda\id$, with a simpler source term. Without a weight an identity with the same boundary terms $4Hf^2$ and $\langle Pw,w\rangle$ was proved by Dular and Schlenker~\cite[Lemma~1.5]{DS26}. In their lemma the second factor is an arbitrary symmetric tensor whose tangential part on the boundary is a multiple of $B$. The normalization of $g'$ is the one of~\cite[Lemma~1.4]{DS26}, which is taken there from~\cite[Lemmas~1 and~2]{Sch01}.
\begin{proof}
\emph{Step 1: the equation for $g'$.} We show
\begin{equation}\label{eq:harm}
(d^D)^*\Xi=-g',\qquad\text{where }((d^D)^*\Xi)(Y)=-\sum_i(D_{e_i}\Xi)(e_i,Y).
\end{equation}
The tensor $g'$ is a traceless and divergence-free variation of $g$ through metrics with Ricci tensor $-2$ times the metric. The linearization of this equation for a traceless divergence-free tensor $\eta$ in curvature $-1$ is $-\Delta\eta-6\eta=-4\eta$, so $\Delta g'=-2g'$. Moreover
\[
((d^D)^*d^D\eta)(Y)=-\Delta\eta(Y)+\sum_i(D^2_{e_i,Y}\eta)e_i ,
\]
and since $\dvg\eta=0$, the sum is $\sum_i(R(e_i,Y)(\eta e_i)-\eta(R(e_i,Y)e_i))=(\tr\eta)Y-\eta Y-2\eta Y=-3\eta Y$. So $(d^D)^*d^Dg'=2g'-3g'=-g'$.

\emph{Step 2: boundary values.} The tangential part of $\Lie_Vg$ on $\partial N$ depends only on $V|_{\partial N}=Z+f\nn$. The contribution of $Z$ is $\partial_th_t=\lambda h_t$, since $\dot\lambda=\lambda^2$, and that of $f\nn$ is $2fB$. With $\tr g'=0$
\begin{equation}\label{eq:gT}
g'_\top=\lambda\id+2fB,\qquad g'(\nn,\nn)=-2\lambda-2fH .
\end{equation}
Let $\xi$ be tangential. From $D_\xi\nn=B\xi$ we get $(D_\xi g')(\nn,\nn)=\langle\nabla(g'(\nn,\nn))-2BT,\xi\rangle$. In a tangential orthonormal frame with $\nabla e_i=0$ at the point considered, $D_{e_i}e_k=-\II(e_i,e_k)\nn$, and the tangential part of $\dvg g'=0$ is $((D_\nn g')\nn)^\top+\dvg g'_\top+HT+BT=0$. Hence
\[
\langle\Xi(\nn,\xi),\nn\rangle=(D_\nn g')(\xi,\nn)-(D_\xi g')(\nn,\nn)=-\langle\dvg g'_\top+\nabla(g'(\nn,\nn))+PT,\xi\rangle .
\]
By~\eqref{eq:gT} and $\dvg B=\nabla H$ we have $\dvg g'_\top+\nabla(g'(\nn,\nn))=2B\nabla f-2H\nabla f=-2P\nabla f$. Therefore
\begin{equation}\label{eq:Xinu}
\langle\Xi(\nn,\xi),\nn\rangle=-\langle Pw,\xi\rangle .
\end{equation}
Let $\Xi_\nn$ be the endomorphism of $T\partial N$ that is the tangential part of $\xi\mapsto\Xi(\nn,\xi)$. Its trace is
\begin{equation}\label{eq:trXi}
\tr\Xi_\nn=\sum_i(D_\nn g')(e_i,e_i)-\sum_i(D_{e_i}g')(\nn,e_i)=-(D_\nn g')(\nn,\nn)+(D_\nn g')(\nn,\nn)=0 ,
\end{equation}
where the first sum is computed with $\tr g'=0$ and the second one with $\dvg g'=0$. The $(\nn,\nn)$-component of~\eqref{eq:harm} is $-\sum_i\langle(D_{e_i}\Xi)(e_i,\nn),\nn\rangle=2\lambda+2fH$ with the sum over the tangential frame. We differentiate $\langle\Xi(e_i,\nn),\nn\rangle=\langle Pw,e_i\rangle$ in the direction $e_i$ and sum over $i$. Since $\Xi(\nn,\nn)=0$, $\sum_i\Xi(e_i,Be_i)=0$ by the symmetry of $B$, and $\sum_i\langle\Xi(e_i,\nn),Be_i\rangle=-\tr(\Xi_\nn B)$, we obtain
\begin{equation}\label{eq:traceB}
\tr(\Xi_\nn B)+\dvg(Pw)+2Hf+2\lambda=0 .
\end{equation}

\emph{Step 3: compactly supported weights.} Let $\varphi$ be smooth with compact support in $\HH^3$; its support may meet $\partial N$. Then $d^D(\varphi^2g')=\varphi^2\Xi+2\varphi\,d\varphi\wedge g'$. By the divergence theorem and~\eqref{eq:harm}
\[
\int_N\langle\Xi,d^D(\varphi^2g')\rangle dv=-\int_N\varphi^2|g'|^2dv+\int_{\partial N}\varphi^2\sum_i\langle\Xi(\nn,e_i),g'(e_i)\rangle da .
\]
Since $g'(e_i)=g'_\top e_i+\langle T,e_i\rangle\nn$, the last sum is $\tr(\Xi_\nn g'_\top)-\langle Pw,T\rangle$ by~\eqref{eq:Xinu}, and by~\eqref{eq:gT}, \eqref{eq:trXi} and~\eqref{eq:traceB}
\[
\tr(\Xi_\nn g'_\top)=\lambda\tr\Xi_\nn+2f\tr(\Xi_\nn B)=-2f\dvg(Pw)-4Hf^2-4\lambda f .
\]
Finally $-2\int\varphi^2f\dvg(Pw)da=\int(2\varphi^2\langle\nabla f,Pw\rangle+4\varphi f\langle\nabla\varphi,Pw\rangle)da$. Together this is~\eqref{eq:W}.

\emph{Step 4: general weights.} Let $\eta_r=\eta(d_o-r)$ with a smooth $\eta\colon\R\to[0,1]$ that is $1$ on $(-\infty,0]$ and $0$ on $[1,\infty)$. For $r\ge1$ we apply Step~3 to $\varphi\eta_r$. Since $g',\Xi,f,w,P,H$ are bounded on $N$ and $\partial N$ (with constants that depend on the group and on $t$) and $|d(\varphi\eta_r)|\le C\varphi$, all integrands are bounded by a multiple of $\varphi^2$, which is integrable. They converge pointwise to those for $\varphi$ as $r\to\infty$.
\end{proof}

\subsection{The estimate on balls}
Since $k_1k_2=\det B=1+K=t$ and $k_i\ge0$, the eigenvalues of $B$ satisfy
\begin{equation}\label{eq:H}
k_1>0,\qquad H\ge2\sqrt t,\qquad\frac1{k_1}=\frac{k_2}t\le\frac Ht .
\end{equation}

\begin{proposition}\label{prop:energy}
Let $t\in(0,\frac12]$, $y\in\HH^3$ and $R>0$. Then
\[
\int_{N_t\cap B(y,R)}(|\Xi|^2+|g'|^2)dv+\int_{\partial N_t\cap B(y,R)}Hf^2da\le\frac{128\pi e^{4R}}t .
\]
\end{proposition}
\begin{proof}
Let $\varphi=\varphi_y$ and $a=\tanh d_y$, so $0\le a<1$ and $|d\varphi|=a\varphi$. By Lemma~\ref{lem:mass} Proposition~\ref{prop:identity} applies. The tensors are bounded and $H$ is bounded on $\partial N$, so all integrals in this proof are finite. We estimate the right side of~\eqref{eq:W}.

In an orthonormal frame with $e_1$ in the direction of the gradient of $\varphi$ one sees that $|d\varphi\wedge g'|\le|d\varphi||g'|=a\varphi|g'|$. Hence
\[
2\varphi|\langle\Xi,d\varphi\wedge g'\rangle|\le a\varphi^2(|\Xi|^2+|g'|^2) .
\]
The form $P$ is non-negative, and its largest eigenvalue is $k_2$. On $\partial N$ we have $|\nabla\varphi|\le a\varphi$. So
\[
4\varphi|f\langle\nabla\varphi,Pw\rangle|\le4a\varphi^2|f|\sqrt{k_2}\,\langle Pw,w\rangle^{1/2}\le a\varphi^2(4k_2f^2+\langle Pw,w\rangle) .
\]
The left side of~\eqref{eq:W} contains $4\varphi^2Hf^2$. After subtraction of $4a\varphi^2k_2f^2$ there remains $4\varphi^2bf^2$ with
\[
b=H-ak_2=k_1+(1-a)k_2,\qquad b\ge k_1,\qquad b\ge(1-a)H .
\]
Since $\lambda\le2$, the last term in~\eqref{eq:W} satisfies
\[
4\lambda\varphi^2|f|\le2\varphi^2bf^2+\frac{2\lambda^2\varphi^2}b\le2\varphi^2bf^2+\frac{8\varphi^2}{k_1} .
\]
We insert the three estimates in~\eqref{eq:W} and use~\eqref{eq:H} and Lemma~\ref{lem:mass}(a). This gives
\begin{multline*}
\int_N(1-a)\varphi^2(|\Xi|^2+|g'|^2)dv+\int_{\partial N}(1-a)\varphi^2\bigl(2Hf^2+\langle Pw,w\rangle\bigr)da\\
\le\int_{\partial N}\frac{8\varphi^2}{k_1}da\le\frac8t\int_{\partial N}\varphi^2H\,da\le\frac{128\pi}t .
\end{multline*}
On $B(y,R)$ we have $1-a\ge1-\tanh R=2/(e^{2R}+1)\ge e^{-2R}$ and $\varphi^2\ge e^{-2R}$.
\end{proof}
The number $a$ tends to $1$ at infinity. The source term can be absorbed because the cross term contains $k_2$ and not $H$, so that the positive number $k_1=t/k_2$ remains. The constant in the proposition does not depend on the group.

\section{Killing fields and thickness}\label{sec:killing}

\subsection{The local mean of a vector field}
Let $\kk$ be the $6$-dimensional space of Killing fields of $\HH^3$. A Killing field $\kappa$ is determined by $\kappa(y)$ and the skew endomorphism $D\kappa(y)$ at one point $y$, and every pair $(v,\omega)\in T_y\HH^3\oplus\mathfrak{so}(T_y\HH^3)$ occurs. We put $|\kappa|_y=|\kappa(y)|+|D\kappa(y)|$. By compactness and homogeneity
\begin{equation}\label{eq:norms}
|\kappa|_{y'}\le C(\rho)|\kappa|_y\qquad\text{if }d(y,y')\le\rho .
\end{equation}
For a $C^1$ vector field $V$ and a point $y$ let $\kk_V(y)\in\kk$ be the Killing field $\kappa$ with
\[
\kappa(y)=V(y),\qquad D\kappa(y)=\skw(DV(y)) .
\]
For a closed convex set $N$ with interior points, $x\in N$ and a $C^1$ vector field $V$ on $N$ let
\[
A(x)=N\cap\overline{B(x,1)},\qquad\kappa_x[V]=\frac1{\vol A(x)}\int_{A(x)}\kk_V(y)\,dv(y)\in\kk .
\]
The map $V\mapsto\kappa_x[V]$ is linear, $\kappa_x[V]=V$ if $V$ is a Killing field, and for $A\in\Ip$ we have $\kappa_{A(x)}[A_*V]=A_*\kappa_x[V]$, where the left side is formed with $A(N)$.

For $E\subset N$ let $\mathcal Q(E)=\int_E(|\Xi|^2+|g'|^2)dv$ with $g'=\Lie_Vg$ and $\Xi=d^Dg'$.

\begin{lemma}\label{lem:T}
There is a universal constant $C$ with the following property. Let $N$ be a closed convex set with smooth boundary and interior points, $V$ a vector field on $N$ that is smooth up to the boundary, and $x,x'\in N$ with $d(x,x')\le1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\int_{A(x)}|\kk_V(y)-\kappa_x[V]|_x^2dv(y)\le C\mathcal Q(A(x))$, and $\norm{V-\kappa_x[V]}_{H^1(A(x))}^2\le C\mathcal Q(A(x))$.
\item If $A(x)$ contains a ball of radius $r_1>0$, then
\[
\int_{\partial N\cap B(x,1)}|V-\kappa_x[V]|da\le C\,r_1^{-1/2}\mathcal Q(A(x))^{1/2} .
\]
\item $|\kappa_x[V]-\kappa_{x'}[V]|_x\le C\bigl(\vol(A(x))^{-1/2}+\vol(A(x'))^{-1/2}\bigr)\mathcal Q(N\cap\overline{B(x,2)})^{1/2}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The derivative of $\kk_V$.} Let $DV=e+\omega$ with the symmetric part $e$ and the skew part $\omega$; so $g'=2e$. On the bundle $T\HH^3\oplus\mathfrak{so}(T\HH^3)$ consider the connection
\[
\widehat D_X(v,\omega)=(D_Xv-\omega X,\ D_X\omega-R(X,v)) .
\]
Killing fields satisfy $D^2_{X,Y}\kappa=R(X,\kappa)Y$, so the sections $(\kappa,D\kappa)$ are parallel for $\widehat D$. Since every element of a fibre is the value of such a section, $\widehat D$ is flat, and it is the trivial connection in the trivialization of the bundle by $\kk$. The section $(V,\omega)$ corresponds to the map $\kk_V$ to $\kk$. So the derivative of $\kk_V$ at $y$ in the direction $X$ is the Killing field $\kappa$ with
\begin{equation}\label{eq:dk}
\kappa(y)=eX,\qquad D\kappa(y)=\Omega(X):=D_X\omega-R(X,V) .
\end{equation}
We claim that
\begin{equation}\label{eq:alt}
(d^De)(X,Y)=-\bigl(\Omega(X)Y-\Omega(Y)X\bigr) .
\end{equation}
In fact $(D_Xe)Y=D^2_{X,Y}V-(D_X\omega)Y$, so
\[
(d^De)(X,Y)=R(X,Y)V-\Omega(X)Y-R(X,V)Y+\Omega(Y)X+R(Y,V)X ,
\]
and the curvature terms cancel by the Bianchi identity. The linear map that sends $\Omega\in T^*\otimes\mathfrak{so}(T)$ to $\Omega(X)Y-\Omega(Y)X$ in $\Lambda^2T^*\otimes T$ is injective: if $\Omega(X)Y=\Omega(Y)X$, the trilinear form $\langle\Omega(X)Y,W\rangle$ is symmetric in $X,Y$ and alternating in $Y,W$, hence zero. By homogeneity $|\Omega|\le C|d^De|$ with a universal constant. With $\Xi=2d^De$ and~\eqref{eq:dk}
\begin{equation}\label{eq:dkbound}
|d\kk_V(y)|_y\le C(|g'|+|\Xi|)(y) .
\end{equation}

(a) We use the projective model with centre $x$. In $B(x,2)$ the hyperbolic and the Euclidean metric, volume and area elements are comparable with universal constants, and convex sets are convex. By~\ref{S4}, applied to the components of $\kk_V$ on the interior of $A(x)$, whose Euclidean diameter is at most $2$, and by~\eqref{eq:norms} and~\eqref{eq:dkbound}
\[
\int_{A(x)}|\kk_V(y)-\bar\kappa|_x^2dv(y)\le C\mathcal Q(A(x)) ,
\]
where $\bar\kappa$ is the mean value for the Euclidean volume. The square of $|\bar\kappa-\kappa_x[V]|_x$ is at most the mean value of $|\kk_V-\bar\kappa|_x^2$ for the hyperbolic volume. This gives the first claim. For the second one let $\kappa=\kappa_x[V]$. Then $(V-\kappa)(y)=(\kk_V(y)-\kappa)(y)$ and $D(V-\kappa)(y)=e(y)+D(\kk_V(y)-\kappa)(y)$, and~\eqref{eq:norms} applies.

(b) In the projective model with centre $x$ the set $A=A(x)$ contains a Euclidean ball of radius $r\ge cr_1$ with a centre $p$. For almost every $y\in\partial A$ the supporting plane at $y$ does not meet the interior of this ball, so $\langle y-p,n\rangle\ge r$ for the Euclidean exterior normal $n$. For $u=|V-\kappa_x[V]|$ we get, with Euclidean quantities,
\[
r\int_{\partial A}u^2dS\le\int_{\partial A}u^2\langle y-p,n\rangle dS=\int_A(3u^2+2u\langle\nabla u,y-p\rangle)dy\le C\norm u^2_{H^1(A)} .
\]
Since $\partial N\cap B(x,1)\subset\partial A$ has area at most $4\pi\sinh^21$, the claim follows from~(a) and the Cauchy--Schwarz inequality.

(c) Let $A_2=N\cap\overline{B(x,2)}$, which contains $A(x)$ and $A(x')$. As in (a), there is $\kappa_2\in\kk$ with $\int_{A_2}|\kk_V-\kappa_2|_x^2dv\le C\mathcal Q(A_2)$. Hence
\[
\vol(A(x))\,|\kappa_x[V]-\kappa_2|_x^2\le\int_{A(x)}|\kk_V-\kappa_2|_x^2dv\le C\mathcal Q(A_2) ,
\]
and the same holds for $x'$.
\end{proof}
No constant in the lemma depends on the thickness of $N$. The thickness enters only through $r_1$ and the volumes in (b) and (c).

\subsection{The thickness}
If $N$ is close to a flat set, this set may have edges, also near the point considered. But it contains a disc of a fixed size at a bounded distance.

\begin{lemma}\label{lem:dichotomy}
For $M\ge0$ there are $\eps_0,s_0\in(0,\frac1{64})$, depending only on $M$, with the following property. Let $N$ be a closed convex set with interior points such that $\Lambda=\partial_\infty N\ne\Sph$ is uniformly perfect with the constant $M$ and $N\subset\{d(\cdot,\hull(\Lambda))\le1\}$, and let $z\in N$. Then $N\cap B(z,\frac12)$ contains a ball of radius $\eps_0$, or there are Euclidean coordinates $(y,x_3)\in\R^2\times\R$ of the projective model with centre $z$, a point $y_*\in\R^2$ with $|y_*|\le\frac14$ and a number $s\in[s_0,\frac1{64}]$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $|x_3|\le\frac s{100}$ at all points of $N$ with $|(y,x_3)|\le\frac34$;
\item for every $y$ with $|y-y_*|\le4s$ the line $\{y\}\times\R$ meets $N$ in a point with $|x_3|\le\frac s{100}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose that this is false. Then for every $j\geq65$ there is a set $N_j$ with $z=o\in N_j$ for which the property fails with $\eps_0=s_0=1/j$. Let $\Lambda_j=\partial_\infty N_j$. By~\ref{T1} $\diam\Lambda_j\ge c$. For a subsequence $\Lambda_j\to\Lambda$, and the closures of $N_j$ converge to a compact convex set, whose part $K$ in $\HH^3$ contains $o$. If $\Lambda=\Sph$, then $K=\HH^3$ has interior points, and the next paragraph applies. Otherwise, as in Section~\ref{sec:limits}, $\Lambda$ is uniformly perfect with the constant $M$, and $\Lambda$ is infinite. Moreover $\hull(\Lambda)\subset K$, and points of $K$ have distance at most $1$ from $\hull(\Lambda)$. No three points of $\Lambda$ are on a line, so $K$ has dimension at least $2$.

If $K$ has interior points, $K\cap B(o,\frac14)$ has interior points, since $K$ contains the segments from $o$ to the points of a small ball in $K$. So it contains a ball of radius $2\nu>0$, and by convexity $N_j\cap B(o,\frac12)$ contains a ball of radius $\nu$ for large $j$. This is a contradiction for $1/j\le\nu$.

Otherwise $K$ lies in a plane through $o$. We choose the coordinates such that $K\subset\{x_3=0\}$. The set $K$ has relative interior points, and since it contains the segments from $o$ to the points of a small disc in $K$, there are $y_*$ with $|y_*|\le\frac14$ and $s\in(0,\frac1{64}]$ with $\{(y,0):|y-y_*|\le8s\}\subset K$. For large $j$ (i) holds for $N_j$ with these numbers, because the closures converge. For large $j$ the set $N_j$ contains points close to the vertices of a regular polygon in $K$ whose interior contains $\{|y-y_*|\le4s\}$. Their convex hull is contained in $N_j$ and in $\{|x_3|\le\frac s{100}\}$, and its projection to the plane contains this disc. So (ii) holds as well, and this is a contradiction for $1/j\le s$.
\end{proof}

\begin{proposition}\label{prop:thick}
There is a uniform constant $c_T>0$ such that for all $t\in(0,\frac12]$ and all $x\in N_t$ the set $A(x)=N_t\cap\overline{B(x,1)}$ contains a ball of radius $c_T\sqrt t$, and $\vol(A(x))\ge c_T\sqrt t$.
\end{proposition}
\begin{proof}
Let $N=N_t$. By Lemma~\ref{lem:Nt} Lemma~\ref{lem:dichotomy} applies with $M_*$ and $z=x$. If $N\cap B(x,\frac12)$ contains a ball of radius $\eps_0(M_*)$, we take this ball. Otherwise we have coordinates $(y,x_3)$, $y_*$ and $s\ge s_0(M_*)$ as in the lemma. Let $G=\{|y-y_*|<4s\}$, so $|y|<\frac5{16}$ on $G$. For $y\in G$ the segment $N\cap(\{y\}\times\R)$ contains a point with $|x_3|\le\frac s{100}$. If it contained a point with $|x_3|>\frac s{100}$, it would contain such points close to $\{|x_3|=\frac s{100}\}$, which are in $\{|(y,x_3)|\le\frac34\}$, in contradiction to~(i). So
\[
N\cap(\{y\}\times\R)=\{y\}\times[h_-(y),h_+(y)],\qquad|h_\pm|\le\tfrac s{100}\qquad(y\in G).
\]
The function $h_+$ is concave and $h_-$ is convex. Points of $\partial N$ over the open disc $G$ have no vertical supporting plane, since $G$ is contained in the projection of $N$. The function $h_+-h_-\ge0$ is concave; if it had a zero in $G$, it would be zero on $G$, and $N$ would have no interior points. So $h_-<h_+$ and $h_\pm$ are smooth on $G$. Let $|y_0-y_*|\le s$, let $E(y_0)$ be the disc of radius $2s$ around $y_0$, which is contained in $G$, and let $e_0=h_+(y_0)-h_-(y_0)$. Let $\ell_\pm$ be the affine functions whose graphs are the tangent planes of the graphs of $h_\pm$ at $y_0$. Then
\[
\ell_-\le h_-\le h_+\le\ell_+\qquad\text{on }E(y_0) .
\]
The affine function $\ell_+-\ell_-$ is non-negative on $E(y_0)$ and equal to $e_0$ at the centre, so it is at most $2e_0$ on $E(y_0)$. Consequently $\psi=\ell_+-h_+$ satisfies
\[
0\le\psi\le\ell_+-\ell_-\le2e_0\qquad\text{on }E(y_0) .
\]

We compare the mean curvature with the Euclidean Laplacian $\Delta_e\psi$. In the projective model
\[
g=\frac{|dx|^2}{1-|x|^2}+\frac{\langle x,dx\rangle^2}{(1-|x|^2)^2},
\]
and the Christoffel symbols have the form $\Gamma_{ij}^k=\delta_i^ka_j+\delta_j^ka_i$ with functions $a_i$. So for tangent fields $X,Y$ of a surface $D_XY$ and the Euclidean derivative $\partial_XY$ differ by tangent vectors. If $n$ is the Euclidean unit normal of a surface, the $1$-form $\langle n,\cdot\rangle/|n|_*$ is the metric dual of the hyperbolic unit normal, where $|n|_*^2=(1-|x|^2)(1-\langle x,n\rangle^2)$ is the square of the norm of the $1$-form $\langle n,\cdot\rangle$ for $g$. Hence the second fundamental forms satisfy $\II=\mu\II_e$ with $\mu=1/|n|_*\le(1-|x|^2)^{-1}$. For the graph of $h_+$ over $G$ we have $|x|^2\le(\frac5{16})^2+10^{-4}<\frac15$, so $\mu\le\frac54$. Let $\widetilde\II_e$ be the pull-back of $\II_e$ to $G$, which is $-\Hess h_+/\sqrt{1+|\nabla h_+|^2}\ge0$. The pull-back of $g$ to $G$ is at least $|dy|^2$. Therefore
\[
H=\mu\tr_g\II_e\le\tfrac54\tr_{|dy|^2}\widetilde\II_e\le-\tfrac54\Delta_eh_+=\tfrac54\Delta_e\psi .
\]
With~\eqref{eq:H} we get $\Delta_e\psi\ge\sqrt t$ on $E(y_0)$. Let $\beta\ge0$ be a smooth function with support in the disc of radius $2s$ around $0$, $\int\beta\,dy=1$ and $\int|\Delta_e\beta|dy\le Cs^{-2}$. Then
\[
\sqrt t\le\int\beta(y-y_0)\Delta_e\psi(y)dy=\int\psi(y)\Delta_e\beta(y-y_0)dy\le2e_0Cs^{-2} .
\]
So $h_+-h_-\ge c_1s^2\sqrt t$ on $\{|y-y_*|\le s\}$ with a universal $c_1\in(0,1)$. By integration the Euclidean volume of $N$ over this disc is at least $cs^4\sqrt t$. By concavity and $|h_\pm|\le\frac s{100}$ on $G$ the functions $h_\pm$ have gradients at most $1$ on $\{|y-y_*|\le2s\}$. Hence the Euclidean ball of radius $c_1s^2\sqrt t/8$ around $(y_*,\frac12(h_+(y_*)+h_-(y_*)))$ is contained in $N$. All these points are in $B(x,1)$, where the Euclidean and the hyperbolic metric are comparable, and $s\ge s_0(M_*)$.
\end{proof}
Near an edge of a flat limit the estimate is false at smaller scales, since the two parts of $\partial N_t$ are joined there.

\section{The displacement}\label{sec:displace}

We keep the group $\Gamma=\Gamma_n$ and the smooth path $(\widehat\chi_t,\widehat X_t)$ of~\eqref{eq:smoothpath}, with the convex sets $\widehat N_t$ and the fields $\widehat V_t$ of Proposition~\ref{prop:gauge}. Let $T\in(0,\frac12]$. For $t\in(0,T]$ let
\[
\widehat\kappa_t=\kappa_{\widehat X_t(x_n)}[\widehat V_t]\in\kk .
\]
This is continuous in $t$. In fact, by Proposition~\ref{prop:gauge}(b) and Lemma~\ref{lem:Theta} the fields $\widehat V_t$ and their first derivatives converge for $t\to t'$, after transport by $\Theta_t$, uniformly on compact subsets of $\widehat N_{t'}$, and the characteristic functions of $\Theta_t^{-1}(\widehat N_t\cap\overline{B(\widehat X_t(x_n),1)})$ converge almost everywhere to that of $\widehat N_{t'}\cap\overline{B(\widehat X_{t'}(x_n),1)}$. Let $A_t\in\Ip$, $t\in(0,T]$, be the solution of the linear differential equation
\[
\dot A_t=-A_t\widehat\kappa_t,\qquad A_T=\id ,
\]
where $\widehat\kappa_t$ is regarded as an element of the Lie algebra of $\Ip$. We put $X_t=A_t\widehat X_t$, $N_t=A_t\widehat N_t$ and $o_t=X_t(x_n)\in\partial N_t$. By~\eqref{eq:changeframe} the field that belongs to this path is $V_t=\dot A_tA_t^{-1}+(A_t)_*\widehat V_t$, and since $\dot A_tA_t^{-1}=-(A_t)_*\widehat\kappa_t$, the properties of $\kappa_x[\cdot]$ give
\begin{equation}\label{eq:normal}
\kappa_{o_t}[V_t]=0\qquad(t\in(0,T]).
\end{equation}
The tensors $g'$, $\Xi$, $f$, $w$ for $V_t$ are the images of those for $\widehat V_t$, and Propositions~\ref{prop:energy} and~\ref{prop:thick} hold for $N_t$ and $V_t$. Let $Z_t=\partial_tX_t\circ X_t^{-1}=V_t-f\nn$ on $\partial N_t$.

\begin{lemma}\label{lem:Z}
For $s\ge1$ there is a constant $C(s)$, which depends on $s$ and the uniform constants, such that for all $t\in(0,T]$
\[
\int_{\partial N_t\cap B(o_t,s)}|Z_t|\,da\le C(s)\,t^{-3/4} .
\]
\end{lemma}
\begin{proof}
In this proof $C$ depends on $s$ and the uniform constants. Let $o=o_t$. By Proposition~\ref{prop:energy} with $y=o$ and $R=s+3$, where $\mathcal Q(E)$ is defined before Lemma~\ref{lem:T},
\begin{equation}\label{eq:local}
\mathcal Q(N_t\cap B(o,s+3))+\int_{\partial N_t\cap B(o,s+3)}Hf^2da\le Ct^{-1} .
\end{equation}
Since $\area(\partial N_t\cap B(o,s))\le4\pi\sinh^2s$ and $H\ge2\sqrt t$,
\[
\int_{\partial N_t\cap B(o,s)}|f|da\le\Bigl(\frac{4\pi\sinh^2s}{2\sqrt t}\Bigr)^{1/2}\bigl(Ct^{-1}\bigr)^{1/2}\le Ct^{-3/4} .
\]
Let $\{y_i\}$ be a maximal set of points of $\partial N_t\cap B(o,s)$ with mutual distances at least $\frac12$. Their number is at most $C$. By Lemma~\ref{lem:T}(b), Proposition~\ref{prop:thick} and~\eqref{eq:local}
\[
\int_{\partial N_t\cap B(y_i,1)}|V_t-\kappa_{y_i}[V_t]|da\le Ct^{-1/4}\mathcal Q(A(y_i))^{1/2}\le Ct^{-3/4} .
\]
The segment $[o,y_i]$ is contained in $N_t$. We choose points $o=u_0,u_1,\dots,u_m=y_i$ on it with steps at most $1$ and $m\le s+1$. By~\eqref{eq:normal}, Lemma~\ref{lem:T}(c), Proposition~\ref{prop:thick}, \eqref{eq:norms} and~\eqref{eq:local}
\[
|\kappa_{y_i}[V_t]|_o\le\sum_{l<m}|\kappa_{u_{l+1}}[V_t]-\kappa_{u_l}[V_t]|_o\le C\,t^{-1/4}\mathcal Q(N_t\cap B(o,s+3))^{1/2}\le Ct^{-3/4} .
\]
So $|\kappa_{y_i}[V_t]|\le Ct^{-3/4}$ on $B(y_i,1)$. The balls $B(y_i,1)$ cover $\partial N_t\cap B(o,s)$, and we sum over $i$.
\end{proof}

\begin{theorem}\label{thm:displace}
Let $0<\eps<T\le\frac12$. There is an isometry $A\in\Ip$, which depends on $n,\eps,T$, such that for all $R\ge1$
\[
\int_{\{p\in\partial\hull(\Lambda_n):\,d(p,x_n)<R\}}d\bigl(A\widehat X_\eps(p),\widehat X_T(p)\bigr)da(p)\le C(R)\,T^{1/4} ,
\]
where $da$ is the area of the hyperbolic metric of $\partial\hull(\Lambda_n)$ and $C(R)$ depends only on $R$ and the uniform constants.
\end{theorem}
\begin{proof}
Let $X_t$, $t\in(0,T]$, be the normalized path, and let $A=A_\eps$. Then $X_\eps=A\widehat X_\eps$ and $X_T=\widehat X_T$. Let $G_R$ be the set over which we integrate. By Proposition~\ref{prop:unif}(c) and Lemma~\ref{lem:Nt} $X_t(G_R)\subset B(o_t,s)$ for all $t\in(0,T]$ with $s=CR+C$ and a uniform $C$. The area element of the hyperbolic metric $h$ is at most that of $h_t$, and $X_t$ is injective. Hence
\[
\begin{aligned}
\int_{G_R}d(X_\eps(p),X_T(p))da(p)&\le\int_{G_R}\int_\eps^T|Z_t(X_t(p))|\,dt\,da(p)\le\int_\eps^T\int_{\partial N_t\cap B(o_t,s)}|Z_t|\,da\,dt\\
&\le C(s)\int_0^Tt^{-3/4}dt=4C(s)\,T^{1/4} .
\end{aligned}
\]
\end{proof}

\section{Proof of the uniqueness}\label{sec:proof}

We keep the notation of Section~\ref{sec:approx} for a realization $(L',\gamma')$. By Proposition~\ref{prop:up} and Lemma~\ref{lem:inj} there is $i_1>0$ with $\inj(\partial\hull(\Lambda_n))\ge i_1$ for all large $n$, and $\inj(\partial\hull(L'))\ge i_1$. For $p\in\partial\hull(L')$ let $\mathcal E_p$ be the disc of radius $i_1/2$ around $p$ in $\partial\hull(L')$.

\begin{proposition}\label{prop:hullNT}
For $T\in(0,\frac12]$ let $X_T$ be a map as in Proposition~\ref{prop:ninfty}. There are $A_T\in\Ip$ and constants $C_p$, $p\in\partial\hull(L')$, that do not depend on $T$ such that
\[
\int_{\mathcal E_p}d\bigl(A_T(y),X_T(y)\bigr)da(y)\le C_p\,T^{1/4}\qquad\text{for all }p\in\partial\hull(L') .
\]
\end{proposition}
Here $A_T(y)$ is the image under $A_T$ of the point of $\HH^3$ that belongs to $y$.
\begin{proof}
The maps $X_{n,t}$ in Section~\ref{sec:approx} differ from those in Theorem~\ref{thm:displace} by one element of $\Ip$ for each $(n,t)$. So for all large $n$ and $0<\eps<T$ there is $A_{n,\eps,T}\in\Ip$ such that the integral of $d(A_{n,\eps,T}X_{n,\eps},X_{n,T})$ over $G_R=\{p\in\partial\hull(\Lambda_n):d(p,x_n)<R\}$ is at most $C(R)T^{1/4}$, for all $R\ge1$. The constant $C(R)$ depends only on $R$ and $M'$, so it does not depend on $n$ and $\eps$.

Fix $n$ and $T$, and let $\eps$ tend to $0$ along the subsequence that Proposition~\ref{prop:tzero} gives for some sequence $\eps_j\to0$, with $X_{n,\eps}$ normalized as there. Then $X_{n,\eps}$ converges to the canonical map $\partial\hull(\Lambda_n)\to\HH^3$, locally uniformly. The surface $\partial\hull(\Lambda_n)$ contains a disc around $x_n$ whose radius and area are bounded from below, since its injectivity radius is bounded from below. So the estimate for $R=1$ shows that $A_{n,\eps,T}$ maps some point of a fixed compact set to a point of a fixed compact set. Thus for a sequence $\eps\to0$ the isometries converge to $A_{n,T}\in\Ip$, and for all $R\ge1$
\begin{equation}\label{eq:nT}
\int_{G_R}d(A_{n,T}(p),X_{n,T}(p))da(p)\le C(R)\,T^{1/4} .
\end{equation}

Now let $n\to\infty$ in the subsequence of Proposition~\ref{prop:ninfty}. Let $p\in\partial\hull(L')$, $p=r_{L'}(z)$, and let $f_n$ be universal coverings of components of $\partial\hull(\Lambda_n)$ by $\Delta$ with $f_n(0)=r_{\Lambda_n}(z)$. By Lemma~\ref{lem:cover} every subsequence has a subsequence with $f_n\to f$, where $f$ is a covering of the component of $p$ with $f(0)=p$, and $X_{n,T}f_n\to X_Tf$ by Proposition~\ref{prop:limit}(b). The maps $f_n$ and $X_{n,T}f_n$ to $\HH^3$ are equicontinuous, so they converge locally uniformly. Let $\mathcal E=\{v\in\Delta:d_\Delta(0,v)<i_1/2\}$. The maps $f_n$ and $f$ are injective on $\mathcal E$, and $f(\mathcal E)=\mathcal E_p$. For large $n$ $f_n(\mathcal E)\subset G_R$ with $R=d(p,x_0)+i_1+2$. By~\eqref{eq:nT}
\[
\int_{\mathcal E}d(A_{n,T}f_n(v),X_{n,T}f_n(v))da(v)\le C(R)\,T^{1/4} .
\]
For $p=x_0$ this shows that $A_{n,T}$ stays in a compact subset of $\Ip$. For a subsequence, which does not depend on $p$, $A_{n,T}\to A_T$, and in the limit we get the claim with $C_p=C(R)$.
\end{proof}
The limits are taken in the order $\eps\to0$ for fixed $(n,T)$, then $n\to\infty$ for fixed $T$, and below $T\to0$. The first two limits need not be uniform in the remaining parameters, because the bound $C(R)T^{1/4}$ does not depend on $n$ and $\eps$. Up to this point $L$ may have positive area. The hypothesis on the area enters in the following proof, in~\ref{B} for fixed $T$ and in the statement that $L'$ has no interior points.

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Let $(L',\gamma')$ and $(L'',\gamma'')$ be quasiconformal realizations of $(U,h_U)$. We apply Section~\ref{sec:approx} and Proposition~\ref{prop:hullNT} to each of them; the approximating groups and the constants for $L''$ are in general different from those for $L'$. We obtain $N_T',X_T',\gamma'_T,A'_T$ and $N_T'',X_T'',\gamma''_T,A_T''$ for $T\in(0,\frac12]$. Let
\[
I=\gamma''^{-1}\gamma'\colon\bd\hull(L')\to\bd\hull(L'') .
\]
By Proposition~\ref{prop:ninfty} $\gamma'_T$ and $\gamma''_T$ map $\partial N_T'$ and $\partial N_T''$ isometrically onto $U$ with the metric $h_U/(1-T)$, and $\gamma_T'\widehat\cG_{N_T'}^{-1}$ and $\gamma_T''\widehat\cG_{N_T''}^{-1}$ are quasiconformal up to the orientation. The metric is tame by~\ref{T3}, and $L$ has zero area by hypothesis. By~\ref{B} there is an isometry $E_T$ of $\HH^3$ with $E_T(N_T')=N''_T$ and $\gamma''_TE_T=\gamma'_T$. On $\partial\hull(L')$ this means
\[
E_TX_T'=X_T''I ,
\]
since $\gamma_T'X'_T=\gamma'$ and $\gamma_T''X_T''=\gamma''$. Let $B_T=(A_T'')^{-1}E_TA_T'$. For $y\in\partial\hull(L')$
\[
d(B_T(y),I(y))=d(E_TA_T'(y),A_T''I(y))\le d(A'_T(y),X'_T(y))+d(X_T''I(y),A_T''I(y)) .
\]
Let $i_1$ be the smaller one of the two numbers for $L'$ and $L''$. The isometry $I$ maps $\mathcal E_p$ onto the corresponding disc $\mathcal E_{I(p)}$. So by Proposition~\ref{prop:hullNT}
\[
\int_{\mathcal E_p}d(B_T(y),I(y))da(y)\le(C'_p+C''_{I(p)})\,T^{1/4}\qquad(p\in\partial\hull(L')) .
\]
For one point $p$ this shows that $B_T$ stays in a compact set for $T\to0$. For a sequence $T\to0$ it converges to an isometry $A$ of $\HH^3$, and for every $p$ the integral of $d(A(y),I(y))$ over $\mathcal E_p$ is zero. So $A(y)=I(y)$ in $\HH^3$ for all $y\in\partial\hull(L')$, on all components.

Since $L$ has zero area, it has no interior points, and neither has $L'$, which is homeomorphic to it by a homeomorphism of $\Sph$. So every $\xi\in L'$ is a limit of points $z_j\in U'$, and $r_{L'}(z_j)\to\xi$ in $\bd\hull(L')$. The map $I$ is continuous on $\bd\hull(L')$. Hence $A(\xi)=I(\xi)$, and $A(L')=L''$, $A(\hull(L'))=\hull(L'')$. If $\hull(L')$ has interior points, we have proved $A=I$ on $\bd\hull(L')$. If it is flat, contained in the plane $Q$, let $A_1=A$ and let $A_2$ be the composition of the reflection in $Q$ and $A$. The homeomorphisms $I^{-1}A_i$ of $\bd\hull(L')$ preserve the points up to the change of the sheet. On each of the two open sheets such a homeomorphism is either the identity or the change of the sheet, by continuity, and by bijectivity the same alternative holds for both sheets. Therefore for exactly one $i$ we have $I=A_i$ on $\bd\hull(L')$.

An isometry $A$ of $\HH^3$ with $A=\id$ on $\bd\hull(L')$ is the identity: if $\hull(L')$ has interior points, this holds because $\partial\hull(L')$ is not contained in a plane; if $\hull(L')$ is flat, $A$ is the identity on $Q$ and preserves the sides of $Q$. This proves the uniqueness of $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rel}]
Let $p,\gamma$ be as in Lemma~\ref{lem:canonical}, $W=\Sph\setminus p(L)$, and let $\gamma''\colon\bd\hull(L'')\to\Sph$ be $\gamma I^{-1}$ on $\partial\hull(L'')$ and $pF^{-1}$ on $L''$. It maps $\partial\hull(L'')$ isometrically onto $(W,h_W)$. On $W$ the maps $r_{L''}Fp^{-1}$ and $Ir_Lp^{-1}$ are close, and so are $Ir_Lp^{-1}$ and $I\gamma^{-1}=\gamma''^{-1}$. The map $Fp^{-1}$ is quasiconformal up to the orientation, with $Fp^{-1}=\gamma''^{-1}$ on $p(L)$. By Lemma~\ref{lem:extend} $\gamma''^{-1}$ is a homeomorphism. So $(L'',\gamma'')$ is a quasiconformal realization of $(W,h_W)$. The set $p(L)$ is uniformly perfect by~\ref{Q7}, and it has zero area by~\ref{Q8}. By Theorem~\ref{thm:main}(b) there is exactly one isometry $A$ with $\gamma''A=\gamma$ on $\bd\hull(L)$, that is, $A=I$ on $\partial\hull(L)$ and $A=F$ on $L$.
\end{proof}

\section{Proofs of Theorem~\ref{thm:cantor} and of the corollaries}\label{sec:corproofs}

\subsection{Removable sets and Cantor sets}

\begin{proof}[Proof of Corollary~\ref{cor:remov}]
The set $L$ is uniformly perfect and hence infinite, so $L''$ is infinite, and $L''\ne\Sph$ since $\partial\hull(L'')\ne\emptyset$. Let $\Omega=\Sph\setminus L$ and $\Omega''=\Sph\setminus L''$. By Lemma~\ref{lem:inj}(a) $\inj(\partial\hull(L''))=\inj(\partial\hull(L))>0$, so $L''$ is uniformly perfect by Lemma~\ref{lem:inj}(b). By Lemma~\ref{lem:qcmap} there is a homeomorphism $\varphi\colon\Omega\to\Omega''$ that is $q$-quasiconformal up to the orientation on each component and for which $r_{L''}\varphi$ and $Jr_L$ are close. Let $F$ be $\varphi$ on $\Omega$ and $J$ on $L$. This is a bijection of $\Sph$. Let $z_j\in\Omega$, $z_j\to\xi\in L$. By Lemma~\ref{lem:monotone} $r_L(z_j)\to\xi$ in $\bd\hull(L)$, so $Jr_L(z_j)\to J(\xi)\in L''$. The point $r_{L''}\varphi(z_j)$ has bounded distance from it in $\HH^3$, so it has the same limit, and by Lemma~\ref{lem:normal} $\varphi(z_j)\to J(\xi)$. So $F$ is continuous, and it is a homeomorphism of $\Sph$. It preserves or reverses the orientation of the whole sphere. Hence $F$ or its composition with a reflection is quasiconformal on $\Sph\setminus L$, and since $L$ is removable, $F$ is quasiconformal up to the orientation. By~\ref{Q3} $L$ has zero area. Theorem~\ref{thm:rel} applies to $I=J|_{\partial\hull(L)}$ and $F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cantor}(a)]
Let $\Omega=\Sph\setminus X$ and $\Omega''=\Sph\setminus Y$. By~\ref{S7} $\Omega$ and $\Omega''$ are connected. As in the last proof $Y$ is uniformly perfect, and there is a homeomorphism $\varphi\colon\Omega\to\Omega''$ that is quasiconformal up to the orientation, such that $r_Y\varphi$ and $Ir_X$ are close.

We show that $\varphi$ extends to a homeomorphism of $\Sph$. Let $\xi\in X$, and let $D_k$ be the open discs of radius $1/k$ around $\xi$. By~\ref{S7} the sets $D_k\setminus X$ are connected. So the sets $\varphi(D_k\setminus X)$ are connected, and their closures form a decreasing sequence of compact connected sets. The intersection is contained in $Y$, because $\varphi$ is a homeomorphism onto $\Omega''$ and every compact subset of $\Omega$ is disjoint from $D_k\setminus X$ for large $k$. A connected subset of $Y$ is a point; we call it $F(\xi)$. The diameters of the closures tend to $0$. Thus the map $F$ that is $\varphi$ on $\Omega$ is continuous on $\Sph$: this is clear for sequences in $\Omega$, and for sequences in $X$ one approximates each point by a point of $\Omega$. The same argument applies to $\varphi^{-1}$, and the two extensions are inverse to each other, because $\Omega$ and $\Omega''$ are dense. Therefore $F$ is a homeomorphism of $\Sph$ with $F(X)=Y$. It preserves or reverses the orientation, and it is quasiconformal up to the orientation on $\Omega$. Since $X$ is removable, $F$ is quasiconformal up to the orientation. By the choice of $\varphi$ the maps $r_YF$ and $Ir_X$ are close on $\Omega$. By~\ref{Q3} $X$ has zero area. Therefore Theorem~\ref{thm:rel} applies, and $A=I$ on $\partial\hull(X)$ and $A(X)=F(X)=Y$.
\end{proof}
If $I$ reverses the orientation, so do $F$ and $A$.

\begin{proof}[Proof of Theorem~\ref{thm:cantor}(b)]
Let $p$ and $\gamma$ be as in Lemma~\ref{lem:canonical} for the set $X$. By~\ref{Q7} and~\ref{Q8} $L=p(X)$ is a uniformly perfect Cantor set of positive area. Let $W=\Sph\setminus L$. The map $\gamma$ is an isometry from $\partial\hull(X)$ onto $(W,h_W)$. By Theorem~\ref{thm:pos}(b) there is an uncountable family of Cantor sets $L_\nu$, of which no two are related by a M\"obius or anti-M\"obius transformation, such that $\partial\hull(L_\nu)$ is isometric to $(W,h_W)$ and hence to $\partial\hull(X)$.
\end{proof}

\subsection{Products of Cantor sets}
\begin{lemma}\label{lem:rings}
Let $X\subset\C$ be a compact set with more than one point, and let $b>1$ be a number such that the ring $\{s/b\le|y-x|\le s\}$ meets $X$ for all $x\in X$ and $0<s\le\diam X$. Then $X$ is uniformly perfect with the constant $\frac1\pi\log(16(b+1))$.
\end{lemma}
\begin{proof}
Let $R\subset\Sph\setminus X$ be a ring domain that separates two points of $X$. The hypothesis implies that $X$ has no isolated points. So both components of $\Sph\setminus R$ contain infinitely many points of $X$, and the modulus $m$ of $R$ is finite. If $\infty\notin R$, let $R'=R$. If $\infty\in R$, we map $R$ conformally onto $\{1<|\zeta|<e^{2\pi m}\}$, and let $\zeta_0$ be the image of $\infty$. One of the ring domains $\{1<|\zeta|<|\zeta_0|\}$ and $\{|\zeta_0|<|\zeta|<e^{2\pi m}\}$ has modulus at least $m/2$. Let $R'$ be its preimage. It does not contain $\infty$, and it separates the two components of $\Sph\setminus R$. In both cases $R'\subset\C\setminus X$ is a ring domain of modulus $m'\ge m/2$ that separates two points of $X$.

Let $E_1$ and $E_2$ be the components of $\Sph\setminus R'$, with $\infty\in E_2$. Both contain points of $X$. Let $x\in E_1\cap X$, $\varrho_1=\max_{E_1}|y-x|$ and $\varrho_2=\min_{E_2}|y-x|$. Then $\varrho_1>0$, because points of $X$ close to $x$ are in $E_1$, and $\varrho_2\le\diam X$. We choose $z_1\in E_1$ and $z_2\in E_2$ with $|z_i-x|=\varrho_i$. The ring domain $R'$ separates $\{x,z_1\}$ from $\{z_2,\infty\}$, so by~\ref{Q7} $m'\le\frac1{2\pi}\log(16(\varrho_2/\varrho_1+1))$. We show $\varrho_2\le b\varrho_1$, which gives the claim. If $\varrho_1<\varrho_2$, the ring $\{\varrho_1<|y-x|<\varrho_2\}$ is contained in $R'$ and does not meet $X$. For $\varrho_1<s<\varrho_2$ the ring $\{s/b\le|y-x|\le s\}$ meets $X$, so $s/b\le\varrho_1$. Let $s\to\varrho_2$.
\end{proof}

\begin{lemma}\label{lem:EE}
Let $E=\bigcap_nE_n$, where $E_0=[0,1]$ and $E_n$ is obtained from $E_{n-1}$ by replacing each of its $2^{n-1}$ intervals, which have the length $l_{n-1}$, by its two extreme subintervals of length $l_n$. Suppose that $al_{n-1}\le l_n<\frac12l_{n-1}$ for all $n\ge1$ with a number $a\in(0,\frac12)$. Then $X=E\times E\subset\C$ is a Cantor set, it is uniformly perfect with a constant that depends only on $a$, and its area is $(\lim_n2^nl_n)^2$. If $l_n=\frac12(1-2^{-n-1})l_{n-1}$ for all $n$, the area is positive.
\end{lemma}
\begin{proof}
The set $E$ is compact, it contains the endpoints of all intervals of $E_n$, and $l_n\to0$. So $E$ is perfect and totally disconnected, and so is $X$. The formula for the area is clear, since $2^nl_n$ is the length of $E_n$. Let $x\in E$ and $0<s\le1$, let $n\ge0$ be the smallest number with $l_n\le s$, and let $I$ be the interval of $E_n$ that contains $x$. Then $l_n\ge as$: this is clear for $n=0$, where $s=1$, and for $n\ge1$ we have $l_n\ge al_{n-1}>as$. The endpoint of $I$ that is farthest from $x$ belongs to $E$ and has a distance from $x$ in $[l_n/2,l_n]\subset[as/2,s]$. Now let $(x,x')\in X$ and $0<s\le\diam X=\sqrt2$. We apply this to $x$ and $\min(s,1)\ge s/\sqrt2$ and obtain $y\in E$ with $\frac{as}{2\sqrt2}\le|y-x|\le s$. The point $(y,x')$ belongs to $X$. So Lemma~\ref{lem:rings} applies with $b=2\sqrt2/a$. In the last case we can take $a=\frac38$, and $\lim_n2^nl_n=\prod_{n\ge1}(1-2^{-n-1})>0$.
\end{proof}

\subsection{Quasicircles}\label{sec:qcirc}
Let $C$ be an oriented Jordan curve and $\Omega^\pm$ the components of the complement as in Section~\ref{sec:introq}. No ring domain in $\Sph\setminus C$ separates two points of $C$, because $C$ is connected. So $C$ is uniformly perfect with the constant $1$, and the constants in Section~\ref{sec:up} are universal for $\Lambda=C$. By Lemma~\ref{lem:retract} the components of $\partial\hull(C)$ are $\partial^\pm\hull(C)=r_C(\Omega^\pm)$, and they are simply connected. Hence they are isometric to $\Delta$. Let
\[
R^+\colon\Delta\to\Omega^+\ \text{be conformal},\qquad R^-\colon\Delta\to\Omega^-\ \text{anticonformal}.
\]
They extend to homeomorphisms of the closures by the theorem of Carath\'eodory, and the boundary maps preserve the orientations of $\Sone$ and $C$.

\begin{proposition}\label{prop:bdry}
Let $\iota^\pm\colon\Delta\to\partial^\pm\hull(C)$ be isometries.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are homeomorphisms $\theta^\pm\colon\Sone\to C$ such that $\iota^\pm\cup\theta^\pm\colon\overline\Delta\to\bd\hull(C)$ is continuous. After composition of $\iota^\pm$ with a reflection of $\Delta$ the maps $\theta^\pm$ preserve the orientation.
\item Let $\theta^\pm$ preserve the orientation. If $C$ is a quasicircle, the gluing map $\Phi=(\theta^-)^{-1}\theta^+$ is quasisymmetric.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By Lemma~\ref{lem:retract} the map $\Psi=(\iota^\pm)^{-1}r_CR^\pm\colon\Delta\to\Delta$ is a quasi-isometry and onto. Let $\tau^\pm$ be its boundary map and $\theta^\pm=R^\pm(\tau^\pm)^{-1}$ on $\Sone$. Let $v_j\in\Delta$, $v_j\to\xi\in\Sone$, and choose $u_j\in\Delta$ with $\Psi(u_j)=v_j$. Then $u_j\to(\tau^\pm)^{-1}(\xi)$ and $R^\pm(u_j)\to\theta^\pm(\xi)\in C$. By Lemma~\ref{lem:monotone} $\iota^\pm(v_j)=r_CR^\pm(u_j)$ has the same limit. This proves (a).

(b) Since $R^\pm$ and $\theta^\pm$ preserve the orientation, so does $\tau^\pm$, and it is quasisymmetric by Lemma~\ref{lem:qi}. We have $\Phi=\tau^-\phi(\tau^+)^{-1}$ with $\phi=(R^-)^{-1}R^+$ on $\Sone$. Let $C=F(\Sone)$ with a quasiconformal $F$, where we may assume $F(\Delta)=\Omega^+$, and let $j(z)=1/\bar z$. The maps $(R^+)^{-1}F$ and $(R^-)^{-1}Fj$ are quasiconformal homeomorphisms of $\Delta$ with the boundary maps $(R^+)^{-1}F$ and $(R^-)^{-1}F$. So $\phi$ is quasisymmetric, and so is $\Phi$.
\end{proof}

Quasicircles satisfy the hypotheses of Corollary~\ref{cor:remov}. Let $C=F(\Sone)$ with a quasiconformal $F$. If a homeomorphism $g$ of $\Sph$ is quasiconformal outside $C$, then $gF$ is quasiconformal outside $\Sone$, and by~\ref{Q6} $gF$ and $g$ are quasiconformal. So $C$ is removable. By~\ref{Q8} it has zero area.

\begin{proof}[Proof of Theorem~\ref{cor:glue}]
Let $J\colon\bd\hull(C)\to\bd\hull(C')$ be $\iota'^\pm(\iota^\pm)^{-1}$ on $\partial^\pm\hull(C)$ and $\theta'^+(\theta^+)^{-1}$ on $C$. The equality of the gluing maps says that $\theta'^+(\theta^+)^{-1}=\theta'^-(\theta^-)^{-1}$ on $C$. If points of $\partial^\pm\hull(C)$ converge to a point $\xi\in C$, their images under $(\iota^\pm)^{-1}$ converge to $(\theta^\pm)^{-1}(\xi)$ by Proposition~\ref{prop:bdry}(a). So $J$ is continuous, and it is a homeomorphism that is an isometry from $\partial\hull(C)$ to $\partial\hull(C')$. By Corollary~\ref{cor:remov} there is an isometry $A$ of $\HH^3$ with $A=J$. Thus $A(C)=C'$, $A\iota^\pm=\iota'^\pm$ and $A\theta^\pm=\theta'^\pm$. In particular $A$ preserves the orientations of the curves, and since $Ar_C=r_{C'}A$ and $A$ maps $\partial^+\hull(C)$ to $\partial^+\hull(C')$, it maps $\Omega^+$ to the component on the left of $C'$. Hence $A$ preserves the orientation. If $\Phi'=g\Phi k$, we replace $\iota'^+$ by $\iota'^+k^{-1}$ and $\iota'^-$ by $\iota'^-g$. The new gluing map of $C'$ is $g^{-1}\Phi'k^{-1}=\Phi$, and the first case applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:T}]
By Proposition~\ref{prop:bdry}(b) $\Phi_C\in\T$. Let $C,C'\in\mathcal{QC}$ with $\Phi_C=\Phi_{C'}$. The upper half-plane is conjugate to $\Delta$ by a M\"obius transformation, so Theorem~\ref{cor:glue} gives $A\in\Ip$ with $A\theta^+=\theta'^+$ and $A(C)=C'$. Both $\theta^+$ and $\theta'^+$ fix $0,1,\infty$, and so does $A$. Hence $A=\id$ and $C=C'$.

Let $\Phi\in\T$. We regard $\Phi$ as a homeomorphism of $\Sone$. Let $E$ be a quasiconformal homeomorphism of $\Delta$ with the boundary map $\Phi^{-1}$. By~\ref{Q1} there is a quasiconformal homeomorphism $F$ of $\Sph$ that is conformal on $\Sph\setminus\overline\Delta$ and has on $\Delta$ the Beltrami coefficient of $E$. Let $C_0=F(\Sone)$ with the orientation for which $\Omega_0^+=F(\Delta)$ is on the left. The map $R^+=FE^{-1}$ on $\Delta$ is conformal onto $\Omega_0^+$, and $R^-=Fj$ on $\Delta$, $j(z)=1/\bar z$, is anticonformal onto $\Omega_0^-$. On $\Sone$ we have $(R^-)^{-1}R^+=F^{-1}FE^{-1}=\Phi$.

By Theorem~\ref{thm:main}(a) there is a quasiconformal realization $(C,\gamma)$ of $\Sph\setminus C_0$ with its hyperbolic metric, and by Lemma~\ref{lem:coeff}(c) we may assume that the map $w$ in Definition~\ref{def:real} preserves the orientation. So $C=w(C_0)$ is a quasicircle, which we orient by $w$; then $w(\Omega_0^\pm)=\Omega^\pm$. Let $\iota^\pm=\gamma^{-1}R^\pm$ on $\Delta$. Since $\gamma^{-1}$ is homotopic to $r_Cw$, it maps $\Omega_0^\pm$ onto $\partial^\pm\hull(C)$. Therefore $\iota^\pm$ is an isometry onto $\partial^\pm\hull(C)$. Since $\gamma^{-1}$ is a homeomorphism from $\Sph$ to $\bd\hull(C)$ with $\gamma^{-1}=w$ on $C_0$, the boundary map is $\theta^\pm=wR^\pm$, which preserves the orientation. The gluing map is $(\theta^-)^{-1}\theta^+=(R^-)^{-1}R^+=\Phi$. We return to the upper half-plane, and after a M\"obius transformation we may assume that $\theta^+$ fixes $0,1,\infty$. Then $\theta^-=\theta^+\Phi^{-1}$ fixes these points as well, $C$ is normalized, and $\Phi=\Phi_C$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:param}]
We change the isometries $\iota'^\pm$ by elements of $\PSU$ such that $v_{b'}^\pm=v_b^\pm$. The gluing maps are $\Phi=(\theta^-)^{-1}\theta^+=v_b^-\circ(v_b^+)^{-1}$ and $\Phi'=v_{b'}^-\circ(v_{b'}^+)^{-1}=\Phi$. By Theorem~\ref{cor:glue} there is $A\in\Ip$ with $\theta'^+=A\theta^+$. So $b'=\theta'^+v_{b'}^+=A\theta^+v_b^+=Ab$. The map in~\cite[Thm.~10.2]{BDMS} sends the class of $b$ to the pair $(v_b^+,v_b^-)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:conf}]
Let $(C,\gamma)$ be the realization of $(U_0,h_{U_0})$ from Theorem~\ref{thm:main}(a) and $j=\gamma^{-1}$. The set $C$ is a quasiconformal image of $C_0$ and hence a quasicircle. If $(C',j')$ is another pair, Corollary~\ref{cor:remov} applies to $J=j'j^{-1}\colon\bd\hull(C)\to\bd\hull(C')$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sym}]
(a) The isometries $\iota'^+=\iota^+k$ and $\iota'^-=\iota^-g$ onto $\partial^\pm\hull(C)$ have the boundary maps $\theta^+k$ and $\theta^-g$, which preserve the orientations, and the gluing map $g^{-1}\Phi k=\Phi$. Theorem~\ref{cor:glue} with $C'=C$ gives $A$. It is unique, because $\iota^+(\Delta)$ is not contained in a geodesic, and an orientation-preserving isometry that fixes three points that are not on a geodesic is the identity.

(b) By (a) there is for each $\gamma\in\Gamma$ a unique $\chi(\gamma)$ with $\chi(\gamma)\iota^\pm=\iota^\pm\rho^\pm(\gamma)$ and $\chi(\gamma)(C)=C$. By uniqueness $\chi$ is a homomorphism, and it is injective. The group $\chi(\Gamma)$ is discrete: if $\chi(\gamma_j)\to\id$, then $\iota^+(\rho^+(\gamma_j)0)\to\iota^+(0)$, and since $\iota^+$ is proper by Proposition~\ref{prop:bdry}(a), a subsequence of $\rho^+(\gamma_j)0$ converges to a point of $\Delta$, so $\rho^+(\gamma_j)$ takes only finitely many values on this subsequence, and $\gamma_j=1$ for infinitely many $j$. The limit set of $\chi(\Gamma)$ is contained in $C$, because the limit set of a non-elementary group lies in every non-empty closed invariant set. It contains the points $\theta^+(\xi)$ for the fixed points $\xi$ of the elements $\rho^+(\gamma)$, because $\chi(\gamma)$ acts on $C$ by $\theta^+\rho^+(\gamma)(\theta^+)^{-1}$, and these points are dense in $C$. So the limit set is the quasicircle $C$. The elements $\chi(\gamma)$ preserve the two components of $\Sph\setminus C$, since they preserve $C$ with its orientation and the orientation of $\Sph$. The group $\Gamma$ is torsion-free, so the quotients of these components are surfaces with the fundamental group $\Gamma$. They are compact, because the fundamental group of a surface that is not compact is free and $\Gamma$ is not free. Hence $\chi(\Gamma)$ is quasi-Fuchsian.
\end{proof}

\subsection{Kleinian groups}
\begin{lemma}\label{lem:kleinup}
Let $G$ be a finitely generated Kleinian group whose limit set $\Lambda$ is infinite and different from $\Sph$. Then $\Lambda$ is uniformly perfect.
\end{lemma}
\begin{proof}
Let $R\subset\Omega=\Sph\setminus\Lambda$ be a ring domain that separates two points of $\Lambda$, and let $V$ be the component of $\Omega$ that contains $R$. The core curve of $R$ is not contractible in $V$. Let $\Delta\to V$ be a conformal universal covering, $\Gamma_V$ its group of deck transformations and $g\in\Gamma_V$ an element that belongs to the core curve. The ring domain $R$ lifts to $\Delta/\langle g\rangle$, and it separates the ends of this annulus.

We show that $\Gamma_V$ has no parabolic elements. Suppose that it has one, and let $g_1$ be a generator of the stabilizer of its fixed point. As in the proof of Lemma~\ref{lem:inj}(a) there is a horodisc $G_1\subset\Delta$ such that $G_1/\langle g_1\rangle$ is embedded in $V$. This is a conformal embedding of a punctured disc in $\Sph$. An injective holomorphic function has a removable singularity or a pole at an isolated singularity, so the embedding extends to the puncture. The image $\xi$ of the puncture is not in $V$, because the closed curves that belong to $g_1$ are not contractible in $V$. So $\xi\in\Lambda$, and a punctured neighbourhood of $\xi$ is contained in $\Omega$. This is a contradiction, since the limit set $\Lambda$ is infinite and therefore has no isolated points~\cite[Sec.~5.3]{Bea83}.

So $g$ is hyperbolic. Let $l(g)$ be its translation length. The modulus of $\Delta/\langle g\rangle$ is $\pi/l(g)$, and the modulus of $R$ is at most $\pi/l(g)$ by~\ref{Q7}. Let $\cF$ be the group of all lifts to $\Delta$ of the elements of the stabilizer of $V$ in $G$. It is a Fuchsian group that contains $\Gamma_V$, and by the finiteness theorem of Ahlfors~\cite{Ahl64,Ber67}, which holds also for groups with torsion, the orbifold $\Delta/\cF$ is of finite type and has finite area. Hence there are a compact set $Q\subset\Delta$ and a family of horodiscs such that $\Delta$ is the union of these horodiscs and of the images of $Q$ under $\cF$, where the horodiscs are disjoint. The axis of a hyperbolic element is connected and not contained in a horodisc, so it meets an image of $Q$. Hence every hyperbolic element of $\cF$ is conjugate in $\cF$ to an element that moves a point of $Q$ by its translation length. Only finitely many elements of $\cF$ move a point of $Q$ by at most $1$. Thus the translation lengths of the hyperbolic elements of $\cF$ have a positive lower bound. By the finiteness theorem there are only finitely many components $V$ up to the action of $G$, and the bound can be chosen for all of them. This bounds the modulus of $R$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:klein}]
Let $\Omega=\Sph\setminus\Lambda$ and $\Lambda'=w(\Lambda)$. The set $\Lambda$ is uniformly perfect by Lemma~\ref{lem:kleinup}, and so is $\Lambda'$ by~\ref{Q7}. It has zero area by the results that are quoted in Section~\ref{sec:introklein}: a torsion-free subgroup of finite index of $G$ is finitely generated and has the limit set $\Lambda$, and~\cite[Thm.~0.5]{CG06} applies to this subgroup. Let $\varphi\colon\Omega\to w(\Omega)$ be the map of Lemma~\ref{lem:qcmap} for $X=I$. It satisfies $\varphi g=\chi_w(g)\varphi$ for $g\in G$, and $r_{\Lambda'}\varphi$ and $Ir_\Lambda$ are close. The homotopy along shortest geodesics between them commutes with $G$ and $\chi_w(G)$. With the homotopy $H_s$ we get a homotopy between $r_{\Lambda'}\varphi$ and $r_{\Lambda'}w$ that commutes with these groups.

Let $V$ be a component of $\Omega$, $\Delta\to V$ and $\Delta\to w(V)$ universal coverings, and let $\cF$ be the group of all lifts to $\Delta$ of the elements of the stabilizer of $V$ in $G$. By Ahlfors's finiteness theorem~\cite{Ahl64,Ber67} $\Delta/\cF$ has finite area, so the fixed points of the hyperbolic elements of $\cF$ are dense in $\Sone$. We lift $r_{\Lambda'}$ to a map $\widetilde r$ and choose lifts $\widetilde\varphi$ and $\widetilde w$ such that $\widetilde r\widetilde\varphi$ and $\widetilde r\widetilde w$ are joined by the lifted homotopy, which is possible by Lemma~\ref{lem:retract}. For $g\in\cF$ there are lifts $\theta_1(g),\theta_2(g)$ of the same element of $\chi_w(G)$ with $\widetilde\varphi g=\theta_1(g)\widetilde\varphi$ and $\widetilde wg=\theta_2(g)\widetilde w$. By continuity along the homotopy $\widetilde r\theta_1(g)$ and $\widetilde r\theta_2(g)$ are equal to $\theta(g)\widetilde r$ with the same lift $\theta(g)$ to the universal covering of $r_{\Lambda'}(w(V))$. So $\theta_1(g)=\theta_2(g)$, since $\widetilde r$ induces an isomorphism of the groups of deck transformations. Hence $\widetilde w^{-1}\widetilde\varphi$ commutes with $\cF$, and its boundary map fixes the attracting fixed points of the hyperbolic elements of $\cF$. Therefore this boundary map is the identity. In particular $\varphi$ preserves the orientation. By~\ref{S1} and~\ref{E3} the distance of $\widetilde\varphi$ and $\widetilde w$ is bounded by a constant that depends only on the dilatations and not on $V$. Hence $\varphi$ and $w$ are close on $\Omega$, and so are $r_{\Lambda'}w$ and $Ir_\Lambda$. By Theorem~\ref{thm:rel} with $F=w$ there is an isometry $A$ with $A=I$ on $\partial\hull(\Lambda)$ and $A=w$ on $\Lambda$. On $\Omega$ we have $r_{\Lambda'}A=Ar_\Lambda=Ir_\Lambda$, which is close to $r_{\Lambda'}w$. By~\ref{E2} $A$ and $w$ are close on $\Omega$, and $A$ preserves the orientation. For $g\in G$ the M\"obius transformations $AgA^{-1}$ and $\chi_w(g)=wgw^{-1}$ agree on the infinite set $\Lambda'$, so they are equal.
\end{proof}

\section{An example without the quasiconformality condition}\label{sec:example}

\begin{proof}[Proof of Proposition~\ref{prop:example}]
Let $E\subset[0,1]$ be the middle third Cantor set, and let $\mathsf c\colon\R\to[0,1]$ be its Cantor function, which is continuous, constant on each component of $\R\setminus E$, equal to $0$ on $(-\infty,0]$ and to $1$ on $[1,\infty)$. As in~\cite[Thm.~1.6]{TomB} we use the homeomorphism
\[
\mathsf S(x+iy)=x+i(y+\mathsf c(x)),\qquad\mathsf S(\infty)=\infty
\]
of $\Sph$. Let $L_0=(E\times\R)\cup\{\infty\}$, $s_-=[-3,-1]$, $s_+=[2,3]$, subsets of the real axis, and
\[
L=L_0\cup s_-\cup s_+,\qquad L'=\mathsf S(L)=L_0\cup s_-\cup(s_++i) .
\]

\emph{Step 1: the hypotheses.} The sets $L$ and $L'$ have three connected components with more than one point. If a ring domain in the complement separates two points of $L$, each of the two components of its complement contains a component of $L$. So both have diameter bounded from below, and the modulus is bounded by~\ref{Q7}. Hence $L$ is uniformly perfect, and so is $L'$. The set $E$ has length zero, so $E\times\R$ has zero area by Fubini's theorem. Hence $L$ and $L'$ have zero area.

\emph{Step 2: the surfaces.} Let $U=\Sph\setminus L$. The hull $\hull(L)$ has interior points, and its complement is the union of the open half-spaces over the open round discs in $U$. Every such disc lies in one component $V$ of $U$; let $O_V$ be the union of the half-spaces over the discs in $V$. The half-spaces over disjoint discs are disjoint, so the sets $O_V$ are disjoint. In the projective model $\hull(L)$ is near a boundary point $p$ the region on one side of the graph of a Lipschitz function. So $p$ has arbitrarily small neighbourhoods $W$ for which $W\setminus\hull(L)$ is connected, and it meets exactly one of the open sets $O_V$. Hence $\partial\hull(L)$ is the disjoint union of the sets $\partial O_V$, and they are open and closed in $\partial\hull(L)$. The map $\mathsf S$ is constant in the following sense: on $V$ it is the translation by $i\mathsf c_V$, where $\mathsf c_V$ is the value of $\mathsf c(\operatorname{Re}z)$ on $V$. Let $\mathsf T_V$ be the isometry of $\HH^3$ that extends this translation. It maps $O_V$ to $O_{\mathsf S(V)}$, defined for $L'$, and the components of $\Sph\setminus L'$ are the sets $\mathsf S(V)$. Let $J=\mathsf T_V$ on $\partial O_V$ for all $V$, and $J=\mathsf S$ on $L$. Then $J$ is a bijection from $\bd\hull(L)$ to $\bd\hull(L')$ that maps $\partial\hull(L)$ isometrically onto $\partial\hull(L')$.

We show that $J$ is continuous at the points of $L$. We use the coordinates $(z,\tau)$ of the half-space. Let $p_j=(z_j,\tau_j)\in\partial O_{V_j}$ converge to $\xi\in L$. If $\xi=\infty$, then $J(p_j)\to\infty$, because the translations are by at most $1$. Let $\xi\ne\infty$. Then $z_j\to\xi$ and $\tau_j\to0$. The point $p_j$ is a limit of points $(z,\tau)$ of half-spaces over round discs $D\subset V_j$. Since $\infty\in L$, $D$ is a Euclidean disc or a half-plane, and $z\in D$. So $z_j\in\overline{V_j}$, and $\mathsf c(\operatorname{Re}z_j)=\mathsf c_{V_j}$ by the continuity of $\mathsf c$. Hence
\[
J(p_j)=(z_j+i\mathsf c(\operatorname{Re}z_j),\tau_j)\to\mathsf S(\xi) .
\]
On $L$ the map $\mathsf S$ is continuous. So $J$ is a homeomorphism.

\emph{Step 3: the sets are not equivalent.} Suppose that $A$ is a M\"obius or anti-M\"obius transformation with $A(L)=L'$. The component $L_0$ is the only component of $L$ and of $L'$ whose complement is not connected. So $A(L_0)=L_0$, and $A$ permutes $s_-$ and $s_+$ to $s_-$ and $s_++i$ in some order. Among the components of $\Sph\setminus L_0$ only $H_-=\{x<0\}$ and $H_+=\{x>1\}$ are round discs; the others are strips. Therefore $A$ permutes $H_-$ and $H_+$. The hyperbolic length of $s_-$ in $H_-$ is $\log3$, and that of $s_+$ in $H_+$ and of $s_++i$ in $H_+$ is $\log2$. Therefore $A(s_-)=s_-$, $A(H_\pm)=H_\pm$ and $A(s_+)=s_++i$. The closures of $H_-$ and $H_+$ meet only in $\infty$, so $A(\infty)=\infty$. Since $A$ preserves the lines $\{x=0\}$ and $\{x=1\}$ and the half-planes, $A(z)=z+ib$ or $A(z)=\bar z+ib$ with $b\in\R$. From $A(s_-)=s_-$ we get $b=0$, and then $A(s_+)=s_+\ne s_++i$, a contradiction.
\end{proof}
Let $\gamma$ be the homeomorphism of Lemma~\ref{lem:canonical} for this set $L$. Then $(L,\gamma)$ is a quasiconformal realization of $\Sph\setminus p(L)$ with its hyperbolic metric, where $p(L)$ is uniformly perfect by~\ref{Q7} and has zero area by~\ref{Q8}, and $(L',\gamma J^{-1})$ has all properties in Definition~\ref{def:real} except the existence of $w$. By Theorem~\ref{thm:main}(b) such a map $w$ does not exist.

\section*{Acknowledgement}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.


\begin{thebibliography}{99}

\bibitem{ADN64} S.~Agmon, A.~Douglis and L.~Nirenberg, \emph{Estimates near the boundary for solutions of elliptic partial differential equations satisfying general boundary conditions II}, Comm. Pure Appl. Math. \textbf{17} (1964), 35--92.

\bibitem{Ago04} I.~Agol, \emph{Tameness of hyperbolic $3$-manifolds}, arXiv:math/0405568, 2004.

\bibitem{Ahl64} L.~V.~Ahlfors, \emph{Finitely generated Kleinian groups}, Amer. J. Math. \textbf{86} (1964), 413--429.

\bibitem{Ahl66} L.~V.~Ahlfors, \emph{Fundamental polyhedrons and limit point sets of Kleinian groups}, Proc. Nat. Acad. Sci. U.S.A. \textbf{55} (1966), 251--254.

\bibitem{Ahl06} L.~V.~Ahlfors, \emph{Lectures on quasiconformal mappings}, 2nd ed., University Lecture Series \textbf{38}, Amer. Math. Soc., Providence, RI, 2006.

\bibitem{BP78} A.~F.~Beardon and Ch.~Pommerenke, \emph{The Poincar\'e metric of plane domains}, J. London Math. Soc. (2) \textbf{18} (1978), 475--483.

\bibitem{Ber67} L.~Bers, \emph{Inequalities for finitely generated Kleinian groups}, J. Analyse Math. \textbf{18} (1967), 23--41.

\bibitem{Bea83} A.~F.~Beardon, \emph{The geometry of discrete groups}, Graduate Texts in Mathematics \textbf{91}, Springer, New York, 1983.

\bibitem{Beb03} M.~Bebendorf, \emph{A note on the Poincar\'e inequality for convex domains}, Z. Anal. Anwendungen \textbf{22} (2003), 751--756.

\bibitem{BDMS} F.~Bonsante, J.~Danciger, S.~Maloni and J.-M.~Schlenker, \emph{The induced metric on the boundary of the convex hull of a quasicircle in hyperbolic and anti-de Sitter geometry}, Geom. Topol. \textbf{25} (2021), 2827--2911; arXiv:1902.04027v1 (statement numbers refer to this version).

\bibitem{CG06} D.~Calegari and D.~Gabai, \emph{Shrinkwrapping and the taming of hyperbolic $3$-manifolds}, J. Amer. Math. Soc. \textbf{19} (2006), 385--446; arXiv:math/0407161v3 (statement numbers refer to this version).

\bibitem{Can93} R.~D.~Canary, \emph{Ends of hyperbolic $3$-manifolds}, J. Amer. Math. Soc. \textbf{6} (1993), 1--35.

\bibitem{DE86} A.~Douady and C.~J.~Earle, \emph{Conformally natural extension of homeomorphisms of the circle}, Acta Math. \textbf{157} (1986), 23--48.

\bibitem{DK18} C.~Dru\c{t}u and M.~Kapovich, \emph{Geometric group theory}, Amer. Math. Soc. Colloq. Publ. \textbf{63}, Amer. Math. Soc., Providence, RI, 2018.

\bibitem{DS26} B.~Dular and J.-M.~Schlenker, \emph{Convex co-compact hyperbolic manifolds are determined by the induced metric on the boundary of their convex core}, arXiv:2612.00396v1, 2026 (statement numbers refer to this version).

\bibitem{Eps66} D.~B.~A.~Epstein, \emph{Curves on $2$-manifolds and isotopies}, Acta Math. \textbf{115} (1966), 83--107.

\bibitem{FM12} B.~Farb and D.~Margalit, \emph{A primer on mapping class groups}, Princeton Mathematical Series \textbf{49}, Princeton Univ. Press, Princeton, NJ, 2012.

\bibitem{HS94} Z.-X.~He and O.~Schramm, \emph{Rigidity of circle domains whose boundary has $\sigma$-finite linear measure}, Invent. Math. \textbf{115} (1994), 297--310.

\bibitem{HW41} W.~Hurewicz and H.~Wallman, \emph{Dimension theory}, Princeton Mathematical Series \textbf{4}, Princeton Univ. Press, Princeton, NJ, 1941.

\bibitem{KW96} R.~Kaufman and J.-M.~Wu, \emph{On removable sets for quasiconformal mappings}, Ark. Mat. \textbf{34} (1996), 141--158.

\bibitem{Lab92} F.~Labourie, \emph{M\'etriques prescrites sur le bord des vari\'et\'es hyperboliques de dimension 3}, J. Differential Geom. \textbf{35} (1992), 609--626.

\bibitem{LLR26} F.~Luo, Y.~Luo and Z.~Rao, \emph{A rigidity theorem for convex sets in hyperbolic 3-space}, arXiv:2602.23558v1, 2026 (statement and page numbers refer to this version).

\bibitem{LSW} F.~Luo, J.~Sun and T.~Wu, \emph{Discrete conformal geometry of polyhedral surfaces and its convergence}, Geom. Topol. \textbf{26} (2022), 937--987; arXiv:2009.12706v2 (statement numbers refer to this version).

\bibitem{LW24} F.~Luo and T.~Wu, \emph{The Koebe conjecture and the Weyl problem for convex surfaces in hyperbolic 3-space}, Adv. Math. \textbf{458} (2024), Paper No.~109969; arXiv:1910.08001v5 (statement numbers refer to this version).

\bibitem{LV73} O.~Lehto and K.~I.~Virtanen, \emph{Quasiconformal mappings in the plane}, 2nd ed., Springer, New York--Heidelberg, 1973.

\bibitem{McL00} W.~McLean, \emph{Strongly elliptic systems and boundary integral equations}, Cambridge Univ. Press, Cambridge, 2000.

\bibitem{NY20} D.~Ntalampekos and M.~Younsi, \emph{Rigidity theorems for circle domains}, Invent. Math. \textbf{220} (2020), 129--183; arXiv:1809.05573v2 (statement numbers refer to this version).

\bibitem{PW60} L.~E.~Payne and H.~F.~Weinberger, \emph{An optimal Poincar\'e inequality for convex domains}, Arch. Rational Mech. Anal. \textbf{5} (1960), 286--292.

\bibitem{Pom79} Ch.~Pommerenke, \emph{Uniformly perfect sets and the Poincar\'e metric}, Arch. Math. (Basel) \textbf{32} (1979), 192--199.

\bibitem{Riv93} I.~Rivin, \emph{Intrinsic geometry of convex ideal polyhedra in hyperbolic 3-space}, in: Analysis, algebra, and computers in mathematical research (Lule\aa, 1992), Lecture Notes in Pure and Appl. Math. \textbf{156}, Dekker, New York, 1994, 275--291; arXiv:math/0005234.

\bibitem{Sch01} J.-M.~Schlenker, \emph{Einstein manifolds with convex boundaries}, Comment. Math. Helv. \textbf{76} (2001), 1--28.

\bibitem{Sch06} J.-M.~Schlenker, \emph{Hyperbolic manifolds with convex boundary}, Invent. Math. \textbf{163} (2006), 109--169; arXiv:math/0205305v5.

\bibitem{Sch20} J.-M.~Schlenker, \emph{On the Weyl problem for complete surfaces in the hyperbolic and anti-de Sitter spaces}, arXiv:2012.14754v2, 2024 (statement numbers refer to this version).

\bibitem{Sch25} J.-M.~Schlenker, \emph{Volume functions and boundary data of 3-dimensional hyperbolic manifolds}, in: Proceedings of the International Congress of Mathematicians 2026, Vol.~4, SIAM, 2026, 233--251, doi:10.1137/25M1808477; arXiv:2510.05627v1 (section numbers refer to this version).

\bibitem{Spa66} E.~H.~Spanier, \emph{Algebraic topology}, McGraw-Hill, New York, 1966.

\bibitem{Sta00} R.~Stankewitz, \emph{Uniformly perfect sets, rational semigroups, Kleinian groups and IFS's}, Proc. Amer. Math. Soc. \textbf{128} (2000), 2569--2575; arXiv:math/9810089v1 (statement numbers refer to this version).

\bibitem{TomT} T.~S.~Tomar, \emph{Geometrically finite hyperbolic 3-manifolds are determined by the metric on the boundary of their convex core}, version~5, Zenodo, 2026, \nolinkurl{doi:10.5281/zenodo.25678953}.

\bibitem{TomZ} T.~S.~Tomar, \emph{Hyperbolic 3-manifolds with convex boundary are determined by the metric on their boundary}, version~2, Zenodo, 2026, \nolinkurl{doi:10.5281/zenodo.25678986}.

\bibitem{TomB} T.~S.~Tomar, \emph{The Weyl problem for unbounded convex sets in hyperbolic space}, version~3, Zenodo, 2026, \nolinkurl{doi:10.5281/zenodo.25705751} (statement numbers refer to this version).

\bibitem{You15} M.~Younsi, \emph{On removable sets for holomorphic functions}, EMS Surv. Math. Sci. \textbf{2} (2015), 219--254; arXiv:1503.02582v1 (statement numbers refer to this version).

\bibitem{Zha26a} X.~Zhao, \emph{Rigidity theorems for the Weyl problem of convex surfaces in hyperbolic 3-space}, arXiv:2606.15402v2, 2026 (statement numbers refer to this version).

\bibitem{Zha26b} X.~Zhao, \emph{The Weyl problem for planar CBB$(-1)$ surfaces in hyperbolic $3$-space}, arXiv:2610.35744v1, 2026.

\end{thebibliography}
\end{document}